\documentclass{amsart}

\usepackage[T1]{fontenc}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[utf8]{inputenc}
\fi
\usepackage[letterpaper,textwidth=6.8in,textheight=9in,headheight=14pt,headsep=24pt,hcentering]{geometry}
\usepackage{lmodern,microtype}
\UseMicrotypeSet[expansion]{basictext}
\usepackage{amsmath,amssymb,mathtools,mathrsfs,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{18486B}
\definecolor{sea}{HTML}{076763}
\usepackage[unicode,colorlinks=true,allcolors=ink,linktocpage]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Stable solutions of the free boundary Allen-Cahn problem in seven dimensions},
  pdfsubject={A curvature estimate and one-dimensional symmetry for two free boundaries},
  pdfkeywords={Free boundary, Allen-Cahn equation, stability, minimal hypersurfaces, Bernstein problem}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{corollary}{Corollary}[section]
\theoremstyle{definition}
\newtheorem{example}{Example}[section]

\numberwithin{figure}{section}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\stf}{stf}
\hypersetup{bookmarksdepth=3,bookmarksopen=true,bookmarksopenlevel=1}
\newcounter{steplink}
\newcounter{proofpart}
\AddToHook{env/proof/begin}{\setcounter{proofpart}{0}}
\newcommand{\proofpart}[2][]{%
   \par\noindent
  \stepcounter{steplink}\stepcounter{proofpart}%
  \ifnum\value{subsection}>0 \def\stepdepth{3}\else\def\stepdepth{2}\fi
  \if\relax\detokenize{#1}\relax
     \pdfbookmark[\stepdepth]{#2}{proofstep.\arabic{steplink}}%
  \else
     \pdfbookmark[\stepdepth]{#1}{proofstep.\arabic{steplink}}%
  \fi
  (\alph{proofpart})\enspace\textit{#2.}\enspace\ignorespaces}
\newcommand{\dd}{\,d}

\newcommand{\II}{\mathrm{II}}

\newcommand{\id}{\mathrm{Id}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\allowdisplaybreaks[2]
\title[Stable free boundary Allen--Cahn solutions in seven dimensions]
  {Stable solutions of the free boundary Allen--Cahn problem in seven dimensions}

	\author[Z. Du]{Zhuoran Du}
\address{School of Mathematics, Hunan University, Changsha, Hunan, China.}
\email{duzr@hnu.edu.cn}

\author[C. Gui]{Changfeng Gui}
\address{Department of Mathematics, University of Macau, Taipa,
	Macau, China.}
\email{changfenggui@um.edu.mo}

\author[K. Wang]{Kelei Wang}
\address{School of Mathematics and Statistics, Wuhan University, Wuhan, China.}
\email{wangkelei@whu.edu.cn}

\author[J. Wei]{Juncheng Wei}
\address{Department of Mathematics, The Chinese University of Hong Kong, Shatin, New Territories,
	Hong Kong.}
\email{wei@math.cuhk.edu.hk}

\author[W. Yang]{Wen Yang}
\address{Department of Mathematics, University of Macau, Taipa,
	Macau, China.}
\email{wenyang@um.edu.mo}

\author[M. Zhao]{Mingfeng Zhao}
\address{School of Mathematics, Southwestern University of Finance
	and Economics, Chengdu, China.}
\email{mingfengzhao@swufe.edu.cn}

\begin{document}
	
		\begin{abstract}
		In this paper, we study the one-dimensional symmetry of stable
		classical solutions of the free boundary Allen--Cahn problem in $\R^7$.
		We prove that if $u$ is a nonconstant stable solution, then each connected
		component of $\{|u|<1\}$ is a slab of width two and all these slabs are
		parallel. As a consequence, we obtain the same classification in lower dimensions.
		
	\end{abstract}
	\maketitle

\tableofcontents

\section{Introduction}\label{sec:1}

One of the questions related to the De Giorgi conjecture is whether
a stable entire solution of the Allen--Cahn equation is a function of
one variable. In this paper, we consider the corresponding question for
the free boundary Allen--Cahn problem. In this problem the potential is
the characteristic function of $(-1,1)$, and a transition from $-1$ to
$1$ can take place in a finite interval.

Let $u\in C(\R^7)\cap H^1_{\mathrm{loc}}(\R^7)$ with $-1\leq u\leq1$.
For any bounded open subset $\Omega$ of $\R^7$, the active set $V$ and
the energy $\mathcal J(u;\Omega)$ are defined by
\begin{align*}
    V=\{x:|u(x)|<1\},\qquad
    \mathcal J(u;\Omega)=\int_\Omega\bigl(|\nabla u|^2+\mathbf1_V\bigr)\,dx.
\end{align*}
Throughout this paper, we assume that $\partial V$ is smooth and that
$V$ lies locally on one side of $\partial V$. We call the portions of
$\partial V$ on which $u=1$ and $u=-1$ the two walls. Either wall may
have more than one connected component. We say that $u$ is a classical
solution of the free boundary Allen--Cahn problem if
\begin{align}\label{eqn:1-1}
    \Delta u=0\quad\textnormal{in }V,\qquad
    |\nabla u|=1\quad\textnormal{on }\partial V.
\end{align}
Here the gradient on $\partial V$ is taken from $V$.
Let $\Psi_s$ be the flow of a smooth vector field $Y$ with compact
support in $\R^7$. We say that a classical solution $u$ is stable if
\begin{align}\label{eqn:1-2}
    \left.\frac{d^2}{ds^2}\right|_{s=0}\mathcal J(u\circ\Psi_s^{-1};\Omega)
    \geq 0
\end{align}
for any such $Y$ and any bounded open set $\Omega$ containing
$\supp Y$. In \textbf{Section~\ref{sec:2}}, we will see that the first
variation vanishes by \eqref{eqn:1-1}.

Caffarelli and C\'ordoba~\cite{CC95,CC06} studied the convergence
and regularity of the intermediate level sets for a family of phase
transition problems. The potential $\mathbf1_{(-1,1)}$ is one of the
potentials in this family. For Bernoulli jets, Valdinoci~\cite{V06a,V06b}
studied the mean curvature equation for the rescaled level sets and
proved a Harnack inequality for the level sets of minimizers.
For related density estimates, mean curvature estimates and flatness
results for $p$-Laplace phase transitions, we refer to Petrosyan and
Valdinoci~\cite{PV}, Sciunzi and Valdinoci~\cite{SV} and Valdinoci,
Sciunzi and Savin~\cite{VSS}, respectively.

For global minimizers of $\mathcal J$, the one-dimensional symmetry
holds for $n\leq7$. See \cite{V06b,VSS} and the discussion in
\cite[Section~1]{LWW18}. The restriction on the dimension is sharp.
In fact, Liu, Wang and Wei~\cite[Theorem~2]{LWW18} constructed a global
minimizer in $\R^8$ which is not one-dimensional. They also constructed
solutions whose free boundaries are close to the two sides of a tubular
neighborhood of a minimal hypersurface~\cite[Theorems~1 and~4]{LWW18}.
In $\R^9$, Kamburov~\cite[Theorem~1.1]{Kam} constructed a monotone
solution for which the two walls are nonplanar smooth graphs.
By a variational argument of Jerison and Monneau~\cite{JM}, Liu,
Wang and Wei~\cite[Theorem~3]{LWW18} also obtained monotone solutions
in $\R^9$.

For stable solutions of \eqref{eqn:1-1} in $\R^2$,
Wang~\cite[Theorem~1.2]{Wfb} proved the one-dimensional symmetry.
Moreover, if the active set is connected and the solution is stable
outside a compact set, then the energy in $B_R$ is bounded by $CR$
and the solution has only finitely many ends~\cite[Theorem~1.1]{Wfb}.
Du, Gui and Wang~\cite{DGW} classified the planar solutions with four
ends and showed that they are characterized by having Morse index one. For $n\leq3$,
Hamel, Liu, Sicbaldi, Wang and Wei~\cite[Theorem~16]{HLSWW} proved
a half-space theorem for \eqref{eqn:1-1}. More precisely, if
$|\nabla u|\leq1$ and $\{|u|<1\}$ is contained in a half-space, then
$u$ is one-dimensional.

Chan, Fern\'andez-Real, Figalli and Serra~\cite[Theorem~1.1]{CFFS}
proved that any stable classical solution of \eqref{eqn:1-1} in $\R^3$
is one-dimensional. They also obtained the same conclusion in $\R^4$
under the assumption that $\partial_4u>0$ in the active
set~\cite[Corollary~1.2]{CFFS}. A natural question is whether the
one-dimensional symmetry of global minimizers in dimensions up to
seven still holds if we only assume \eqref{eqn:1-2}.

Our main result is the following theorem.

\begin{theorem}\label{thm:1-1}
    Let $u$ be a classical solution of \eqref{eqn:1-1} in $\R^7$.
    If $u$ satisfies \eqref{eqn:1-2}, then $D^2u\equiv0$ in $V$.
    Moreover, there exist a unit vector $e\in\R^7$ and a continuous
    function $U\colon\R\to[-1,1]$ such that
    \begin{align*}
        u(x)=U(e\cdot x).
    \end{align*}
    If $u$ is nonconstant, then each connected component of $V$ is a slab
    $\{x\in\R^7:a<e\cdot x<a+2\}$ for some $a\in\R$, and the slope of
    $U$ on $(a,a+2)$ is either $1$ or $-1$.
\end{theorem}

We point out that in \textbf{Theorem~\ref{thm:1-1}} we do not impose any
condition on the number of connected components of $V$, the growth
of the energy at infinity or the size of the coordinate neighborhoods
of $\partial V$. By considering a solution in $\R^n$ as a function
in $\R^7$ which is independent of the last $7-n$ variables, we obtain
the same conclusion for $1\leq n<7$.
See \textbf{Corollary~\ref{cor:14-1}}.

\subsection{The classical Allen--Cahn equation}
To compare \textbf{Theorem~\ref{thm:1-1}} with the corresponding results
for a smooth potential, let $W(t)=(1-t^2)^2/4$. The classical
Allen--Cahn equation~\cite{AC79} is $\Delta v=W'(v)=v^3-v$.
De Giorgi~\cite{DG} conjectured that if $v$ is a bounded entire
solution and $\partial_nv>0$ in $\R^n$, then $v$ is one-dimensional,
at least for $n\leq8$. Ghoussoub and Gui~\cite{GG98} and Ambrosio
and Cabr\'e~\cite{AmbCab} proved the conjecture for $n=2$ and $n=3$,
respectively. Alberti, Ambrosio and Cabr\'e~\cite{AAC} extended the
result in $\R^3$ to more general nonlinearities. Under an additional
antisymmetry assumption, Ghoussoub and Gui~\cite{GG03} obtained
the one-dimensional symmetry in dimensions four and five.

Savin~\cite[Theorems~2.3 and~2.4]{Sav} proved the one-dimensional
symmetry of global minimizers for $n\leq7$ and of monotone solutions
for $n\leq8$ under the additional assumption that
$v(x',t)\to\pm1$ as $t\to\pm\infty$ for each $x'\in\R^{n-1}$.
For another proof of the flatness result for minimizers, we refer to
Wang~\cite{W17}. For $n\geq9$, del Pino, Kowalczyk and Wei~\cite{dPKW}
constructed counterexamples to the conjecture. Their construction and
that of Kamburov~\cite{Kam} for the free boundary problem use the
nonplanar entire minimal graph of Bombieri, De Giorgi and
Giusti~\cite{BDG}.

We recall the relation between monotonicity and stability. If
$w=\partial_n v>0$, then $\Delta w=W''(v)w$. By multiplying this
equation by $\phi^2/w$ and integrating by parts, for any
$\phi\in C_c^\infty(\R^n)$ we have
\begin{align*}
    \int_{\R^n}\bigl(|\nabla\phi|^2+W''(v)\phi^2\bigr)\dd x
    &=\int_{\R^n}\left|\nabla\phi-\frac{\phi}{w}\nabla w\right|^2\dd x
      \geq0.
\end{align*}
For the geometric form of the stability inequality, we refer to
Sternberg and Zumbrun~\cite{SZ} and Farina, Sciunzi and
Valdinoci~\cite{FSV}. In particular, by Modica's
estimate~\cite{M85}, we have $|\nabla v|^2\leq2W(v)$ for any
bounded entire solution. Hence the gradient is bounded, and in the
plane the one-dimensional symmetry of stable solutions follows
from \cite[Theorem~1.1]{FSV}.

In dimension three, Chan, Fern\'andez-Real, Figalli, Florit-Simon and
Serra~\cite{CFFFS} and Liu, Luo, Wang, Wei, Wei and Wu~\cite{LLWWW3}
independently proved the one-dimensional symmetry of bounded stable
solutions. As a consequence, they obtained the monotone case in dimension
four. If the energy in $B_R$ is bounded by $CR^{n-1}$ for $R\geq1$,
then the stability result was obtained in dimension four by Florit-Simon
and Serra~\cite{FlS} and in dimensions up to seven by Liu, Luo, Wang,
Wei, Wei and Wu~\cite{LLWWW7}. A recent preprint~\cite{OpenAI} reports
a proof of the stable case in dimension seven without an energy growth
assumption and of the monotone case in dimension eight.

Gui, Jin, Liu, Wang, Wei and Zhao~\cite[Theorem~1.1]{GJLWWZ}
proved an energy estimate in every dimension $n\geq1$ for a class
of smooth double-well potentials $W$ that includes the quartic
potential above. If $v$ is a solution of $\Delta v=W'(v)$ in $\R^n$
with $|v|\leq1$ and finite Morse index, then we have
\begin{align*}
    \int_{B_R(x)}\left(\tfrac12|\nabla v(y)|^2+W(v(y))\right)\dd y
        \leq CR^{n-1}\qquad(x\in\R^n,\ R>0).
\end{align*}
Here $C$ depends only on $v$, $n$ and $W$. As a consequence, they
obtained the one-dimensional symmetry of stable solutions for
$n\leq7$~\cite[Corollary~1.1]{GJLWWZ}.

In dimension eight, Pacard and Wei~\cite{PW} constructed nonplanar
stable solutions and Liu, Wang and Wei~\cite{LWW17} constructed
nonplanar global minimizers. Liu, Wang and Wei~\cite{LWW20} also
proved the stability of the saddle solution in dimensions $8$, $10$
and $12$. For this solution the zero level set is the cone
$\{(x',x'')\in\R^{n/2}\times\R^{n/2}:|x'|=|x''|\}$.

\subsection{Convergence of the transition layers}
The relation between the phase transition energy and the area functional
goes back to Modica and Mortola~\cite{MM} and Modica~\cite{M87}.
For uniformly bounded critical points with uniformly bounded energy, Hutchinson and
Tonegawa~\cite{HT} studied the varifold convergence of the interfaces.
In the absence of a volume constraint, the limiting varifold is stationary
and, after normalization, integral. For stable critical points, Tonegawa~\cite{To}
studied the stability inequality of the limit. Tonegawa and
Wickramasekera~\cite{TW} proved the regularity of its support in
ambient dimensions up to seven. For the relation between the second
inner variations of the approximating energies and that of area, we
refer to Le~\cite{Le11,Le15}.

For the free boundary problem, An-Lacroix and
Tashiro~\cite[Theorem~1.1]{AT} proved a corresponding varifold
convergence theorem under a uniform energy bound. To see the role
of this assumption, let $v_\varepsilon(y)=u(y/\varepsilon)$.
By the change of variables $y=\varepsilon x$, we have
\begin{align*}
    \int_{B_1}\left(\varepsilon|\nabla v_\varepsilon|^2+
          \frac{1}{\varepsilon}\mathbf1_{\{|v_\varepsilon|<1\}}\right)\dd y
    &=\varepsilon^6\mathcal J(u;B_{1/\varepsilon}).
\end{align*}
By \textbf{Example~\ref{ex:1-1}} below, the right hand side can grow
like $\varepsilon^{-1}$ even for a stable solution. For this reason,
we estimate the curvature on a single connected component of the
active set and take limits of the zero level sets with a chosen base
point.

For the smooth potential, Wang and Wei~\cite{WW} obtained uniform
second order estimates on the intermediate level sets of stable
solutions under assumptions on the gradient and the curvature.
Chodosh and Mantoulidis~\cite{CM} studied the curvature and the
separation of the sheets on three-dimensional manifolds.
For the free boundary problem, An-Lacroix~\cite[Theorem~1.1]{An}
obtained uniform H\"older estimates for the second fundamental form
of the level sets under a nondegeneracy assumption and an initial
curvature bound at the appropriate scale. In \textbf{Section~\ref{sec:9}},
we use the boundary conditions on both walls to estimate the derivatives
of the height function in a region of small curvature.

\subsection{The one-phase Bernoulli problem}
Let $x_0\in\partial V$ and $\sigma=u(x_0)$. By continuity, we may
choose a ball $D$ about $x_0$ such that $\sigma u>0$ in $D$. Let
$w=1-\sigma u$. In $D$, we have $\{w>0\}=V$, $\Delta w=0$ in
$\{w>0\}$ and $|\nabla w|=1$ on $\partial\{w>0\}$. This is the
one-phase problem of Alt and Caffarelli~\cite{AC}.

Let $\Psi_s$ be the flow of a smooth vector field with compact support
in $D$. Since $\Psi_s(D)=D$, for $u_s=u\circ\Psi_s^{-1}$ and
$w_s=w\circ\Psi_s^{-1}$ we have $\sigma u_s>0$ and
$w_s=1-\sigma u_s$ in $D$. Consequently,
\begin{align*}
    \int_D \bigl(|\nabla w_s|^2+\mathbf1_{\{w_s>0\}}\bigr)\dd x
    &=\int_D \bigl(|\nabla u_s|^2+\mathbf1_{\{|u_s|<1\}}\bigr)\dd x
      =\mathcal J(u_s;D).
\end{align*}
By differentiating twice at $s=0$, we obtain the one-phase stability
inequality in $D$ from \eqref{eqn:1-2}.

For minimizers of the one-phase problem, Weiss~\cite{Weiss} proved a
monotonicity formula and obtained partial regularity of the free
boundary. Caffarelli, Jerison and Kenig~\cite{CJK} excluded nonflat
minimizing cones in $\R^3$. Jerison and Savin~\cite{JS} proved that
a stable one-homogeneous solution with smooth free boundary away from
the origin is a half-plane solution for $n\leq4$. For the rectifiability
of the singular set of minimizers and that of the free boundary of
variational solutions, we refer to Edelen and Engelstein~\cite{EE}
and Kriventsov and Weiss~\cite{KrW}, respectively.

When the free boundary is a graph, De Silva and Jerison~\cite{DJ11}
obtained a gradient estimate for the graph. Engelstein,
Fern\'andez-Real and Yu~\cite{EFY} proved a Bernstein theorem for
solutions whose contact set is the subgraph of a continuous function
in a range of dimensions including $n\leq5$. In the plane, Jerison
and Kamburov~\cite{JK} studied the geometry of two nearby portions
of the free boundary. In our case, if $u(x_+)=1$ and $u(x_-)=-1$,
then $2=|u(x_+)-u(x_-)|\leq|x_+-x_-|$ by the Lipschitz estimate
in \textbf{Lemma~\ref{lem:2-1}}. Hence two portions of $\partial V$
at a distance less than two must belong to the same wall, provided
$u$ is constant on each portion.

For global classical stable solutions of the one-phase problem, the
one-dimensional symmetry in dimensions two, three and four was proved
by Kamburov and Wang~\cite{KW}, Chan, Fern\'andez-Real, Figalli and
Serra~\cite[Theorem~1.5]{CFFS} and Fern\'andez-Real and Serra~\cite{FRS},
respectively. Du, Gui, Wang, Yang and Zhao~\cite[Theorem~1.2 and
Corollary~1.1]{GWYZ} obtained the classification and a local Hessian
estimate for $2\leq n\leq6$. More precisely, if $w$ is a classical
stable one-phase solution in $B_{2R}(x_0)$ and
$x_0\in\partial\{w>0\}$, then
$\sup_{B_R(x_0)\cap\{w>0\}}|D^2w|\leq C_n/R$.

There is a difficulty in applying this argument in dimension seven.
De Silva and Jerison~\cite{DJ} constructed a one-homogeneous global
minimizer in $\R^7$ whose free boundary is singular at the origin.
De Silva, Jerison and Shahgholian~\cite{DJS} constructed global
minimizers with analytic free boundaries asymptotic to such a cone.
In particular, even for smooth free boundaries, the above local
Hessian estimate cannot hold for all stable one-phase solutions in
$\R^7$. Indeed, by fixing $x_0$ on the free boundary of one of these
nonflat minimizers and letting $R\to\infty$, we would obtain
$D^2w\equiv0$ in $\{w>0\}$, a contradiction.

For further results on stability and minimality of one-phase cones
with $O(n-k)\times O(k)$ symmetry, we refer to Firester, Tsiamis
and Wang~\cite{FTW1,FTW2}. If one blow-up has an isolated
singularity, uniqueness of the blow-up was proved for minimizers by
Engelstein, Spolaor and Velichkov~\cite{ESV} and for Lipschitz
stationary solutions by Carducci and Velichkov~\cite{CV}.
Engelstein, Restrepo and Zhao~\cite{ERZ} and Jeong~\cite{Jeong}
studied the behavior at infinity and the local regularity, respectively,
of solutions near strongly integrable minimizing cones.
In the present problem we use both values $u=1$ and $u=-1$.
In particular, in \textbf{Lemma~\ref{lem:6-1}} we prove that from
each point of a connected component one can find a point on each of
its two walls at a uniformly bounded distance.

\subsection{The stable Bernstein problem}
In order to prove \textbf{Theorem~\ref{thm:1-1}}, we also study the
flatness of stable minimal immersions. In the following discussion,
$n$ denotes the ambient dimension. Simons~\cite{Sim} proved that
a stable minimal hypercone with smooth closed connected link is flat
for $n\leq7$. In $\R^8$, Bombieri, De Giorgi and Giusti~\cite{BDG}
proved that the Simons cone is area minimizing. By the work of Hardt
and Simon~\cite{HS}, there are also smooth nonflat area-minimizing
hypersurfaces asymptotic to this cone.

Under the assumption of Euclidean volume growth, Schoen, Simon and
Yau~\cite{SSY} proved the flatness of complete two-sided stable
minimal immersions for $n\leq6$. In ambient dimension seven, the
embedded case follows from the regularity theory of Schoen and
Simon~\cite{SS}. Bellettini~\cite{Bel} treated the immersed case
under the same growth assumption. For the regularity theory of stable
integral varifolds of codimension one under a structural hypothesis,
we refer to Wickramasekera~\cite{Wic}.

Without a volume growth assumption, the flatness of complete two-sided
stable minimal surfaces in $\R^3$ was proved by do Carmo and
Peng~\cite{dCP}, Fischer-Colbrie and Schoen~\cite{FCS} and
Pogorelov~\cite{Pog}. The corresponding results in $\R^4$, $\R^5$
and $\R^6$ were obtained by Chodosh and Li~\cite{CL24}, Chodosh,
Li, Minter and Stryker~\cite{CLMS} and Mazet~\cite{Maz},
respectively. In $\R^7$, Hong, Li and Wang~\cite[Theorem~1.1]{HLW}
proved that any complete two-sided stable minimal immersion of
dimension six is flat.

In our case, the limiting immersion is obtained away from a closed
set $S$ and may be incomplete with respect to its induced metric.
For regularity and compactness results in the presence of a small
singular set, we refer to Hong, Li and Wang~\cite{HLW24} and Minter
and Xiao~\cite{MX}. In particular, the local extension theorem
in \cite[Theorem~A]{MX} assumes that the immersion is proper away
from the singular set. In our problem, we do not know whether the
inverse image of a compact subset of $\R^7\setminus S$ is compact.
Instead, we obtain completeness with respect to a metric which depends
on the distance to $S$. More precisely, we prove the following result.

\begin{theorem}\label{thm:1-2}
    Let $S\subset\R^7$ be nonempty and closed with $\HH^2(S)=0$.
    Let $\iota\colon M^6\to\R^7\setminus S$ be a smooth, connected,
    two-sided stable minimal immersion without boundary. The induced metric
    and the distance function are defined by
    $g_M=\iota^*g_{\mathrm{eucl}}$ and $d(x)=\dist(\iota(x),S)$.
    If $d^{-2}g_M$ is complete, then the second fundamental form vanishes identically on $M$.
\end{theorem}

Here an immersion is said to be two-sided if there exists a smooth
unit normal on $M$. By the definition of $g_M$, we have
$|v|_{g_M}=|d\iota_x(v)|$ for any $v\in T_xM$. In particular, for
any piecewise smooth curve $\gamma$ in $M$, we have
\begin{align*}
    L_{g_M}(\gamma)=\int |(\iota\circ\gamma)'(t)|\dd t,\qquad
    L_{d^{-2}g_M}(\gamma)=
          \int\frac{|(\iota\circ\gamma)'(t)|}{d(\gamma(t))}\dd t.
\end{align*}
The distance between two points in either metric is the infimum of
the corresponding lengths of the curves joining them. The completeness
assumption in \textbf{Theorem~\ref{thm:1-2}} means that every Cauchy sequence
with respect to the second distance converges in $M$.

By the stability of the immersion we mean that
\begin{align*}
    \int_M |\mathrm{II}|^2\phi^2\dd V\leq\int_M|\nabla\phi|^2\dd V
               \qquad(\phi\in C^\infty_c(M)).
\end{align*}
Here the second fundamental form $\mathrm{II}$, the gradient and the
volume element are taken with respect to $g_M$. The immersion need
not be one-to-one or proper, and we make no assumption on its volume
growth.

If $S=\{0\}$, then $d(x)=|\iota(x)|$ and $d^{-2}g_M$ is the
conformal metric used by Gulliver and Lawson~\cite{GL}. For
applications of conformal changes of metric to the stable Bernstein
problem in $\R^4$, we refer to Chodosh and Li~\cite{CL23} and
Catino, Mastrolia and Roncoroni~\cite{CMR}.

In the proof of \textbf{Theorem~\ref{thm:1-2}}, we use integrals over
the level sets of a Green function. For monotonicity formulas for
such integrals on manifolds with nonnegative Ricci curvature, see
Colding~\cite{Col} and Colding and Minicozzi~\cite{CoM}.
For a minimal hypersurface in Euclidean space, the Gauss equation
implies that the Ricci curvature is nonpositive. In this case the
stability inequality is important in estimating the curvature terms.
See Chodosh and Li~\cite{CL24} and Cabr\'e, Catino, Mari, Mastrolia
and Roncoroni~\cite{CCMMR} for two applications of Green functions
in dimension four. We use the pointwise inequalities of Hong, Li and
Wang~\cite{HLW}. In \textbf{Sections~\ref{sec:10}--\ref{sec:12}}, we
justify the integrations near $S$ and at infinity.

\subsection{An example with infinitely many components}

The following example shows that a stable solution in
\textbf{Theorem~\ref{thm:1-1}} may have infinitely many active components and
that its energy in $B_R$ may grow like $R^7$.

\begin{example}\label{ex:1-1}
    Let $u(x)=U(x_7)$, where the function $U$ is defined by
    \begin{align*}
        U(s)=s\quad(-1\leq s\leq1),\qquad U(s)=1\quad(1\leq s\leq2),
        \qquad U(s+3)=-U(s).
    \end{align*}
    Since $U$ is continuous and piecewise affine with $|U'|\leq1$ almost
    everywhere, we have $u\in H^1_{\mathrm{loc}}(\R^7)$. Moreover, the
    connected components of $V$ and the corresponding gradients are
    \begin{align*}
        3k-1<x_7<3k+1,\qquad \nabla u=(-1)^k e_7,\qquad k\in\mathbb Z.
    \end{align*}
    Since these slabs have pairwise disjoint closures and $u$ is affine
    with unit slope on each of them, $u$ is a classical solution of
    \eqref{eqn:1-1}.

    We now show that $u$ is stable. On any one of the slabs, let $w$ agree
    with $u$ and extend $w$ by its constant boundary values to the two
    complementary half spaces. If $\sigma=\partial_7 w$ in the slab and
    $v=w\circ\Psi_s^{-1}$, then
    \begin{align*}
        \mathcal J(v;\Omega)\geq2\sigma\int_\Omega\partial_7v
              =2\sigma\int_\Omega\partial_7w=\mathcal J(w;\Omega).
    \end{align*}
    Indeed, the difference between the first two expressions is
    $\int_{\{|v|<1\}\cap\Omega}|\nabla v-\sigma e_7|^2$. Since
    $v-w$ has compact support in $\Omega$, we have
    $\int_\Omega\partial_7(v-w)=0$, which proves the first equality.
    The last equality follows from $\nabla w=\sigma e_7$ in the slab
    and $\nabla w=0$ almost everywhere outside it.

    Since the images of the slabs under $\Psi_s$ are pairwise disjoint
    and only finitely many slabs meet $\supp Y$, by summing the above
    inequalities we obtain that $\mathcal J(u\circ\Psi_s^{-1};\Omega)$
    attains its minimum at $s=0$. To see that this function is twice
    differentiable at $0$, let $J_s=\det D\Psi_s$. By a change of
    variables, we have
    \begin{align*}
        \mathcal J(u\circ\Psi_s^{-1};\Omega)=
        \int_{V\cap\Omega} \bigl(|(D\Psi_s)^{-t}\nabla u|^2+1\bigr)J_s\,dx.
    \end{align*}
    For $|s|$ sufficiently small, $J_s$ is bounded away from zero and
    the first two derivatives of the integrand with respect to $s$ are
    uniformly bounded. By differentiating under the integral sign, we
    obtain \eqref{eqn:1-2}.

    Finally, the energy density is periodic in $x_7$ with period three
    and mean value $(2\cdot2+0\cdot1)/3=4/3$. On each line parallel to
    the $x_7$-axis, the part of the chord of $B_R$ left over after counting
    the full periods has length less than three. Since the absolute
    difference between the energy density and its mean is at most $4/3$,
    by integrating over the horizontal disk we obtain
    \begin{align*}
        \left|\mathcal J(u;B_R)-\tfrac43|B_R|\right|
            \leq 3\cdot\tfrac43 |B_1^6|R^6.
    \end{align*}
\end{example}

\subsection{The main estimate}
Let $C$ be any connected component of $V$ and let $h=|D^2u|$.
In \textbf{Example~\ref{ex:1-1}}, although the energy of $u$ in $B_R$ grows
like $R^7$, we have $h\equiv0$ on every component. This observation
leads us to estimate an integral involving $h$ on $C$. More precisely,
we will construct an increasing function $H$ such that $H(h)=h^{3.06}$
for $h$ sufficiently small, $H(h)>0$ for $h>0$, and
\begin{align}\label{eqn:1-3}
    \int_{C\cap B_R(z)} H(h)h^2\,dx\leq C_*R^{1.94}.
\end{align}
To explain the choice of the exponent $1.94$, let $z\in\R^7$ and
$R>0$. The new variables and the rescaled function are defined by
\begin{align*}
    Y=(x-z)/R,\qquad u_R(Y)=R^{-1}u(z+RY).
\end{align*}
Then
\begin{align*}
    \nabla_Yu_R=\nabla_xu,\qquad D_Y^2u_R=R D_x^2u,\qquad
    |u_R|<1/R\quad\textnormal{in the rescaled active set}.
\end{align*}
For a pure power $h^P$, the change of variables is
\begin{align*}
    \int_{B_1\cap (C-z)/R}|D_Y^2u_R|^P\dd Y
           =R^{P-7}\int_{B_R(z)\cap C}h^P\dd x.
\end{align*}
Since $H(h)h^2=h^{5.06}$ for $h$ sufficiently small, the corresponding
power of $R$ in \eqref{eqn:1-3} is $7-5.06=1.94$. For large values of
$h$, we will use a different weight.

The fact that $1.94<2$ is important for two reasons. By
\eqref{eqn:1-3}, after a suitable choice of centers and radii, the
limiting set of points of large curvature can be covered locally by
$O(r^{-1.95})$ balls of radius $r$. On the one hand, we will show
that the value of each limiting angular measure on such a ball is
$O(r^2)$. On the other hand, if a cutoff function on a six-dimensional
disk of radius $r$ has gradient of order $r^{-1}$, then the integral
of the fourth power of its gradient is $O(r^6r^{-4})=O(r^2)$.
In both cases, the sum over the covering is of order
$r^{2-1.95}=r^{0.05}$, which tends to zero as $r\to0$.
For an immersion with several sheets, we use the weighted estimate
in \textbf{Lemma~\ref{lem:10-1}} in place of the volume estimate for a disk.

\subsection{Notation}
Throughout this paper, $B_r(x)$ denotes the Euclidean ball with center $x$
and radius $r$, unless another metric is specified. We write $B_r=B_r(0)$.
The symbol $\HH^k$ denotes $k$-dimensional Hausdorff measure.
We use $\HH^2(S)=0$ in its covering form. Given $\epsilon,\delta>0$,
one can cover $S$ by balls of radii $r_i<\delta$ with
$\sum_i r_i^2<\epsilon$. Integrals on a smooth surface use its
induced area. All matrix and tensor norms are Euclidean unless a
different norm is indicated.

For convenience, we list below the notation used in the two parts of
the proof. We denote the second fundamental form of a regular level
of $u$ by $A_\Sigma$ and that of a limiting immersion by $A$.
In \textbf{Sections~\ref{sec:13} and~\ref{sec:14}}, we use $M$ for the
limiting manifold and write the Hessian of a rescaled function $U_j$
as $D_Y^2U_j$.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & \textbf{Sections~\ref{sec:2}--\ref{sec:9}}
       & \textbf{Sections~\ref{sec:10}--\ref{sec:12}}\\
\midrule
$p$& gradient $\nabla u$ & length $|\nabla\log G|$\\
$M$& Hessian $D^2u$& six-dimensional manifold\\
$A$& positive scalar in a test & second fundamental form\\
$T$& third derivatives of $u$& covariant derivative of $A$\\
$G$& scalar test on $C$& positive Green function on $M$\\
\bottomrule
\end{tabular}
\end{center}
In estimates $K$ and $C_*$ denote positive constants that may change between
estimates. A subscript records a dependence when it matters. We use
interior estimates, the maximum principle and local boundary estimates
for linear elliptic equations as in \cite[Chapters~2--4, 6 and 8]{GT}.
For the area and coarea formulas, and for Sobolev functions on level
sets, we use \cite[Chapters~3--5]{EG}. We write out the forms used below.

All the decimals in this paper represent exact rational numbers.
The only computation for which we use a computer is the verification
of the polynomial identities and the signs of the integers in
\textbf{Lemma~\ref{lem:3-1}}. The supplementary file \texttt{verify.py}
contains the program and all the integer data.

\subsection{Organization of the paper}
This paper is organized as follows. In \textbf{Sections~\ref{sec:2}--\ref{sec:5}},
we prove \eqref{eqn:1-3}. We first derive a scalar stability inequality
on $C$. To estimate the boundary integral for a test function $G$,
we construct a vector field whose normal component agrees with the
integrand on both walls. We first change the vector field while keeping
the power of $h$ fixed, and then vary the power. By using
$1-|\nabla u|^2$ as a test function, we estimate the error terms.

In \textbf{Sections~\ref{sec:6}--\ref{sec:8}}, we consider the points at which
$h\geq\gamma$ for a fixed small $\gamma>0$. Near each such point, we
obtain positive lower bounds for the integral in \eqref{eqn:1-3} and
for the angular deviation from any given line. For a finite family
of directions, we normalize the angular integrals separately and choose
the same centers and radii for all the directions. By the stress
identity, the limiting angular measures vanish on the limiting set
of points of large curvature.

In \textbf{Section~\ref{sec:9}}, we study the two walls in a region of small
curvature. By writing the height as a function of the phase and using
the boundary conditions at both ends of the phase interval, we obtain
estimates independent of the length of the rescaled interval.

In \textbf{Sections~\ref{sec:10}--\ref{sec:12}}, we prove \textbf{Theorem~\ref{thm:1-2}}.
We construct cutoff functions for which the integral of the fourth
power of the gradient against the Green function is small. At the
limiting exponent, we use the weighted Cauchy--Schwarz inequality to
compare the integral of $|\nabla G|$ on a level of the Green function
with the contribution from the pole.

In \textbf{Section~\ref{sec:13}}, we prove that the limiting immersions of the
zero level sets are stable. By \textbf{Theorem~\ref{thm:1-2}}, they are flat.
In \textbf{Section~\ref{sec:14}}, we show that if two limiting planes are
not parallel, then two portions of the same regular level set must
intersect transversely, which is impossible. For a direction close
to the common normal, the corresponding angular measure must vanish
also outside the limiting set of points of large curvature. This
contradicts the choice of the centers and radii and completes the
proof of \textbf{Theorem~\ref{thm:1-1}}. Finally, in \textbf{Appendix~\ref{app:A}},
we describe the computations in \texttt{verify.py} and work out
one of the identities explicitly.

\begin{center}
\begin{minipage}{\linewidth}
\centering\small
\textit{Proof of \textbf{Theorem~\ref{thm:1-1}} by contradiction}\par
\medskip
\begin{tikzpicture}[font=\small,>=Stealth,
 every node/.style={align=center,inner sep=2pt}]
 \node (start) at (0,0) {Suppose that $D^2u(x)\ne0$ for some $x\in C$.};
 \node (mid) at (0,-1.16) {
   The rescaled points of large curvature approach a set $S$ with $\HH^2(S)=0$.\\
   For each direction in a finite list, we obtain a limiting angular measure $\lambda_i$.};
 \node (one) at (-3.65,-2.96) {
   \textcolor{ink}{\textbf{Sections~\ref{sec:2}--\ref{sec:8}}}\\[2pt]
   By the growth bound and the stress identity,\\[1pt]
   $\lambda_i(\R^7\setminus S)>0$ for every $i$.};
 \node (two) at (3.65,-2.96) {
   \textcolor{ink}{\textbf{Sections~\ref{sec:9}--\ref{sec:14}}}\\[2pt]
   Since the limiting planes are parallel,\\[1pt]
   $\lambda_i(\R^7\setminus S)=0$ for some $i$.};
 \draw[ink,->,shorten >=2pt,shorten <=2pt] (start.south)--(mid.north);
 \draw[ink,->,shorten >=2pt,shorten <=2pt] ([xshift=-1cm]mid.south)--(one.north);
 \draw[ink,->,shorten >=2pt,shorten <=2pt] ([xshift=1cm]mid.south)--(two.north);
\end{tikzpicture}
\end{minipage}
\end{center}

\section{The two walls and scalar stability}\label{sec:2}

In this section, we derive the scalar stability inequality on a single
connected component of $V$. In particular, we will see how the boundary
integrals on the two walls enter this inequality.

Throughout \textbf{Sections~\ref{sec:2}--\ref{sec:9}}, let $u$ be a classical
solution of \eqref{eqn:1-1} satisfying \eqref{eqn:1-2}.
If $V=\varnothing$, then $u$ is constant by continuity. If $V=\R^7$,
then $u$ is a bounded harmonic function in $\R^7$. By Liouville's
theorem, $u$ is also constant. In the following, we assume that
$\varnothing\ne V\ne\R^7$ and let $C$ be any connected component of $V$.
Since $\partial C\ne\varnothing$ and $|u|=1$ on $\partial C$, $u$
is nonconstant in $C$.

Let $\nu$ be the unit outward normal to $\partial C$. Since $\partial C$
is smooth and $\sigma=u|_{\partial C}$ is locally constant with values
in $\{-1,1\}$, by the boundary regularity for harmonic functions
\cite[Chapter~6]{GT}, we have $u\in C^\infty(\overline C)$ locally
from the side of $C$. For convenience, let's define
\begin{gather*}
    p=\nabla u,\quad g=|p|,\quad q=1-g^2,\quad M=D^2u,\quad
    h=|M|,\quad T=D^3u,\quad b=-\Div_{\partial C}\nu,\\
    a=1+g^2,\qquad {\mathcal T}=aI-2p\otimes p .
\end{gather*}
For example,
\begin{align*}
    h^2=\sum_{i,j=1}^7 u_{ij}^2,\quad
    |T|^2=\sum_{i,j,k=1}^7u_{ijk}^2,\qquad
    (Mp)_i=\sum_{j=1}^7 u_{ij}u_j.
\end{align*}
In particular, since $u_{12}=u_{21}$, the term $u_{12}^2$ occurs
twice in $h^2$. In the following, we use the summation convention
for repeated coordinate indices. If two tensors $E$ and $F$ have the
same rank, then $E:F$ denotes the sum of the products of their
corresponding entries. If their ranks are different, we sum over
the indicated common indices. For example,
$(M:T)_i=\sum_{j,k}M_{jk}T_{ijk}$.

Unless otherwise stated, an integral without a domain in the argument
on $C$ is taken over $C$. For a surface integral, we always indicate
the surface of integration. A test function with compact support in
$\overline C$ may be nonzero on either wall.

\begin{lemma}\label{lem:2-1}
    Let $u$ and $C$ be as above. Then $u$ is $1$-Lipschitz in $\R^7$.
    The critical set $\{x\in C:p(x)=0\}$ has locally finite $\HH^5$
    measure in $C$ and hence has zero Lebesgue measure. In $C$ we have
    $g\leq1$, $\Delta q=-2h^2$ and $\Div{\mathcal T}=0$.
    Moreover, on $\partial C$ we have
    \begin{align*}
        p=\sigma\nu,\quad M\nu=\sigma b\nu,\quad
        \partial_\nu g=b\geq0,\quad {\mathcal T}\nu=0.
    \end{align*}
    For any Lipschitz function $\varphi$ with compact support in $\overline C$, we have
    \begin{equation}\label{eqn:2-1}
        \begin{aligned}
        \int_{\partial C}b\varphi^2&\leq \int |\nabla\varphi|^2,\\
        \int (h^2-|\nabla g|^2)\varphi^2&\leq \int g^2|\nabla\varphi|^2,
        \qquad
        \int h^2\varphi^2\leq 7\int g^2|\nabla\varphi|^2 .
        \end{aligned}
    \end{equation}
    In any dimension, if two smooth families of diffeomorphisms
    start from the identity, agree with it outside a fixed compact
    subset of $\Omega$ and have the same velocity at zero, then
    their second inner variations at a classical solution agree.
\end{lemma}

\begin{proof}

    We first compare \eqref{eqn:1-2} with the stability condition in
    \cite[Definition~10.1 and (3.3)]{CFFS}. We then apply the geometric
    inequality in that paper and use the boundary conditions on both walls.

    \proofpart{The second variation}
    In the above definition, the maps are of the form $F_t(x)=x+tX(x)$.
    More generally, let $F_t=\id+tX+t^2Z/2+o(t^2)$ be a smooth family
    of diffeomorphisms which agree with the identity outside a fixed compact
    subset of $\Omega$, where the expansion holds in $C^1$.
    Let $B_t=DF_t\circ F_t^{-1}$. Since
    $F_t^{-1}(y)=y-tX(y)+O(t^2)$, by making the change of variables
    $y=F_t(x)$ and expanding $B_t$ at $t=0$, we obtain
    \begin{align*}
        \mathcal J(u\circ F_t;\Omega)
         &=\int_{V\cap\Omega}\frac{|B_t^t p|^2+1}{\det B_t}\dd y,\\
        B_t&=I+tDX+\tfrac12t^2(DZ-2D^2X[X,\cdot])+o(t^2).
    \end{align*}
    Here the superscript $t$ on a matrix denotes its transpose. The first
    two derivatives of the integrand with respect to $t$ are bounded by
    $K(1+|p|^2)$ for small $|t|$, since $\det B_t$ is bounded away from
    zero. Hence we can differentiate under the integral sign. Since the
    derivative of the integrand with respect to the matrix at $I$ in the
    direction $H$ is $2(p\otimes p):H-a\tr H=-\mathcal T:H$, the only
    term involving $Z$ in the second variation is the first variation in
    the direction $Z$. By stationarity \cite[Section~10.1]{CFFS}, this
    term vanishes. Indeed, by the identities for $\mathcal T$ proved in
    part (c) below using only \eqref{eqn:1-1}, we have
    \begin{align*}
        \int_{V\cap\Omega}\mathcal T:DZ
        =\int_{\partial V\cap\Omega} Z\cdot\mathcal T\nu
          -\int_{V\cap\Omega} Z\cdot\Div\mathcal T=0.
    \end{align*}
    Consequently, if two families have the same velocity at $t=0$, then
    their second variations agree. In particular, by taking $F_t$ to be
    the inverse flow of $-X$, we obtain the equivalence of the two stability
    conditions. This comparison holds in every dimension, including
    dimension one, since it uses only $\Div\mathcal T=0$ in the active
    set and $\mathcal T\nu=0$ on its boundary.

    \proofpart{The geometric inequality}
    By \cite[Lemma~10.4]{CFFS}, we have $g\leq1$ in $C$. Since the weak
    gradient of $u$ vanishes almost everywhere on $\{u=1\}\cup\{u=-1\}$,
    it follows that $u$ is $1$-Lipschitz in $\R^7$.

    For any $x\in C$ with $g(x)>0$, let $\Sigma$ be the level surface
    through $x$ and let $N=p/g$. With respect to an orthonormal tangent
    frame $\tau_1,\ldots,\tau_6$, the second fundamental form is defined by
    $(A_\Sigma)_{ij}=-\langle D_{\tau_i}N,\tau_j\rangle$.
    By \cite[Lemma~10.2 and Remark~10.3]{CFFS}, we have
    \begin{align}\label{eqn:2-2}
        \int_{\{g>0\}}\big(g^2|A_\Sigma|^2+|\nabla_\Sigma g|^2\big)\zeta^2
                         \leq\int_C g^2|\nabla\zeta|^2.
    \end{align}
    Here $\zeta$ is any Lipschitz function with compact support in
    $\overline C$. To see how to apply the cited inequality on $C$ alone,
    let $L$ be a Lipschitz constant of $\zeta$. Since $V$ lies locally
    on one side of $\partial V$, each point of $\supp\zeta$ has an open
    neighborhood which meets no other component of $V$. Let $O$ be the
    union of finitely many such neighborhoods covering $\supp\zeta$.
    Choose $\chi\in C_c^\infty(O)$ with $\chi=1$ on $\supp\zeta$.
    The test function on $\R^7$ is defined by
    \begin{align*}
        Z(x)=\chi(x)\inf_{y\in\overline C}\big(\zeta(y)+L|x-y|\big).
    \end{align*}
    The infimum is $L$-Lipschitz by the triangle inequality. For
    $x\in\overline C$, we have $\zeta(y)+L|x-y|\geq\zeta(x)$, with
    equality at $y=x$. Hence $Z=\zeta$ on $\overline C$ and $Z=0$
    on $V\setminus C$. Since \cite[Lemma~10.2]{CFFS} allows compactly
    supported Lipschitz test functions, applying it to $Z$ yields
    \eqref{eqn:2-2}.

    By differentiating $p=gN$ with respect to the orthonormal frame
    $\tau_1,\ldots,\tau_6,N$, we obtain
    \begin{align}\label{eqn:2-3}
        M=\begin{pmatrix}
        -g A_\Sigma&\nabla_\Sigma g\\
        (\nabla_\Sigma g)^t&\partial_Ng
        \end{pmatrix},
        \qquad h^2-|\nabla g|^2=g^2|A_\Sigma|^2+|\nabla_\Sigma g|^2.
    \end{align}
    Since $\tr M=\Delta u=0$, for any eigenvalue $\lambda_i$ of $M$ we have
    \begin{align*}
        \lambda_i^2=\Big(\sum_{j\ne i}\lambda_j\Big)^2
                   \leq6(h^2-\lambda_i^2),\qquad
        |\nabla g|^2=|MN|^2\leq\tfrac67h^2.
    \end{align*}
    Since $h^2-|\nabla g|^2\geq h^2/7$, by \eqref{eqn:2-2} and
    \eqref{eqn:2-3} we obtain the two inequalities in the second line
    of \eqref{eqn:2-1}. Here we have used the fact that the critical
    set has Lebesgue measure zero, as we will see in part (e).

    \proofpart{The identities on the two walls}
    Since $u$ is constant on each wall and $|\nabla u|=1$ on $\partial C$,
    $p$ is a unit normal there. If $u=1$, then $u$ decreases in the inward
    normal direction. If $u=-1$, then $u$ increases in this direction.
    Consequently, on both walls we have $p=\sigma\nu$.

    By differentiating this identity along any tangent vector $\tau$,
    we obtain $M\tau=\sigma D_\tau\nu$. Since
    $\nu\cdot D_\tau\nu=\frac12D_\tau|\nu|^2=0$, with respect to an
    orthonormal basis $\tau_1,\ldots,\tau_6,\nu$ we have
    \begin{align*}
        \tau_i\cdot M\nu &=\nu\cdot M\tau_i=0,\\
        0=\tr M&=\nu\cdot M\nu
              +\sigma\sum_{i=1}^6\tau_i\cdot D_{\tau_i}\nu
             =\nu\cdot M\nu-\sigma b,\\
        \partial_\nu g&=g^{-1}p\cdot M\nu=b .
    \end{align*}
    Since $g\leq1$ and $g=1$ on the wall,
    $b=\lim_{t\downarrow0}(1-g(x-t\nu))/t\geq0$.
    By differentiating $q$ and $\mathcal T$ in $C$, we obtain
    \begin{align*}
        \Delta q=-2|M|^2-2p\cdot\nabla\Delta u,\qquad
        \partial_i\mathcal T_{ij}=2M_{ij}p_i-2(\Delta u)p_j-2p_iM_{ij}=0.
    \end{align*}
    Since $p=\sigma\nu$ on $\partial C$, we have
    $\mathcal T\nu=2\nu-2p(p\cdot\nu)=0$ there.
    If $p\ne0$, then the eigenvalues of $\mathcal T$ are
    $a-2g^2=q$ on $\R p$ and $a$ on its six-dimensional orthogonal
    complement. If $p=0$, then all seven eigenvalues are one.
    In both cases we have
    \begin{align}\label{eqn:2-4}
        0\leq{\mathcal T}\leq aI,\qquad \tr{\mathcal T}=6a+q.
    \end{align}

    \proofpart{The boundary integral}
    We first prove the first inequality in \eqref{eqn:2-1} under the
    additional assumption that $\varphi$ vanishes in a neighborhood of
    $\{p=0\}$. Let $\zeta=\varphi/g$ on $\{g>0\}$ and $\zeta=0$ near
    the critical set. Since $\Delta(g^2)=2h^2$, we have
    $g\Delta g=h^2-|\nabla g|^2$ wherever $g>0$. By integration by parts,
    we obtain
    \begin{align*}
        \int|\nabla\varphi|^2
          &=\int g^2|\nabla\zeta|^2+\int\nabla g\cdot\nabla(g\zeta^2)\\
          &=\int g^2|\nabla\zeta|^2-\int (h^2-|\nabla g|^2)\zeta^2
                                        +\int_{\partial C}b\varphi^2 .
    \end{align*}
    Since $g=1$ and $\partial_\nu g=b$ on both walls, the boundary
    integrand is $b\varphi^2$. By \eqref{eqn:2-2} and \eqref{eqn:2-3},
    the difference of the first two integrals in the last line is
    nonnegative. This proves the desired inequality for $\varphi$.

    \proofpart{Approximation at critical points}
    Let $E=\supp\varphi\cap\{p=0\}$. Since $g=1$ on $\partial C$, we
    have $E\Subset C$. We claim that $\HH^5(E)<\infty$. Indeed, we
    can cover $E$ by finitely many balls whose doubles lie in $C$.
    In the local estimate for the critical set of a nonconstant harmonic
    function \cite[Theorem~1.21]{CNV}, the coefficient matrix in our
    case is the identity and the first order coefficient is zero. The
    frequency on each of the larger balls is finite. To see this, the
    denominator at a center $z$ and radius $r$ is
    $\int_{\partial B_r(z)}(u-u(z))^2$. If this integral were zero, then
    by the maximum principle and unique continuation, $u$ would be constant
    in $C$, a contradiction. More precisely, if $\overline B_{2r}(z)\subset C$
    and $v(y)=u(z+2ry)-u(z)$, then
    \begin{align*}
        \frac{\int_{B_1}|\nabla v|^2}{\int_{\partial B_1}v^2}
        &=\frac{2r\int_{B_{2r}(z)}|\nabla u|^2}
                {\int_{\partial B_{2r}(z)}(u-u(z))^2}<\infty,\\
        \HH^5(\{p=0\}\cap B_r(z))
        &=(2r)^5\HH^5(\{\nabla v=0\}\cap B_{1/2})<\infty .
    \end{align*}
    The finite covering proves the claim. By exhausting $C$ by compact
    subsets, we also obtain $|\{p=0\}\cap C|=0$.

    Since $5=7-2$, by \cite[Theorems~4.15 and 4.16]{EG}, $E$ has zero
    $2$-capacity. Let $\psi_j\in C^\infty_c(\R^7)$ satisfy
    $\psi_j\geq1$ near $E$ and $\|\nabla\psi_j\|_2\to0$.
    Choose $0\leq\xi\leq1$ in $C^\infty_c(C)$ equal to one near $E$.
    By H\"older's inequality and the Sobolev inequality in $\R^7$,
    with $D=\supp\xi$, we have
    \begin{align*}
         \|\psi_j\|_{L^2(D)}
         &\leq |D|^{1/7}\|\psi_j\|_{L^{14/5}(\R^7)}
           \leq K|D|^{1/7}\|\nabla\psi_j\|_{L^2(\R^7)}\to0.
    \end{align*}
    Hence the Lipschitz functions
    $\chi_j=\xi\min(1,\max(0,\psi_j))$ equal one near $E$ and satisfy
    \begin{align*}
         \|\chi_j\|_{H^1(C)}
           \leq (1+\|\nabla\xi\|_\infty)\|\psi_j\|_{L^2(D)}
                   +\|\nabla\psi_j\|_2\to0.
    \end{align*}
    Since $\supp\chi_j\Subset C$, we have
    \begin{align*}
        \varphi_j=(1-\chi_j)\varphi,\quad
        \varphi_j|_{\partial C}=\varphi|_{\partial C},\quad
        \|\varphi_j-\varphi\|_{H^1}\leq
              2\|\varphi\|_{W^{1,\infty}}\|\chi_j\|_{H^1}\to0.
    \end{align*}
    By applying part (d) to $\varphi_j$ and letting $j\to\infty$, we
    obtain the first inequality in \eqref{eqn:2-1} for $\varphi$. This
    completes the proof of the lemma.
\end{proof}

\section{A vector field for the full range of the gradient}\label{sec:3}

In this section we construct a vector field in order to estimate the Hessian of $u$. We first
explain how to use the stability inequality for this purpose.

\subsection{An integral inequality}
Let $G$ be a smooth function and $K$ be a smooth vector field on $\overline C$. Let's assume
for the moment that
\begin{align*}
    K\cdot\nu=bG^2\quad\textnormal{on }\partial C.
\end{align*}
Then for any compactly supported cutoff function $\eta$, by the divergence theorem and the
stability inequality, we have
\begin{align*}
    \int_C\eta^2\Div K
      &=\int_{\partial C}b(\eta G)^2-2\int_C\eta K\cdot\nabla\eta\\
      &\leq\int_C|\nabla(\eta G)|^2-2\int_C\eta K\cdot\nabla\eta
                                     \qquad\textnormal{by \eqref{eqn:2-1}} .
\end{align*}
By expanding $|\nabla(\eta G)|^2$ and rearranging the above inequality, we obtain the
following estimate which we will use in \textbf{Section~\ref{sec:5}}.
\begin{align}\label{eqn:3-1}
    \int\eta^2(\Div K-|\nabla G|^2)
    \leq\int G^2|\nabla\eta|^2+2\int\eta(G\nabla G-K)\cdot\nabla\eta.
\end{align}
Since each term on the right hand side contains $\nabla\eta$, it remains to find $G$ and $K$
such that we can estimate $\Div K-|\nabla G|^2$ from below in terms of the Hessian of $u$.

\subsection{Normalization of the derivatives}
For $h>0$, let's define
\begin{align*}
    B=M/h,\quad D=T/h^2,\quad v_i=B_{jk}D_{ijk}=\partial_i h/h^2,\quad
    t=g^2,\quad s_j=\tr B^j.
\end{align*}
Indeed, by differentiating $h^2=|M|^2$, we have
\begin{align*}
    h\,\partial_i h=\tfrac12\partial_i(M_{ab}M_{ab})=M_{ab}T_{iab},
    \qquad \partial_i h=h^2v_i.
\end{align*}
Since $\sum_a u_{aa}=0$ and $\sum_a u_{iaa}=0$, we know that $B$ and $D$ are symmetric and
trace-free. Moreover, by the Cauchy--Schwarz inequality, we have
\begin{align*}
    |B|=1,\quad |v|^2=\sum_i(B_{ab}D_{iab})^2
       \leq |B|^2\sum_{i,a,b}D_{iab}^2=|D|^2.
\end{align*}
We use the subscripts of $D$ to indicate the indices over which we sum. For example, we have
\begin{align*}
    (D_p)_{ij}=D_{ija}p_a,\qquad
    (D_{pp})_i=D_{iab}p_a p_b,\qquad (B^2:D)_i=(B^2)_{ab}D_{iab}.
\end{align*}
For a vector $J$ and a positive scalar $A$, the expression
$\mathcal B_k(J,A)$ is defined by
\begin{align}\label{eqn:3-2}
    \mathcal B_k(J,A)=
    \frac{\Div(h^{2k+1}J)-|\nabla(h^k\sqrt A)|^2}{h^{2k+2}}.
\end{align}

If $G=h^k\sqrt A$ and $K=h^{2k+1}J$, then by the above definition and the boundary condition
on $K$, we have
\begin{align*}
    \Div K-|\nabla G|^2=h^{2k+2}\mathcal B_k(J,A),\qquad
    J\cdot\nu=(b/h)A.
\end{align*}
We are going to choose $A=A(p,B)$ and $J$ affine in $D$. If $\mathcal B_k(J,A)\geq
c(1+|D|^2)$, then $\Div K-|\nabla G|^2$ in \eqref{eqn:3-1} is bounded from below by
\begin{align*}
      c\,h^{2k+2}(1+|D|^2)
    =c\,h^{2k}(h^2+|T|^2/h^2).
\end{align*}

To see what happens in the interior, let's first consider $J=v$ and $A=1$. We
denote $h^{-1}\partial_i$ by $\partial_i^*$ and $\sum_i\partial_i^*J_i$ by $\Div^*J$.
Since $\Delta h^2/2=|T|^2$, we have
\begin{align*}
    \Div^*v&=\frac{\Delta h}{h^3}-2\frac{|\nabla h|^2}{h^4}
             =|D|^2-3|v|^2,\\
    \mathcal B_k(v,1)&=|D|^2+(2k-2-k^2)|v|^2 .
\end{align*}
If $D=0$, then $\mathcal B_k(v,1)=0$ even though $|B|=1$. Consequently, in order to obtain a
positive lower bound in this case, we have to modify $J$ and $A$. At the same time we have to
verify the boundary condition and make sure that all the fourth derivatives of $u$ cancel in
$\Div K$.

\subsection{Construction of the vector field for a fixed exponent}

\begin{lemma}\label{lem:3-1}
    Let $k_0=63/100$. There exist a vector field $J_0$ and a function $A_0$ such that for $h>0$
    and $0<g\leq1$, we have
    \begin{align}\label{eqn:3-3}
        A_0\geq\frac1{20000},\qquad
        \mathcal B_{k_0}(J_0,A_0)\geq\frac{1+|D|^2}{20000},\qquad
        J_0\cdot\nu=(b/h)A_0\quad\textnormal{on }\partial C.
    \end{align}
    Moreover, $A_0$ and the coefficients of $1$ and $D$ in $J_0$ are bounded Lipschitz functions
    of $(p,B)$ up to and including $p=0$.
\end{lemma}

\begin{proof}
    We first define $J_0$ and $A_0$ and verify the boundary condition. In order to prove the two
    inequalities, we introduce a polynomial $Q$ and estimate its coefficients in the Bernstein
    basis by means of Gram matrices. For this last part we use the integers in \texttt{verify.py}
    as explained in \textbf{Appendix~\ref{app:A}}. Throughout the proof every terminating decimal denotes
    the corresponding rational number.

    \proofpart[Definition of the vector field]{Definition of $J_0$ and $A_0$}
    Let's define $n=p/g$, $L_j=B^j n$, $m_j=n\cdot L_j$, $c=m_1$, $w=D_{nn}$ and $d=L_1$. In
    particular, we have $L_0=n$. For each $1\leq i\leq65$, let $x_{0i},\ldots,x_{4i}$ be the five
    integers corresponding to the $i$-th entry in \textbf{Appendix~\ref{app:A}}. The polynomial $P_i$ is
    defined by
    \begin{align}\label{eqn:3-4}
        P_i(t)=10^{-12}\sum_{r=0}^4 x_{ri}\binom4r t^r(1-t)^{4-r},
                             \qquad t=g^2.
    \end{align}
    If the $i$-th entry is a vector, then we denote it by $F_i$ and let $a_i=0$. If it is a
    scalar, then we denote it by $a_i$ and let $F_i=0$. Now $J_0$ and $A_0$ are defined by
    \begin{align*}
        J_0=\sum_{i=1}^{65}P_i(t)F_i,\qquad
        A_0=\sum_{i=1}^{65}P_i(t)a_i.
    \end{align*}
    We obtain the first ten entries by multiplying each of the following vectors by $g$ in the
    order indicated.
    \begin{align*}
        L_1,\ cn,\ s_3 n,\ L_3,\ cL_2,\ m_2 L_1,\ m_3 n,\
            c^2 L_1,\ c m_2 n,\ c^3 n.
    \end{align*}
    The next three entries are $v,g^2D_{nd},g^2cw$, followed by the three scalars
    $1,g^2m_2,g^2c^2$. The seventeenth and eighteenth entries are
    \begin{align*}
        g^2(Bw-(n\cdot v)n),\qquad
        g^4((n\cdot w)d-(d\cdot w)n).
    \end{align*}
    Here, for example, we have $(D_{nd})_i=\sum_{a,b}D_{iab}n_a d_b$.
    For each of the remaining entries, the digits between \texttt{m} and \texttt{s} indicate the
    factors $m_j$ and those after \texttt{s} indicate the factors $s_j$. We multiply the product
    of these factors by the quantity corresponding to the beginning of the label, which is
    defined as follows.
    \begin{align}\label{eqn:3-5}
        \mathrm R_i:\ g L_i,\qquad
        \mathrm A:\ g^2,\qquad
        \mathrm F_i:\ g^2(B^i:D),\qquad
        \mathrm F_{ij}:\ g^2D_{L_i L_j}.
    \end{align}
    Among the four expressions in \eqref{eqn:3-5}, only the one corresponding to \texttt{A} is a
    scalar. For example, before multiplication by $P_i(t)$, we have
    \begin{align*}
        \begin{array}{ll}
        \texttt{R1m1s3} & g\,m_1s_3 L_1,\\
        \texttt{Am112s} & g^2 m_1^2m_2,\\
        \texttt{F1m2s}  & g^2 m_2(B:D),\\
        \texttt{F10m2s} & g^2 m_2D_{L_1 L_0}.
        \end{array}
    \end{align*}
    If a group contains no digits, then its product is one.

    Now we prove the Lipschitz continuity of the coefficients. Each factor depending on $n$
    occurs in an expression of the form $g^a F(n,B)$, where $a\geq1$. For fixed $B$ and $p\ne0$,
    we have
    \begin{align*}
        \partial_{p_i}(g^aF)
          =g^{a-1}\left(a n_iF+\sum_j(\delta_{ij}-n_i n_j)
                                        \partial_{n_j}F\right).
    \end{align*}
    Since the expression in parentheses is bounded for $|n|=|B|=1$, we know that $g^aF$ tends to
    zero as $p\to0$ and its derivatives with respect to $p$ are bounded. By integrating along the
    line segment joining any two points, dividing the segment at the origin if necessary, we
    obtain the Lipschitz continuity with respect to $p$. The derivatives with respect to $B$ are
    bounded for $|B|\leq1$. Moreover, the $P_i$ are polynomials in $|p|^2$, and neither $v$ nor
    $1$ depends on $n$. Hence the coefficients extend to Lipschitz functions at $p=0$, where
    $J_0=P_{11}(0)v$ and $A_0=P_{14}(0)$.

    \proofpart{The boundary condition on both walls}
    On either wall we have $g=1$, $n=\sigma\nu$, $Bn=cn$ and $c=\sigma b/h$. Let $\tau,\eta$ be
    two tangent vectors. We differentiate $M\nu=\sigma b\nu$ in the direction $\tau$ and take
    the scalar product with $\eta$. Since $\eta\cdot\nu=0$, the term containing the derivative
    of $b$ vanishes. By using $D_\tau\nu=\sigma M\tau$, we obtain
    \begin{align*}
        T(\tau,\nu,\eta)+\sigma M^2(\tau,\eta)&=b M(\tau,\eta),\\
        D_n(\tau,\eta)&=cB(\tau,\eta)-B^2(\tau,\eta).
    \end{align*}
    In an orthonormal frame with $n$ as the last vector, we have
    \begin{align*}
        B=\begin{pmatrix} B_T&0\\0&c\end{pmatrix},\qquad
        D_n=\begin{pmatrix} cB_T-B_T^2&*\\ *&D_{nnn}\end{pmatrix}.
    \end{align*}
    Since $\tr B_T=-c$ and $\tr B_T^2=1-c^2$, by taking the trace of $D_n$ and contracting $D_n$
    with powers of $B$, we have
    \begin{align*}
        D_{nnn}&=-c\,\tr B_T+\tr B_T^2=c^2+1-c^2=1,\\
        n\cdot(B^i:D)&=c^i+c(s_{i+1}-c^{i+1})-(s_{i+2}-c^{i+2})\\
                     &=c^i+c s_{i+1}-s_{i+2},\\
        v\cdot n&=2c-s_3,\qquad D_{nL_iL_j}=c^{i+j}.
    \end{align*}
    In particular, none of the entries denoted by $*$ occurs in the above equalities. For the
    seventeenth and eighteenth entries, we obtain
    \begin{align*}
        n\cdot\big(Bw-(n\cdot v)n\big)=c-(2c-s_3)=s_3-c,\qquad
        n\cdot\big((n\cdot w)d-(d\cdot w)n\big)=c-c=0.
    \end{align*}
    Since $J_0\cdot\nu-(b/h)A_0=\sigma(n\cdot J_0-cA_0)$, it suffices to prove that $n\cdot
    J_0-cA_0=0$. By substituting $m_j=c^j$, $s_1=0$, $s_2=1$ and $P_i(1)=10^{-12}x_{4i}$ in this
    expression, we find that the coefficients of
    \begin{align*}
        c,\ s_3,\ c^3,\ c^5,\ c^2s_3,\ cs_4,\ s_5
    \end{align*}
    are all zero. To illustrate the computation, the contribution of the first eighteen entries
    is
    \begin{align*}
        &(x_1+x_2+2x_{11}+x_{12}+x_{13}-x_{14}-x_{17})c\\
        &\quad +(x_3-x_{11}+x_{17})s_3
                 +\Big(\sum_{j=4}^{10}x_j-x_{15}-x_{16}\Big)c^3
    \end{align*}
    after multiplication by $10^{12}$, where $x_i=x_{4i}$.
    By substituting the values of $x_i$, we obtain the following coefficients of $c,s_3,c^3$,
    respectively.
    \begin{align*}
        0,\qquad -10938501,\qquad -677070625354.
    \end{align*}
    For example, the entry \texttt{F00ms3} contributes $10938501s_3$ since
    $D_{nnn}=1$. For \texttt{F1m11s} the contribution is
    $646647386363c^2(2c-s_3)$. By \eqref{eqn:3-5}, the sum for entries
    $19$ through $65$ is $10938501s_3+677070625354c^3$. All four
    coefficients of degree five cancel. This computation is carried out
    in \texttt{wall}. Hence the boundary condition holds for both signs of $\sigma$.

    \proofpart[A polynomial in the gradient norm]{A polynomial in $g$}
    For any $y\in\R^7$ independent of $p,B,D$, let's define
    \begin{align}\label{eqn:3-6}
        Q=\partial_i^* (J_0)_i+(2k_0+1)v\cdot J_0+
              A_0 |y|^2-(\nabla^* A_0+2k_0 A_0 v)\cdot y.
    \end{align}

    The reason for introducing $y$ is that we do not yet know whether $A_0$ is positive. In fact,
    for any $A>0$ and any vector $w_0$, we have
    \begin{align*}
        A|y|^2-w_0\cdot y
           =A\left|y-\frac{w_0}{2A}\right|^2-\frac{|w_0|^2}{4A}.
    \end{align*}
    We will first estimate $Q$ from below for all $y$. From this estimate we will deduce that
    $A_0>0$. Then we can minimize $Q$ with respect to $y$.

    To compute $Q$, by the product rule we have
    \begin{equation}\label{eqn:3-7}
        \begin{aligned}
         \partial_i^* B_{jl}&=D_{ijl}-v_i B_{jl},&
         \partial_i^*D_{jlr}&=h^{-3}u_{ijlr}-2v_iD_{jlr},\\
         \partial_i^*g&=d_i,&
         g\partial_i^* n_j&=B_{ij}-d_i n_j,\qquad
         \partial_i^*P(t)=2g d_i P'(t).
        \end{aligned}
    \end{equation}

    For instance,
    \begin{align*}
        \partial_i^*B_{jl}
         =\frac{u_{ijl}}{h^2}-\frac{u_{jl}\partial_i h}{h^3},\qquad
        g\partial_i^*n_j=\partial_i^*p_j-n_j\partial_i^*g.
    \end{align*}
    By substituting $u_{jl}=hB_{jl}$, $\partial_i h=h^2v_i$ and $\partial_i^*p_j=B_{ij}$, we
    obtain the corresponding identities above. Moreover, the factor $-2v_i$ in the derivative of
    $D$ comes from differentiating $h^{-2}$.

    We claim that all the fourth derivatives of $u$ cancel in $Q$. In fact, if a term of
    $(J_0)_i$ is of the form $D_{iab}Z_{ab}$, where $Z$ is independent of $D$, then the sum of
    the terms containing fourth derivatives in its normalized divergence is
    \begin{align*}
        h^{-3}\sum_{a,b} Z_{ab}\sum_i u_{iiab}
         =h^{-3}\sum_{a,b} Z_{ab}\partial_{ab}\Delta u=0.
    \end{align*}
    This proves the claim for $v,D_{nd},cw$ with their scalar factors and for all entries whose
    labels begin with $\mathrm F$. For the seventeenth and eighteenth entries, we substitute
    $v=B:D$ and denote $h^{-3}u_{ijkl}$ by $Q_{ijkl}$. Omitting the scalar factors, we obtain
    \begin{align*}
        &B_{ij}Q_{ijab}n_a n_b-n_i n_j B_{ab}Q_{ijab}=0,\\
        &d_i n_j n_a n_b Q_{ijab}-n_i d_j n_a n_b Q_{ijab}=0.
    \end{align*}
    In the second term of the first line we interchange $(i,j)$ and
    $(a,b)$. In the second term of the last line we interchange $i$
    and $j$. Since $Q_{ijab}$ is symmetric in all four indices, the
    two terms in each line cancel. This explains why, in computing
    these divergences, the function \texttt{derivative\_data} in
    \texttt{verify.py} uses only the term $-2v_iD_{jlr}$ in the
    formula for $\partial_i^*D_{jlr}$ in \eqref{eqn:3-7}.

    Since $J_0$ is affine in $D$, the remaining terms in its divergence
    have degree at most two in $D$. Moreover, $\nabla^*A_0$ is
    affine in $D$. Hence the degree of \eqref{eqn:3-6} in $(D,y)$ is at most two.

    \proofpart{The degree of the polynomial}
    We first compute two typical terms in $Q$. For $P(t)v$, we have
    \begin{align*}
        \Div^*(P v)+(2k_0+1)v\cdot(Pv)
        &=P\Div^*v+2gP'd\cdot v+(2k_0+1)P|v|^2\\
        &=P(|D|^2+(2k_0-2)|v|^2)+2gP'd\cdot v .
    \end{align*}
    On the other hand, by differentiating $c=n\cdot Bn$, we obtain
    \begin{align*}
        \partial_i^*c=D_{inn}-v_ic+\frac2g\big((B^2n)_i-cd_i\big).
    \end{align*}
    Consequently, before multiplying $gcn=cp$ by the corresponding polynomial, we have
    \begin{align*}
        \Div^*(cp)+(2k_0+1)c\,p\cdot v
        &=p\cdot\nabla^*c+c\tr B+(2k_0+1)c\,p\cdot v\\
        &=gD_{nnn}+2k_0gc\,n\cdot v+2(m_2-c^2).
    \end{align*}
    In particular, the factor $g$ in $gcn$ cancels the denominator in the derivative of $n=p/g$.

    For a scalar or vector $F=F(n,B,D)$, we denote by $F^M_i$ the part of
    $\partial_i^*F$ obtained by keeping $n$ fixed and omitting
    $h^{-3}u_{ijlr}$ in \eqref{eqn:3-7}. This omission is valid after
    summation in the divergence, by the cancellation proved above.
    We denote by $F^p_i$ the expression $g\partial_i^*F$ with $B,D$ fixed.
    For example, if $F=D_{nn}$, then
    \begin{align*}
        (F^M_i)_j=-2v_iD_{jnn},\qquad
        (F^p_i)_j=2D_{jab}(B_{ia}-d_i n_a)n_b.
    \end{align*}
    By $\partial_i^*(P(g^2)g^a)=2P'g^{a+1}d_i+aPg^{a-1}d_i$,
    a term $P(t)g^aF$ of $J_0$ contributes to $Q$ the expression
    \begin{align*}
        Pg^a\bigg(\sum_i(F^{M}_i)_i+(2k_0+1)v\cdot F\bigg)
        +Pg^{a-1}\bigg(\sum_i(F^p_i)_i+a\,d\cdot F\bigg)
        +2P'g^{a+1}d\cdot F.
    \end{align*}
    Similarly, if $P(t)g^aF$ is a term of $A_0$, then its contribution to $Q$ is
    \begin{align*}
        Pg^a\big(F|y|^2-(F^{M}+2k_0Fv)\cdot y\big)
        -Pg^{a-1}(F^p+aFd)\cdot y-2P'g^{a+1}F d\cdot y.
    \end{align*}
    If $a=0$, then $F$ is independent of $n$, and the term containing $g^{-1}$ vanishes in both
    formulas. Since the degrees of $P(g^2)$ and $P'(g^2)$ in $g$ are at most eight and six,
    respectively, the three terms have degrees at most $a+8$, $a-1+8$ and $a+1+6$. Since
    $a\in\{0,1,2,4\}$, we conclude that for fixed $n,B,D,y$ the degree of $Q$ in $g$ is at most
    twelve. At $g=0$ we use the value of this polynomial to compute the coefficients. We only
    need the differential inequality for $p\ne0$.

    \proofpart{Nonnegative forms in the tangent space}
    We next decompose the tensors with respect to $n$ and the six-dimensional space $n^\perp$.
    Let $\Pi=I-n\otimes n$. The tangential tensors $b_1,C_1$ and the other components are defined
    as follows.
    \begin{align*}
        b_1&=\Pi d,& C_1&=\Pi B\Pi+c\Pi/6,&
           v&=v_0 n+V_1,\quad y=y_0n+Y,\\
        d_0&=n\cdot w,& a_1&=\Pi w,& E_1&=\Pi D_n\Pi+d_0\Pi/6,\\
        T_1&=\Pi^{\otimes3}D+\tfrac38\sym(\Pi\otimes a_1).
    \end{align*}
    Here $\sym$ denotes the average over all permutations of the indices. For any vector $a\in
    n^\perp$, we have
    \begin{align*}
        \sym(\Pi\otimes a)_{ijk}
            =\tfrac13(\delta_{ij}a_k+\delta_{ik}a_j+\delta_{jk}a_i),\qquad
        \sum_{i=1}^6\sym(\Pi\otimes a)_{iik}=\tfrac83a_k.
    \end{align*}
    Since $D$ is trace-free and the normal term in the trace is $a_1$, we have
    $\tr(\Pi^{\otimes3}D)=-a_1$. Hence $\tr T_1=-a_1+(3/8)(8/3)a_1=0$. Similarly, the terms
    $c\Pi/6$ and $d_0\Pi/6$ ensure that $\tr C_1=\tr E_1=0$. We denote by $\stf$ the orthogonal
    projection onto the symmetric trace-free tensors on $n^\perp$.

    Let $C_2=|C_1|^2$ and $C_4=\tr C_1^4$. We claim that each of the following three expressions
    is nonnegative.
    \begin{align}\label{eqn:3-8}
        \tfrac56 C_2 I-C_1^2,\qquad C_4-C_2^2/6,\qquad
                         \tfrac7{10}C_2^2-C_4.
    \end{align}
    In fact, let $\lambda_i$ be the six eigenvalues of $C_1$. Since $\sum_i\lambda_i=0$, by the
    Cauchy--Schwarz inequality, we have
    \begin{align*}
        \lambda_i^2=\Big(\sum_{j\ne i}\lambda_j\Big)^2
                \leq5(C_2-\lambda_i^2),\qquad
        C_2^2=\Big(\sum_i\lambda_i^2\Big)^2\leq6C_4.
    \end{align*}
    For the third inequality we apply the result in \cite[Remark~3.3, (3.3)]{HLW}. In dimension
    six the coefficient in this trace-free eigenvalue inequality is
    $(6^2-3\cdot6+3)/(6\cdot5)=7/10$.
    \proofpart{The Gram matrices}
    For simplicity, in the construction of the 21 matrices $\mathcal G_i$ we denote
    $b_1,C_1,a_1,E_1,T_1,V_1$ by $b,C,a,E,T,V$, respectively. All these tensors are defined on
    $n^\perp$. We use the following notation.
    \begin{gather*}
        b_2=|b|^2,\quad C_j=\tr C^j\ (j=2,3,4),\quad R=\stf(C^2),\quad J=\stf(b\otimes b),\\
        [u,w]=\stf(u\otimes w),\quad u\wedge w=u\otimes w-w\otimes u,\\
        H_-=C_4-C_2^2/6,\quad H_+=7 C_2^2/10-C_4,\quad
        L=5 C_2 I/6-C^2 .
    \end{gather*}
    In a tangential orthonormal frame, the bracket and the contraction
    used below have entries
    \begin{align*}
        [u,w]_{ij}=\tfrac12(u_iw_j+w_i u_j)-\tfrac16(u\cdot w)\delta_{ij},
        \qquad (T_b)_{ij}=\sum_{k=1}^6 T_{ijk} b_k.
    \end{align*}
    For any ordered list $\mathcal L$ of tensors we denote by $\mathrm{Gr}(\mathcal L)$ their
    Gram matrix. If the tensors are of rank three or four, then we first apply $\stf$ to each
    tensor. For a list of vectors, $\mathrm{Gr}_L$ denotes the Gram matrix with respect to the
    bilinear form $\langle Lu,w\rangle$.

    More precisely, if $\mathcal G$ is the Gram matrix of $Z_1,\dots,Z_m$ in a Euclidean space,
    then $\mathcal G_{ij}=Z_i\cdot Z_j$. For any real vector $\xi$ and any symmetric matrix $U$,
    we have
    \begin{align*}
        \xi^t\mathcal G\xi=\left|\sum_i\xi_iZ_i\right|^2,\qquad
        \tr(U\mathcal G)=\sum_i U_{ii}|Z_i|^2+
                             2\sum_{i<j}U_{ij}Z_i\cdot Z_j.
    \end{align*}
    In particular, if $U\geq\rho I$, then $\tr(U\mathcal G)\geq\rho\tr\mathcal G$. In fact, by
    writing $U-\rho I=\sum_a\lambda_a v_a v_a^t$ with $\lambda_a\geq0$, we obtain $\tr((U-\rho
    I)\mathcal G)=\sum_a\lambda_a v_a^t\mathcal Gv_a\geq0$.

    For $1\leq i\leq5$, the matrix $\mathcal G_i$ is defined to be the Gram matrix of $\mathcal
    L_i$, where
    \begin{align*}
        \mathcal L_1&=(d_0,cv_0,b\cdot V,cy_0,b\cdot Y,c^2,b_2,C_2),\\
        \mathcal L_2&=(a,v_0 b,cV,CV,y_0b,cY,CY,cb,Cb),\\
        \mathcal L_3&=(E,v_0 C,[b,V],y_0 C,[b,Y],cC,J,R),\\
        \mathcal L_4&=(b\wedge V,b\wedge Y),\\
        \mathcal L_5&=(T,C\otimes V,C\otimes Y,C\otimes b).
    \end{align*}
    We next let $\mathcal G_6=\mathrm{Gr}_L(V,Y,b)$, and let $\mathcal G_7$ and $\mathcal G_8$ be
    the one-entry matrices $H_-$ and $H_+$, respectively.
    For example, since $E^t=E$ and $\tr E=0$, we have
    \begin{align*}
        (\mathcal G_3)_{13}&=E:[b,V]
            =\tfrac12(b\cdot EV+V\cdot Eb)-\tfrac16(b\cdot V)\tr E=b\cdot EV,\\
        (\mathcal G_6)_{12}&=V\cdot LY
            =\tfrac56 C_2(V\cdot Y)-(CV)\cdot(CY).
    \end{align*}

    In order to define $\mathcal G_9,\ldots,\mathcal G_{13}$, we begin with the following five
    lists.
    \begin{align*}
        \mathcal L_9&=(c^3,cb_2,c C_2,b\cdot Cb,C_3),\\
        \mathcal L_{10}&=(c^2b,b_2 b,C_2 b,cCb,C^2 b),\\
        \mathcal L_{11}&=(c^2C,b_2 C,C_2 C,cR,\stf(C^3),cJ,[Cb,b]),\\
        \mathcal L_{12}&=(b\wedge Cb),\\
        \mathcal L_{13}&=(c C\otimes b,J\otimes b,C\otimes Cb,R\otimes b).
    \end{align*}
    To each list we append the corresponding row below, first for $(r,u)=(v_0,V)$ and then for
    $(r,u)=(y_0,Y)$,
    \begin{align*}
        &(c^2r,b_2r,C_2 r,c\,b\cdot u,Cb\cdot u),\\
        &(c^2u,b_2u,C_2u,cCu,C^2u,(b\cdot u)b,cr b,r Cb),\\
        &(cr C,rR,rJ,c[b,u],[Cb,u],[b,Cu],(b\cdot u)C),\\
        &(c\, b\wedge u,Cb\wedge u,b\wedge Cu),\\
        &(r C\otimes b,c C\otimes u,R\otimes u,J\otimes u,C\otimes Cu).
    \end{align*}
    Finally, we append each of the following rows once to the corresponding list.
    \begin{align*}
        &(c d_0,a\cdot b),\\
        &(ca,d_0 b,Eb,Ca),\\
        &(d_0 C,cE,[a,b],\stf(CE),T_b),\\
        &(b\wedge a,CE-\sym(CE)),\\
        &(cT,E\otimes b,C\otimes a,CT).
    \end{align*}
    Here $(CT)_{ijk}=C_{il}T_{ljk}$. We take the Gram matrices of these five lists with the
    projections described above. The list for $\mathcal G_{14}$ consists of $C\otimes Z$ for
    \begin{align*}
        Z=J,\ R,\ cC,\ v_0 C,\ [b,V],\ y_0 C,\ [b,Y],\ E
    \end{align*}
    in this order, followed by $T\otimes b$. To obtain the next six matrices we multiply
    $\mathrm{Gr}(v_0,y_0,c)$, $\mathrm{Gr}(V,Y,b)$ and the one-entry matrix $C_2$ first by $H_+$
    and then by $H_-$. Finally, $\mathcal G_{21}=\mathrm{Gr}_L(\mathcal L_2)$. In the above order
    the sizes of the matrices are
    \begin{align*}
        8,9,8,2,4,3,1,1,\quad17,25,26,9,18,9,\quad3,3,1,3,3,1,9.
    \end{align*}
    \proofpart{The trace-free parts of tensors of ranks three and four}
    Let $U$ be a symmetric tensor of rank $r=3$ or $4$ on $n^\perp$. For any symmetric
    tensor $Z$ of rank $r-2$, let's define $PZ=\sym(\Pi\otimes Z)$. By contracting indices, we have
    \begin{align*}
        U:PZ=(\tr U):Z,\qquad
        \tr PZ=\begin{cases}
         8Z/3,& Z\textnormal{ a vector},\\
         (10Z+\Pi\,\tr Z)/6,& Z\textnormal{ a matrix}.
        \end{cases}
    \end{align*}
    For example, the six terms of $6PZ$ for a matrix $Z$ come from
    the six choices of two slots for $\Pi$. Tracing slots one and two
    yields $6Z$ once, $Z$ four times, and $\Pi\tr Z$ once.

    If $\tr PZ=\tr U$, then $U-PZ$ is trace-free and orthogonal to all tensors of the form $PZ$.
    Hence $U-PZ=\stf U$. If $U$ has rank four, then by taking the trace once more, we have $16\tr
    Z=6\tr^2U$. Consequently, we obtain
    \begin{align*}
        \begin{array}{c|l|l}
         \textnormal{rank of } U & Z & |\stf U|^2=|U|^2-(\tr U):Z\\
         \hline
         3 & 3\tr U/8 & |U|^2-\frac38|\tr U|^2\\
         4 & \frac6{10}\tr U-\frac3{80}\Pi\tr^2U
           & |U|^2-\frac6{10}|\tr U|^2+\frac3{80}|\tr^2 U|^2 .
        \end{array}
    \end{align*}
    By polarization of the above two formulas we obtain the off-diagonal entries.

    \proofpart{A lower bound for the sum of the traces}
    We now return to the original notation. Among the diagonal entries of the first five matrices
    we have the squared norms of
    \begin{gather*}
        d_0,\ a_1,\ E_1,\ T_1,\qquad c^2,\ |b_1|^2,\ C_2,\\
        c y_0,\ y_0 b_1,\ y_0 C_1,\ cY,\ \stf(b_1\otimes Y),\
                              \stf(C_1\otimes Y).
    \end{gather*}
    We claim that
    \begin{align}\label{eqn:3-9}
        \sum_{i=1}^8\tr\mathcal G_i
                \geq \tfrac{36}{229}(1+|D|^2+|y|^2).
    \end{align}
    We estimate the three terms on the right hand side separately. By grouping the entries of $B$
    and $D$ according to the number of normal indices, we have
    \begin{align*}
        1=|B|^2&=c^2+2|b_1|^2+C_2+c^2/6,\\
        |D|^2&=d_0^2+3|a_1|^2+3(|E_1|^2+d_0^2/6)
                                 +|T_1|^2+3|a_1|^2/8\\
              &=\tfrac32d_0^2+\tfrac{27}8|a_1|^2+3|E_1|^2+|T_1|^2 .
    \end{align*}
    The last $3|a_1|^2/8$ comes from the rank-three trace just computed.
    By the Cauchy--Schwarz inequality, we have
    \begin{align*}
        c^4+|b_1|^4+C_2^2&\geq\frac{1}{(7/6)^2+2^2+1}=\frac{36}{229},\\
        d_0^2+|a_1|^2+|E_1|^2+|T_1|^2&\geq \frac8{27}|D|^2.
    \end{align*}
    For the terms involving $Y$, we first symmetrize and then remove
    the trace. We obtain
    \begin{align*}
        |\stf(b_1\otimes Y)|^2
          &=\tfrac12\big(|b_1|^2|Y|^2+(b_1\cdot Y)^2\big)
                                     -\tfrac16(b_1\cdot Y)^2,\\
        |\stf(C_1\otimes Y)|^2
          &=\tfrac13 C_2|Y|^2+\tfrac23|C_1Y|^2
                                     -\tfrac38|\tfrac23 C_1Y|^2.
    \end{align*}
    The second trace vector is $2C_1Y/3$ because $\tr C_1=0$.
    Adding the terms with $y_0$ and $cY$ yields at least
    \begin{align*}
        (c^2+|b_1|^2+C_2)y_0^2+
          (c^2+\tfrac12|b_1|^2+\tfrac13C_2)|Y|^2
                              \geq \tfrac12 y_0^2+\tfrac14|Y|^2.
    \end{align*}
    Since the above squares occur at distinct positions in the lists and each of $8/27,1/2,1/4$
    is greater than $36/229$, we obtain \eqref{eqn:3-9}.

    \proofpart{The Bernstein coefficients}
    In order to estimate $Q$ from below, we divide $[0,1]$ into five subintervals with endpoints
    \begin{align*}
        0,\quad 0.42,\quad 0.72,\quad 0.90,\quad 0.97,\quad 1
    \end{align*}
    and write $g=l+(r-l)z$ on each such interval $[l,r]$. We denote by $Q^{[l,r]}_j$ the Bernstein
    coefficients of degree twelve of the polynomial in \eqref{eqn:3-6}, that is,
    \begin{align*}
        Q=\sum_{j=0}^{12}\binom{12}j z^j(1-z)^{12-j}Q^{[l,r]}_j.
    \end{align*}

    Since the numbers $\binom{12}jz^j(1-z)^{12-j}$ are nonnegative and their sum is one for
    $0\leq z\leq1$, it suffices to obtain a common lower bound for the 13 coefficients. This
    bound then holds at every point of the interval. To compute these coefficients we use the
    identity
    \begin{align*}
        z^a=z^a(z+1-z)^{12-a}
          =\sum_{j=a}^{12}\frac{\binom ja}{\binom{12}a}
                          \binom{12}j z^j(1-z)^{12-j}.
    \end{align*}
    For example, the coefficient of $z^2$ in this basis at $j=3$ is $3/66$.

    Since the coefficients at a common endpoint of two adjacent intervals coincide, we have
    $5\cdot12+1=61$ rows in all. We denote the corresponding coefficients by $Q_j$, $0\leq
    j\leq60$.

    For each $j$ the integer array \texttt{rows} in \texttt{verify.py} determines 21 symmetric
    matrices $U_{ji}$. The lower triangle of each matrix is listed row by row in increasing order
    of the column indices within each row. To obtain $U_{ji}$, we divide these integers by the
    positive integer $d_j$ in \texttt{denoms}. If $n_i$ denotes the size of $\mathcal G_i$, then
    $\sum_i n_i(n_i+1)/2=1299$, which is the number of integers in each row of \texttt{rows}. We
    are going to verify that
    \begin{equation}\label{eqn:3-10}
        \begin{gathered}
        \rho_i=\begin{cases}1/1000,&i\leq8,\\-1/10^7,&i>8,\end{cases}
        \qquad U_{ji}-\rho_i I>0,\\
                      Q_j=\sum_{i=1}^{21}\tr(U_{ji}\mathcal G_i).
        \end{gathered}
    \end{equation}
    The sign in the first line means positive definiteness. The second
    line is a polynomial identity subject to the tensor constraints.
    We check both statements by exact arithmetic.

    \smallskip
    \noindent\textit{Matrix signs.}
    Let $N=d_jU_{ji}$. Then the entries of $A=10^7N-10^7d_j\rho_i I$ are integers. Let $p_0=1$.
    At the $r$-th step we let $p_r=A_{rr}$, check that $p_r>0$ and replace the remaining block by
    \begin{align*}
        A_{il}\ \longleftarrow\
        \frac{p_r A_{il}-A_{ir}A_{rl}}{p_{r-1}},\qquad i,l>r.
    \end{align*}
    This is the single-step fraction-free elimination of Bareiss
    \cite[pp.~566--567, (8)]{Ba}. With the preceding pivots nonzero, each division
    is exact and $p_r$ is the $r$-th leading principal minor of the
    original integer matrix. By Sylvester's criterion, the matrix is
    positive definite if and only if all the $p_r$ are positive.
    The calculation checks $61\cdot21=1281$ matrices and
    $61\cdot163=9943$ positive pivots.

    \smallskip
    \noindent\textit{Coefficients in the speed.}
    For a term $g^mP_i^{(a)}(g^2)$ with $a=0,1$, let $d=4-a$. If $a=0$, then we let $b_q=x_{qi}$.
    If $a=1$, then we let $b_q=4(x_{q+1,i}-x_{qi})$. The auxiliary variables are defined by
    $X=1-z,\ Y=z,\ L=lX+rY,\ J=X+Y$. By multiplying the above term by $10^{12}$ and writing it as
    a homogeneous polynomial of degree twelve, we obtain
    \begin{align*}
        \sum_{q=0}^d b_q\binom dq
             L^{2q+m}(J-L)^{d-q}(J+L)^{d-q} J^{12-2d-m}.
    \end{align*}
    By dividing the coefficient of $X^{12-j}Y^j$ by $\binom{12}j$, we obtain the $j$-th Bernstein
    coefficient multiplied by $10^{12}$. This is the formula used in \texttt{coefficients}.

    \smallskip
    \noindent\textit{Tensor coefficients.}
    We expand both product rules following \eqref{eqn:3-7} and all entries of the Gram matrices.
    Since the matrices are symmetric, we count each off-diagonal entry twice. In each contraction
    we substitute $v=B:D$ and $\Pi=I-n\otimes n$.
    Each contracted index joins two slots. Each chain of factors $B$
    reduces to a power of $B$, by
    $\sum_j(B^a)_{ij}(B^b)_{jk}=(B^{a+b})_{ik}$.
    A closed chain has value $\tr B^a$. For $a=0,1,2$ the values
    are $7,0,1$, respectively. A chain of length zero has value one if
    it joins two copies of $n$, and zero if it joins two slots of the
    same $D$.

    For example, summing successively over $j,k$ yields
    \begin{align*}
        \sum_{i,j,k,l}n_i B_{ij} B_{jk} B_{kl}n_l
            =n\cdot B^3 n=m_3.
    \end{align*}
    Likewise the contraction
    $D_{iab}B_{ab}B_{ij}D_{jkl}B_{kl}=v\cdot Bv$
    has two cubic vertices and three chains of length one.
    These are identities of polynomials, so the reductions are valid
    for every allowed tensor.

    The remaining terms are products of traces and chains whose endpoints are $n,y$ or an index
    of $D$. We describe each chain by its endpoints and its length. Since $B$ and $D$ are
    symmetric, the value is unchanged if we reverse a chain, permute the indices of $D$ or
    interchange the two copies of $D$. We use these symmetries to order the descriptions in
    \texttt{standardize}.

    After clearing denominators, for each of the 61 rows we obtain zero for the coefficient of
    every description in the difference of the two sides of the identity in \eqref{eqn:3-10}.
    This is sufficient even if two different descriptions represent the same function, since we
    combine only terms known to be equal.

    More precisely, we index the nonzero terms of the two product rules by $\alpha$. Each of the
    three groups for a fixed entry has the form
    $g^{m_\alpha}P_{i_\alpha}^{(a_\alpha)}(g^2)F_\alpha$, where $a_\alpha=0$ or $1$. Let
    $b_{j\alpha}$ be $10^{12}$ times the corresponding Bernstein coefficient of degree twelve of
    the scalar factor. Let $\Gamma_\beta$ denote the entries of the lower triangles of the Gram
    matrices in order, with each off-diagonal entry multiplied by two. For each ordered
    description $w$, we denote its coefficient in the expansion of $F$ by $[w]F$. Then for each
    $j$ and $w$ the equality to be checked is
    \begin{align*}
        \sum_{\beta=1}^{1299}\texttt{rows}[j,\beta]\,[w]\Gamma_\beta
              -\frac{d_j}{10^{12}}\sum_\alpha b_{j\alpha}[w]F_\alpha=0.
    \end{align*}
    Here $\beta$ starts at one, whereas the indices in the program start at zero. By dividing by
    $d_j$, we obtain the desired identity for $Q_j$. We used numerical optimization to find the
    coefficients. All the above verifications use only integers and fractions.

    \proofpart{Completion of the estimate}
    The last thirteen blocks have 127 diagonal entries in all. Each is at most
    $2(1+|D|^2+|y|^2)$. Indeed, by the decompositions used in
    \eqref{eqn:3-9}, we have
    \begin{align*}
        |c|,|b_1|,|C_1|\leq1,\qquad
        |d_0|,|a_1|,|E_1|,|T_1|,|v|\leq |D|.
    \end{align*}
    Since each entry in the lists contains at most one factor from $D,v,y$, we use the fact that
    an orthogonal projection has norm at most one and the norm of a contraction is bounded by the
    product of the two norms. For the trace and the alternating products, we also use
    \begin{align*}
        |\tr C_1^3|\leq |C_1^2|\,|C_1|\leq 1,\qquad
        |u\wedge w|^2=2\big(|u|^2|w|^2-(u\cdot w)^2\big).
    \end{align*}
    Moreover, the absolute values or operator norms of the factors in \eqref{eqn:3-8} are at most
    one. Consequently, by the lower bound for the sum of the first eight traces, for the terms
    containing $\rho_i$ in \eqref{eqn:3-10} we have
    \begin{align*}
        \sum_i\rho_i\tr\mathcal G_i\ \geq\
        \left(\frac{36}{229000}-\frac{254}{10^7}\right)(1+|D|^2+|y|^2)
        \ >\ \frac{1+|D|^2+|y|^2}{8000}.
    \end{align*}
    Since $\tr((U_{ji}-\rho_i I)\mathcal G_i)\geq0$, the above lower bound holds for each $Q_j$.
    Since the Bernstein basis functions are nonnegative and their sum is one, we have
    \begin{align*}
        Q\geq \frac{1+|D|^2+|y|^2}{8000}
         \geq\frac{1+|D|^2+|y|^2}{20000}.
    \end{align*}

    For any unit vector $z$, by taking $y=rz$, dividing the inequality by $r^2$ and letting
    $r\to\infty$, we have $A_0\geq1/20000$. Now we minimize $Q$ with respect to $y$. In fact, we
    have
    \begin{align*}
        \min_y\{A_0|y|^2-(\nabla^*A_0+2k_0A_0v)\cdot y\}
            =-\frac{|\nabla^* A_0+2k_0A_0v|^2}{4A_0}
            =-\frac{|\nabla(h^{k_0}\sqrt{A_0})|^2}{h^{2k_0+2}}.
    \end{align*}
    By the definition in \eqref{eqn:3-2}, we conclude that $\min_y Q=\mathcal B_{k_0}(J_0,A_0)$.
    This completes the proof of \eqref{eqn:3-3}.
\end{proof}

\section{A second vector field for small values of the Hessian}\label{sec:4}

In this section we construct a second vector field for small values of $h$. As we have seen
in the introduction, if we use a cutoff function of radius $R$ with exponent $2+2k$, then we
need
\begin{align*}
    7-(2+2k)<2\qquad\Longleftrightarrow\qquad k>3/2.
\end{align*}
For this reason we choose $k_1=1.53$ when $h$ is small. In the estimate below we have an
additional term containing $|Bp|^2$. In order to estimate this term we will use the
identities
\begin{align*}
    h^2|Bp|^2=|Mp|^2,\qquad \nabla q=-2Mp.
\end{align*}

We first prove the following inequality for symmetric tensors.
\begin{lemma}\label{lem:4-1}
    Let $B$ be a trace-free symmetric matrix on $\R^7$ with $|B|=1$. If $D$ is a symmetric tensor
    of order three satisfying $B\tr D=0$, then we have
    \begin{align}\label{eqn:4-1}
        |B:D|^2\leq\tfrac79 |D|^2.
    \end{align}
\end{lemma}

\begin{proof}
    Here $(\tr D)_k=\sum_iD_{iik}$. We only assume that $\tr D$ belongs to the kernel of $B$,
    since later we will apply the estimate to the sum of $D$ and a tensor whose trace may be
    nonzero.

    For any $z\in\R^7$, let's define the symmetric tensor $F$ by
    \begin{align*}
        F_{ijk}=\tfrac13(B_{ij}z_k+B_{ik}z_j+B_{jk}z_i).
    \end{align*}
    By the symmetry of $D$, we have $D:F=z\cdot(B:D)$. By expanding $|3F|^2$, we obtain three
    terms equal to $|z|^2$ and six terms equal to $|Bz|^2$. Moreover, since $\tr B=0$, we have
    $\sum_iF_{iik}=2(Bz)_k/3$. Consequently,
    \begin{align*}
        |F|^2=\tfrac13|z|^2+\tfrac23|Bz|^2,\qquad \tr F=\tfrac23Bz.
    \end{align*}
    For any $w\in\R^7$, by taking the trace we have
    \begin{align*}
        \tr\sym(I\otimes w)=\tfrac{7+2}{3}w.
    \end{align*}
    Hence $F_0=F-\frac39\sym(I\otimes\tr F)$ is trace-free. Since $B\tr D=0$, we have
    \begin{align*}
        D:(F-F_0)=\tfrac39(\tr D)\cdot(\tr F)
                 =\tfrac29 z\cdot B\tr D=0.
    \end{align*}
    Since $F_0:\sym(I\otimes w)=(\tr F_0)\cdot w=0$ for any $w$,
    we have $F_0:(F-F_0)=0$. Hence
    $|F_0|^2=F:F_0=|F|^2-F:(F-F_0)$ and
    \begin{align*}
        |F_0|^2
        &=|F|^2-\tfrac39|\tr F|^2\\
        &=\tfrac13|z|^2+\tfrac{14}{27}|Bz|^2
          \leq\left(\tfrac13+\tfrac{14}{27}\tfrac67\right)|z|^2
          =\tfrac79|z|^2 .
    \end{align*}
    Here we used the fact that $|Bz|^2\leq(6/7)|z|^2$. Indeed, if $\xi$ is a unit eigenvector of
    $B$ with eigenvalue $\lambda$, then by $\tr B=0$ we have
    \begin{align*}
        |\lambda|^2=|B:(\xi\otimes\xi-I/7)|^2
              \leq |B|^2(1-2/7+7/49)=6/7.
    \end{align*}
    By expanding $z$ in an orthonormal basis of eigenvectors of $B$, we obtain the desired bound
    for $|Bz|^2$. Consequently, for any $|z|=1$, we have
    $|z\cdot(B:D)|=|D:F_0|\leq|D||F_0|\leq\sqrt{7/9}\,|D|$. Taking the supremum over all such $z$
    yields the desired inequality, even if $\tr D\ne0$.
\end{proof}

We are now in a position to construct the second vector field.
\begin{lemma}\label{lem:4-2}
    Let $k_0=63/100$, $k_1=153/100$, $k\in[k_0,k_1]$ and $e=2k-2$. With the notation in
    \textbf{Section~\ref{sec:3}}, there exists a smooth family $(J_k^*,A_k^*)$ satisfying the boundary
    condition in \textbf{Lemma~\ref{lem:3-1}}. Moreover, $A_k^*$ is bounded above and bounded away from
    zero. For any $h>0$, $|p|\leq1$ and $k\in[k_0,k_1]$, we have
    \begin{align}\label{eqn:4-2}
        \mathcal B_k(J_k^*,A_k^*)\geq
          \tfrac1{200000}(1+|D|^2)-C_*|Bp|^2.
    \end{align}
\end{lemma}

\begin{proof}
    Throughout this proof we keep $k$ fixed when taking derivatives. We first estimate the terms
    of $\mathcal B_k$ which are quadratic in $D$. Then we estimate all the terms of $\mathcal
    B_k$ under the assumption that $Bp=0$. Finally, by completing the square in $D$ and using a
    compactness argument, we obtain the desired estimate for all $p$ with $|p|\leq1$.

    \proofpart{Definition of the second vector field}
    Let's define $\widehat{c}=p\cdot Bp$. If $g>0$, then by the notation in \textbf{Section~\ref{sec:3}}
    we have $\widehat{c}=g^2c=g^2m_1$. In particular, since $g=1$ on both walls, we have
    $\widehat{c}=c$ there. The vector field $J_k^*$ and the function $A_k^*$ are defined as
    follows.
    \begin{equation}\label{eqn:4-3}
        \begin{gathered}
          a_*=\tfrac{10001}{10000},\quad m=10^5,\quad \delta=10^{-30},\quad
          s=s_3,\quad W=D_{pp},\quad Z_j=B^jp-(p\cdot B^jp)p,\\
          r(\widehat{c})=\widehat{c}(1+\widehat{c}^2/\delta^2)^{-1/4},\qquad L=1+ksr(\widehat{c}),\qquad A_k^*=a_* L^2,\\
        \begin{aligned}
        J_k^*={}&v+m r(\widehat{c}) W+(a_*+m)Bp-2(1+m)\widehat{c} p+s p\\
                &+3Z_3+e s Z_2+\big[m(\widehat{c}-r(\widehat{c}))+a_* \widehat{c}(L^2-1)\big]p.
        \end{aligned}
        \end{gathered}
    \end{equation}
    Since $|p|=1$ and $p=\sigma\nu$ on both walls, we have $Z_j\cdot\nu=0$ there. Moreover,
    $\widehat{c}=\sigma b/h$, $W\cdot p=1$ and $v\cdot p=2\widehat{c}-s$. By substituting these
    equalities into the expression for $J_k^*$, we obtain
    \begin{align*}
        p\cdot J_k^*
           &=(2\widehat{c}-s)+mr+(a_*+m)\widehat{c}-2(1+m)\widehat{c}+s\\
           &\qquad +m(\widehat{c}-r)+a_*\widehat{c}(L^2-1)\\
           &=a_*\widehat{c}L^2,\\
        \nu\cdot J_k^*&=\sigma a_*\widehat{c}L^2=(b/h)A_k^* .
    \end{align*}
    In particular, all terms containing $m$ cancel in the boundary condition.

    \proofpart{The quadratic terms in the divergence}
    Let $z=\widehat{c}^2/\delta^2$. By differentiating $r$ with respect to $\widehat{c}$, we have
    \begin{align*}
        r'=(1+z/2)(1+z)^{-5/4},\quad 0<r'\leq1,\quad
        |\widehat{c}r'|\leq |r|\leq\sqrt\delta,\quad r^2/r'\leq2\sqrt\delta.
    \end{align*}
    In fact, if $\widehat{c}\ne0$, then $|\widehat{c}|\leq |p|^2\leq1$ and
    \begin{align*}
        \frac{\widehat{c}r'}r=\frac{1+z/2}{1+z},\quad
        |r|\leq\sqrt{\delta |\widehat{c}|},\quad
        \frac{r^2}{r'}=r \widehat{c}\,\frac{1+z}{1+z/2}\leq2|r|.
    \end{align*}
    By continuity the inequalities also hold for $\widehat{c}=0$. Since
    $|s|=|B^2:B|\leq|B^2||B|\leq1$, we have $|L-1|\leq1.53\sqrt\delta<1/2$. Consequently,
    $a_*/4\leq A_k^*\leq9a_*/4$.

    The operator $\mathcal L_k$ is defined by $\mathcal L_kJ=\Div^*J+(2k+1)v\cdot
    J=h^{-2k-2}\Div(h^{2k+1}J)$. Since $v$ and $mrW$ are the only terms of $J_k^*$ depending on
    $D$, it suffices to compute their contributions to the quadratic terms. By direct
    differentiation, we have
    \begin{align*}
        \partial_i^*\widehat{c}&=2(B^2p)_i+W_i-\widehat{c}v_i,\\
        \partial_i^*s&=3(B^2)_{ab}(D_{iab}-v_i B_{ab}),\\
        \Div^*W&=\sum_{i,a,b}(h^{-3}u_{iiab}-2v_iD_{iab})p_ap_b
                                +2D_{iab}B_{ia}p_b\\
                &=-2v\cdot W+2p\cdot v .
    \end{align*}
    Here we used $\sum_i u_{iiab}=\partial_a\partial_b\Delta u=0$ to cancel the fourth
    derivatives. It follows that
    \begin{align*}
        \mathcal L_k v &=|D|^2+(2k-2)|v|^2,\\
        \mathcal L_k(r W)
          &=r'(\,W-\widehat{c}v+2B^2p\,)\cdot W
                       +(2k-1)r\,v\cdot W+2r\,p\cdot v .
    \end{align*}
    By collecting the terms of degree two in $D$ in $\mathcal L_kJ_k^*$, we obtain
    \begin{align}\label{eqn:4-4}
        |D|^2+e|v|^2+
            m\{r'|W|^2+[(2k-1)r-\widehat{c}r']v\cdot W\}.
    \end{align}
    Since $0.26\leq2k-1\leq2.06$ and $|\widehat{c}r'|\leq|r|$, we have
    $|(2k-1)r-\widehat{c}r'|\leq3.06|r|$. Then by Young's inequality, we have
    \begin{align*}
        |[(2k-1)r-\widehat{c}r']v\cdot W|
        \leq \tfrac12 r'|W|^2+\tfrac{3.06^2r^2}{2r'}|v|^2.
    \end{align*}
    Since $3.06^2<10$, $r^2/r'\leq2\sqrt\delta$ and $|v|\leq|D|$, the expression in braces in
    \eqref{eqn:4-4} is bounded from below by $r'|W|^2/2-10\sqrt\delta\,|D|^2$.

    \proofpart{The square of the gradient}
    Since $L>0$, by differentiating $h^k\sqrt{A_k^*}=\sqrt{a_*}\,h^k L$, we obtain
    \begin{align*}
        \frac{\nabla(h^k\sqrt{A_k^*})}{\sqrt{a_*}h^{k+1}}
        &=kLv+kr\,\nabla^*s+ksr'\nabla^*\widehat{c}\\
        &=kLv+3kr(B^2:D-sv)+ksr'(W-\widehat{c}v+2B^2p).
    \end{align*}
    Since $2ksr'B^2p$ is independent of $D$, the part of $h^{-k-1}\nabla(h^k\sqrt{A_k^*})$ which
    is linear in $D$ is
    \begin{align*}
        &\sqrt{a_*}\big[k(v+sr'W)+R_0\big],\\
        &R_0=k^2sr v+3kr(B^2:D-sv)-ks\widehat{c}r'v,\qquad
                          |R_0|\leq16\sqrt\delta |D|.
    \end{align*}
    In fact, the estimate for $R_0$ follows from $k^2+6k+k<16$, $|B^2:D|,|W|,|v|\leq |D|$ and
    $|\widehat{c}r'|\leq|r|\leq\sqrt\delta$. By applying the inequality
    $2xy\leq10^{-4}x^2+10^4y^2$, we obtain
    \begin{align*}
        |v+sr'W|^2\leq a_*|v|^2+10001(r')^2|W|^2.
    \end{align*}
    Let $V_0=k(v+sr'W)$. Since $|V_0|\leq3.06|D|$, we have
    \begin{align*}
        a_*|V_0+R_0|^2
        &\leq a_*k^2\big(a_*|v|^2+10001(r')^2|W|^2\big)\\
        &\quad +a_*(2\cdot3.06\cdot16\sqrt\delta+256\delta)|D|^2 .
    \end{align*}
    By subtracting this upper bound from the lower bound for \eqref{eqn:4-4},
    we obtain a nonnegative coefficient of $|W|^2$, since
    \begin{align*}
        \tfrac m2 r'-10001a_*k^2(r')^2
            \geq r'(50000-10001a_* k_1^2)>0.
    \end{align*}
    On the other hand, since the function $k\mapsto a_*^2 k^2-2k+2$ is convex, we have
    \begin{align*}
        a_*^2k^2-e\leq
        \max\{a_*^2(0.63)^2+0.74,\ a_*^2(1.53)^2-1.06\}<1.2814.
    \end{align*}
    Combining the above estimates, we conclude that the
    quadratic part of $\mathcal B_k(J_k^*,A_k^*)$ is bounded from below by
    \begin{align}\label{eqn:4-5}
        (1-10^{-6})|D|^2-1.2814|v|^2\ \geq\ 0.003|D|^2.
    \end{align}
    In fact, $10m\sqrt\delta=10^{-9}$ and
    $a_*(2\cdot3.06\cdot16\sqrt\delta+256\delta)<10^{-12}$.
    For the last inequality
    in \eqref{eqn:4-5} we used
    \begin{align*}
        1-10^{-6}-1.2814\cdot\tfrac79
                    =\frac{30191}{9000000}>0.003
    \end{align*}
    and \eqref{eqn:4-1}.

    \proofpart[The case Bp = 0]{The case $Bp=0$}
    We now estimate the terms of lower degree in $D$. Let's first assume that $Bp=0$. In this
    case we have $\widehat{c}=r=0$, $r'=1$ and $\nabla^*\widehat{c}=W$. Consequently,
    \begin{align*}
        \mathcal L_k(Bp)&=\tr B^2-v\cdot Bp+(2k+1)v\cdot Bp=1,\\
        \mathcal L_k(\widehat{c}p)&=p\cdot W,\\
        \mathcal L_k(sp)&=3 B^2:D_p+((2k+1)-3)s\,p\cdot v\\
                        &=3 B^2:D_p+e s\,p\cdot v.
    \end{align*}
    For $j=2,3$, we have $p\cdot B^jp=0$. Moreover, the first derivatives of this function also
    vanish at the point under consideration. In fact,
    \begin{align*}
        \partial_i^*(p\cdot B^jp)
        =2(B^{j+1}p)_i+
        \sum_{\ell=0}^{j-1}
           (B^\ell p)\cdot(D_i-v_i B)B^{j-1-\ell}p=0,
    \end{align*}
    where $D_i=(D_{iab})_{ab}$. Here we used the fact that at least one of $\ell$ and $j-1-\ell$
    is positive. Similarly, by differentiating each factor of $B^jp$, we obtain
    \begin{align*}
        \Div^*(B^jp)=s_{j+1}-jv\cdot B^jp+
           \sum_{\ell=0}^{j-1}\sum_i e_i\cdot B^\ell D_i B^{j-1-\ell}p.
    \end{align*}
    Here $e_i$ is the $i$-th coordinate vector. Since $Bp=0$, the only possibly nonzero term in
    the sum corresponds to $\ell=j-1$. This term is
    $\sum_{i,a,b}(B^{j-1})_{ia}D_{iab}p_b=B^{j-1}:D_p$. Consequently,
    \begin{align*}
        \mathcal L_k Z_3=\tr B^4+B^2:D_p,\quad
        \mathcal L_k(s Z_2)=s^2+s\,p\cdot v,\quad
        \mathcal L_k(rW)=|W|^2.
    \end{align*}
    For the last term in \eqref{eqn:4-3}, since $\widehat{c}=0$ and $L=1$, we have
    \begin{align*}
        \nabla^*\!\left[m(\widehat{c}-r)+a_*\widehat{c}(L^2-1)\right]
          =\big[m(1-r')+a_*(L^2-1)\big]\nabla^*\widehat{c}
                 +2a_* \widehat{c}L\nabla^*L=0.
    \end{align*}
    The coefficient of $p$ itself vanishes as well.

    \proofpart{Completing the squares}
    In order to complete the squares, let's define two tensors $R,E$ and a vector $Z$ by
    \begin{align*}
        R_{ijl}&=p_i(B^2)_{jl}+p_j(B^2)_{il}+p_l(B^2)_{ij}-p_i p_j p_l,\\
        E&=D+R,\qquad Z=W-p.
    \end{align*}
    Since $Bp=0$, the inner product of any two of the first three terms of $R$ is $p\cdot
    B^4p=0$. The inner product of each of them with $p^{\otimes3}$ is $t\,p\cdot B^2p=0$. Since
    the square of the norm of each of the first three terms is $t\tr B^4$, by direct contraction
    we obtain
    \begin{align*}
        D:R&=3B^2:D_p-p\cdot W,\qquad |R|^2=3t\tr B^4+t^3,\\
        (B:R)_i&=s p_i+2(B^3p)_i-\widehat{c}p_i=s p_i,\\
        (\tr R)_i&=2(B^2p)_i+(1-t)p_i=(1-t)p_i .
    \end{align*}

    By the preceding computations, $\mathcal L_kJ_k^*$ is equal to
    \begin{align*}
        &|D|^2+e|v|^2+m|W|^2+a_*+m-2(1+m)p\cdot W\\
        &\hspace{25mm}{}+6B^2:D_p+2es\,p\cdot v+3\tr B^4+es^2 .
    \end{align*}
    Since $L=1$ and $\nabla^*L=ksW$, we have to subtract $a_*k^2|v+sW|^2$ from this expression.
    By the definitions of $E$ and $Z$, we have
    \begin{align*}
        |D|^2+6 B^2:D_p-2p\cdot W
              &=|E|^2-3t\tr B^4-t^3,\\
        e\big(|v|^2+2s\,p\cdot v+s^2\big)
              &= e|B:E|^2+e(1-t)s^2,\\
        m\big(|W|^2-2p\cdot W+1\big)&=m|Z|^2+m(1-t),\\
        v+sW&=B:E+sZ .
    \end{align*}
    We then obtain the identity
    \begin{equation}\label{eqn:4-6}
        \begin{aligned}
        \mathcal B_k(J_k^*,A_k^*)={}&
        |E|^2+e|B:E|^2-a_* k^2|B:E+s Z|^2+m|Z|^2\\
        &+a_*-t^3+(1-t)(m+3\tr B^4+e s^2).
        \end{aligned}
    \end{equation}
    Since $B\tr E=(1-t)Bp=0$, we can apply \eqref{eqn:4-1} to $E$. By applying Young's inequality
    as above to $B:E+sZ$, we obtain the following lower bound for the first line of
    \eqref{eqn:4-6},
    \begin{align*}
        (1-1.2814\cdot7/9)|E|^2+(m-10001a_* k^2)|Z|^2
                            \geq0.003|E|^2.
    \end{align*}
    Since $m+3\tr B^4+es^2\geq m-0.74$ and $0\leq t\leq1$, the second line is bounded from below
    by $a_*-1=10^{-4}$. Moreover, since $|R|^2\leq4$, we have
    $1+|D|^2\leq1+2|E|^2+2|R|^2\leq9+2|E|^2$. Hence
    \begin{align*}
        \mathcal B_k(J_k^*,A_k^*)\geq (1+|D|^2)/100000
                         \qquad\textnormal{when }Bp=0.
    \end{align*}

    \proofpart[The general case]{The general case}
    It remains to remove the assumption $Bp=0$. Since all the fourth derivatives have canceled,
    the above formulas define $\mathcal B_k(J_k^*,A_k^*)$ for any symmetric trace-free tensor $D$
    of order three and any $(p,B,k)$ belonging to the compact set
    \begin{align*}
        \mathcal K=\{(p,B,k): |p|\leq1,\ B^t=B,\ \tr B=0,\ |B|=1,\
                                         k_0\leq k\leq k_1\}.
    \end{align*}
    Let $d$ be the coordinate vector of $D$ with respect to an orthonormal basis of the space of
    symmetric trace-free tensors of order three. For $z=(p,B,k)$, we write
    \begin{align*}
        \mathcal B_k(J_k^*,A_k^*)-\frac{1+|D|^2}{200000}
                  =d^tP(z)d+2b(z)\cdot d+c_1(z).
    \end{align*}
    By \eqref{eqn:4-5}, we have $P(z)\geq(0.003-1/200000)I$ uniformly in $z$. By completing the
    square in $d$, we know that the minimum is attained at $d=-P^{-1}b$ and is equal to
    \begin{align*}
        m_0(z)=c_1(z)-b(z)^t P(z)^{-1}b(z).
    \end{align*}
    Since $P,b,c_1$ are continuous on $\mathcal K$ and $P$ is uniformly positive definite, $m_0$
    is continuous on $\mathcal K$. If $Bp=0$, then by the estimate just proved we have
    $m_0(z)\geq1/200000$. Consequently, if the compact subset of $\mathcal K$ on which $m_0\leq0$
    is nonempty, then the minimum of $|Bp|$ on this subset is positive. In this case we choose
    $\eta_0$ to be half of this minimum. Otherwise we choose $\eta_0=1$.

    If $|Bp|\leq\eta_0$, then $m_0(z)\geq0$. If $|Bp|>\eta_0$, then we have
    \begin{align*}
        m_0(z)\geq-\sup|m_0|
                 \geq-\eta_0^{-2}\sup|m_0|\,|Bp|^2.
    \end{align*}
    By taking $C_*=\eta_0^{-2}\sup_{\mathcal K}|m_0|$, we obtain \eqref{eqn:4-2}. This completes
    the proof.
\end{proof}

\section{An integral estimate for the curvature}\label{sec:5}

In this section we prove the following integral estimate by combining the two vector fields
constructed in the preceding sections. Since the first vector field is available only for
$k=k_0$, we first change the vector field with $k$ fixed and then vary $k$.

\begin{proposition}\label{prop:5-1}
    There exists an increasing function $H$ independent of the solution and the component such
    that $H(0)=0$, $0<H(h)\leq h^{3.06}$ for all $h>0$ and $H(h)=h^{3.06}$ for all sufficiently
    small $h>0$. For any component $C$ as in \textbf{Section~\ref{sec:2}}, writing
    $H=H(h)$ in the integrals, we have
    \begin{align}\label{eqn:5-1}
        \int \eta^2 H(h)\left(h^2+\frac{|T|^2}{h^2}\right)
            \leq C_*\int H|\nabla\eta|^2
    \end{align}
    for any compactly supported Lipschitz cutoff function $\eta$ on $\overline C$. Here the
    integrand on the left hand side is defined to be zero at $h=0$. In particular, for any
    $z\in\R^7$ and $R>0$, we have $\int_{C\cap B_R(z)}H(h)h^2\leq C_*R^{1.94}$.
\end{proposition}

\begin{proof}
    \proofpart{Interpolation of the two vector fields}
    Let $(J_0,A_0)$ and $(J_k^*,A_k^*)$ be the pairs in \textbf{Lemma~\ref{lem:3-1}} and
    \textbf{Lemma~\ref{lem:4-2}}, respectively. We will first choose $L_0\geq1$ sufficiently large and
    then choose $0<\alpha<1$ sufficiently small.

    For $h>0$, let's define $\ell=\log(\alpha/h)$. As a function of $\ell$, let $\lambda$ increase smoothly
    from $0$ to $1$ on $[0,L_0]$, and let $k$ increase smoothly from $k_0$ to $k_1$ on
    $[L_0,2L_0]$. We extend each function by its endpoint values on the two complementary
    half-lines. We choose the functions so that $|\dot\lambda|+|\dot k|\leq C_*/L_0$, where the dot denotes differentiation with
    respect to $\ell$. Let $h_0=\alpha e^{-2L_0}$. The functions $H,A,G$ and the vector fields
    $J,K$ are defined by
    \begin{equation}\label{eqn:5-2}
        \begin{aligned}
        H(h)&=h_0^{2k_1}\exp\left(2\int_{h_0}^h k(\log(\alpha/r))\frac{dr}r\right),\\
        A&=(1-\lambda)A_0+\lambda A_k^*,\qquad J=(1-\lambda)J_0+\lambda J_k^*,\\
        G&=\sqrt{HA},\qquad K=HhJ .
        \end{aligned}
    \end{equation}
    As $h$ decreases, $\ell$ increases. The dependence of $\lambda$ and $k$ on $\ell$ is
    summarized in the following table.
    \begin{align*}
        \begin{array}{c|c|c|l}
         \ell &\lambda& k &\textnormal{pair in use}\\ \hline
         (-\infty,0] &0&k_0 &(A_0,J_0)\\
         {}[0,L_0]&0\ \to\ 1&k_0&\textnormal{convex combination at }k_0\\
         {}[L_0,2L_0]&1&k_0\ \to\ k_1&(A^*_k,J^*_k)\\
         {}[2L_0,\infty)&1&k_1&(A^*_{k_1},J^*_{k_1})
        \end{array}
    \end{align*}
    In particular, $(1-\lambda)(k-k_0)=0$. Hence whenever $1-\lambda\ne0$, we have $k=k_0$. By
    the boundary conditions for the two vector fields, on either wall we have
    \begin{align*}
        K\cdot\nu=Hh\big((1-\lambda)bA_0/h+\lambda b A_k^*/h\big)=bG^2.
    \end{align*}
    If $0<h\leq h_0$, then $k=k_1$ and $H(h)=h^{2k_1}$. Moreover, for any $h>0$, by the
    fundamental theorem of calculus, we have
    \begin{align*}
        \frac{hH'}H=2k(\ell),\qquad
        \frac{d}{dh}\log\frac{H(h)}{h^{2k_1}}=\frac{2(k(\ell)-k_1)}{h}\leq0.
    \end{align*}
    Consequently, $H$ is increasing, $H(h)\leq h^{2k_1}$ and $\nabla H=2kHhv$. This explains our
    choice of $H$. In fact, if we used $h^{2k(\ell)}$, then its logarithmic derivative with
    respect to $\log h$ would be $2k-2\dot k\log h$, where $|\log h|$ can be large.

    \proofpart{Differentiation with fixed parameters}
    Let's first assume that $h>0$ and $g>0$. We use a superscript $0$ to indicate that we keep
    $\lambda,k$ fixed in $A,J$ when taking derivatives. We still differentiate $H$ with respect
    to $h$. By the product rule, we have
    \begin{align*}
        \frac{\Div^0(H h J)}{H h^2}
        &= \Div^{*,0} J+(2k+1)v\cdot J,\\
        \frac{\nabla^0\sqrt{H A}}{\sqrt H h}
        &=k\sqrt A\,v+\frac{\nabla^{*,0}A}{2\sqrt A}.
    \end{align*}
    Here $\nabla^{*,0}=h^{-1}\nabla^0$ and $\Div^{*,0}=h^{-1}\Div^0$. Since $hH'/H=2k$, the above
    formulas coincide at the point under consideration with those for the fixed exponent $k$.

    Let's define $G_0=\sqrt{H A_0}$ and $G_*=\sqrt{H A_k^*}$. Since $G^2=(1-\lambda)G_0^2+\lambda
    G_*^2$, by the Cauchy--Schwarz inequality, we have
    \begin{align*}
        |\nabla^0G|^2
        =\frac{|(1-\lambda)G_0\nabla^0G_0+\lambda G_*\nabla^0G_*|^2}
                    {(1-\lambda)G_0^2+\lambda G_*^2}
        \leq(1-\lambda)|\nabla^0G_0|^2+\lambda|\nabla^0G_*|^2.
    \end{align*}
    On the other hand, $\Div^0K$ is linear in $J$. Since $k=k_0$ whenever $1-\lambda\ne0$, by
    \eqref{eqn:3-3} and \eqref{eqn:4-2}, we obtain
    \begin{align*}
        \frac{\Div^0 K-|\nabla^0G|^2}{Hh^2}
        &\geq (1-\lambda)\mathcal B_{k_0}(J_0,A_0)
                             +\lambda\mathcal B_k(J_k^*,A_k^*)\\
        &\geq \frac{1+|D|^2}{200000}-C_*\lambda |Bp|^2 .
    \end{align*}

    \proofpart{Derivatives of the two parameters}
    We now consider the terms containing derivatives of $\lambda$ and $k$. Since
    $\nabla\ell=-\nabla h/h=-hv$, we have
    \begin{align}\label{eqn:5-3}
        \Div K=\Div^0K-Hh^2v\cdot\dot J,\qquad
        \nabla G=\nabla^0 G-\frac{\sqrt H h}{2\sqrt A}\dot A v,
    \end{align}
    where the dots in $\dot A$ and $\dot J$ indicate differentiation with respect to $\ell$
    through $\lambda$ and $k$ only. More precisely, we have
    \begin{align*}
        \dot A=\dot\lambda(A_k^*-A_0)+\lambda\dot k\,\partial_k A_k^*,
        \qquad
        \dot J=\dot\lambda(J_k^*-J_0)+\lambda\dot k\,\partial_k J_k^*.
    \end{align*}
    By differentiating \eqref{eqn:4-3} with respect to $k$, we obtain
    \begin{align*}
        \partial_k A_k^*=2a_* L s r(\widehat{c}),\qquad
        \partial_k J_k^*=2sZ_2+2a_* \widehat{c} L s r(\widehat{c})p.
    \end{align*}
    In particular, both derivatives are bounded. Moreover, the two vector fields are affine in
    $D$ with bounded coefficients. To estimate $\nabla^{*,0}A$, we use the boundedness of the
    first derivatives of $A_0,A_k^*$ with respect to $p,B$ and the inequalities
    \begin{align*}
        |\nabla^*p|=|B|=1,\qquad
        |\nabla^* B|=|D-v\otimes B|\leq 2|D|.
    \end{align*}
    By the choice of $\lambda$ and $k$, we then have
    \begin{align*}
        |\dot J|\leq C_*(1+|D|)/L_0,\quad
        |\dot A|\leq C_*/L_0,\quad |\nabla^0G|\leq C_*\sqrt H h(1+|D|).
    \end{align*}

    Let $E=\nabla G-\nabla^0G$. Since $A$ has a uniform positive
    lower bound and $|v|\leq |D|$, we have
    \begin{align*}
        |E|&\leq C_* L_0^{-1}\sqrt H h |D|,\\
        |\Div K-\Div^0 K|&\leq C_* L_0^{-1}Hh^2 |D|(1+|D|),\\
        \big||\nabla G|^2-|\nabla^0G|^2\big|
        &\leq 2|\nabla^0G||E|+|E|^2
           \leq C_* L_0^{-1}Hh^2(1+|D|^2).
    \end{align*}
    We now choose $L_0$ sufficiently large so that the sum of the coefficients of $Hh^2(1+|D|^2)$
    in the last two error estimates is at most $1/400000$. If $\lambda>0$, then $h<\alpha$ and
    $h^2|Bp|^2=|Mp|^2$. Consequently, since $D=T/h^2$, by the preceding estimates and
    \eqref{eqn:4-2}, we obtain
    \begin{align}\label{eqn:5-4}
        \Div K-|\nabla G|^2
        \geq c_*H(h)(h^2+|T|^2/h^2)-C_*\mathbf1_{\{h<\alpha\}}H|Mp|^2.
    \end{align}
    Similarly, we have $|K|+|G\nabla G|\leq C_* H(h)(h+|T|/h)$.

    \proofpart[The zero sets of h and p]{The zero sets of $h$ and $p$}
    We next justify the use of $G,K$ at points where $h=0$ or $p=0$. If $h=0$, then $G,K$ and
    $H|T|^2/h^2$ are defined to be zero. For $0<h<h_0$, we have $\lambda=1$ and $k=k_1$. Since
    $T,D^4u$ are locally bounded, we use the estimates
    \begin{align*}
        |\nabla h|\leq |T|,\qquad
        |\nabla B|\leq 2|T|/h,\qquad
        |\nabla D|\leq |D^4u|/h^2+2|T|^2/h^3.
    \end{align*}
    Since $G=h^{1.53}\sqrt{A^*_{k_1}}$, $K=h^{4.06}J^*_{k_1}$ and $J^*_{k_1}$ is affine in $D$,
    on each compact subset of $\overline C$ there exists some constant $C_{\rm loc}$ such that
    \begin{align*}
        \begin{array}{ll}
        |G|\leq C_{\rm loc}h^{1.53},&
        |\nabla G|\leq C_{\rm loc}h^{0.53},\\
        |K|\leq C_{\rm loc}h^{2.06},&
        |\nabla K|\leq C_{\rm loc}h^{1.06}.
        \end{array}
    \end{align*}
    For example, the terms in $\nabla K$ involving $D$ or
    $\nabla D$ are bounded by a constant times
    \begin{align*}
        h^{3.06}|T|\,|D|
        +h^{4.06}\big((h+|T|/h)|D|+|\nabla D|\big)
        \leq C_{\rm loc} h^{1.06}.
    \end{align*}
    If $h(x_0)=0$, then $h(x)\leq C_{\rm loc}|x-x_0|$. By the estimates for $G$ and $K$, their
    difference quotients at $x_0$ tend to zero. Since their gradients also tend to zero as
    $h\to0$, we conclude that both extensions are $C^1$ across $\{h=0\}$. The same argument
    applies to $\sqrt H=h^{1.53}$ near $\{h=0\}$. For $0<h<h_0$,
    we have
    \begin{align*}
        \frac{\sqrt H}{h}|\nabla h|
         &=\frac{|\nabla\sqrt H|}{k_1}\leq h^{0.53}|T|,\qquad
        \frac{H}{h}|T|=h^{2.06}|T|,\qquad
        \frac{H}{h^2}|T|^2=h^{1.06}|T|^2.
    \end{align*}
    Since $T$ is locally bounded, all three expressions extend
    continuously by zero across $\{h=0\}$. We use these extensions
    in the integrals below. If $x_0\in\partial C$ and $h(x_0)=0$,
    then both sides of $K\cdot\nu=bG^2$ vanish at $x_0$.

    On the other hand, if $p=0$ and $h>0$, then by \textbf{Lemma~\ref{lem:3-1}} and the positive lower
    bound for $A$, we know that $G$ and $K$ are locally Lipschitz.
    By \textbf{Lemma~\ref{lem:2-1}}, we have
    $|\{p=0,\ h>0\}|\leq|\{x\in C:p(x)=0\}|=0$.

    Consequently, $G,K$ are locally Lipschitz on $\overline C$, and their weak derivatives
    satisfy \eqref{eqn:5-4} almost everywhere. By applying the divergence theorem to $\eta^2K$
    and the stability inequality to $\eta G$, we conclude that \eqref{eqn:3-1} holds for these
    functions.

    \proofpart{Reduction to an estimate for the error term}
    For simplicity, let's define
    \begin{align*}
        X_0=\int\eta^2H(h)(h^2+|T|^2/h^2),\quad Y_0=\int H|\nabla\eta|^2,
        \quad I_0=\int_{\{h<\alpha\}}\eta^2H|Mp|^2.
    \end{align*}
    By multiplying \eqref{eqn:5-4} by $\eta^2$ and integrating over $C$, we obtain the lower
    bound $c_*X_0-C_*I_0$ for the integral of the left hand side. On the other hand, by
    \eqref{eqn:3-1}, this integral is bounded from above by
    \begin{align*}
        \int G^2|\nabla\eta|^2+2\int\eta(G\nabla G-K)\cdot\nabla\eta
               \leq C_*(Y_0+\sqrt{X_0Y_0}).
    \end{align*}
    Here we used the Cauchy--Schwarz inequality and $(h+|T|/h)^2\leq2(h^2+|T|^2/h^2)$. Since
    $C_*\sqrt{X_0Y_0}\leq c_*X_0/2+C_*^2Y_0/(2c_*)$, we obtain
    \begin{align}\label{eqn:5-5}
        X_0\leq C_0(Y_0+I_0)
    \end{align}
    for some constant $C_0$ independent of $\alpha$. Indeed,
    $hH'/H=2k\in[2k_0,2k_1]$, and a change in $\alpha$ only translates
    the two functions $\lambda$ and $k$ of $-\log h$. Their ranges and
    the bounds for $|\dot\lambda|+|\dot k|$ stay the same.
    It remains to estimate $I_0$. For any
    $0<\tau<1$, we consider separately the regions $q<\tau$ and $q\geq\tau$.

    \proofpart[The region q less than tau]{The region $q<\tau$}
    Since $q=0$ on both walls, we can use $\eta^2H\min(q,\tau)$ as a test function in the
    equation $-\Delta q=2h^2$. By the chain rule, we have
    $\nabla\min(q,\tau)=\mathbf1_{\{q<\tau\}}\nabla q$ almost everywhere. Since $\nabla q=-2Mp$
    and $|\nabla H|\leq2k_1H|T|/h$, by integration by parts we obtain
    \begin{align*}
        4\int_{\{q<\tau\}}\eta^2 H |Mp|^2
        &=2\int\eta^2 H h^2\min(q,\tau)
           -\int\min(q,\tau)\nabla q\cdot\nabla(\eta^2H)\\
        &\leq 8\tau(X_0+Y_0).
    \end{align*}

    In fact, since $|\nabla q|\leq2h$, we have
    \begin{align*}
        2\tau\int\eta^2Hh^2&\leq 2\tau X_0,\\
        2\tau\int |\eta|H|\nabla q|\,|\nabla\eta|
            &\leq 4\tau\sqrt{X_0Y_0}\leq2\tau(X_0+Y_0),\\
        \tau\int\eta^2|\nabla q|\,|\nabla H|
            &\leq4k_1\tau\int\eta^2H|T|\leq2k_1\tau X_0 .
    \end{align*}
    In the last line we used $2|T|\leq h^2+|T|^2/h^2$.

    \proofpart[The region q at least tau]{The region $q\geq\tau$}
    Let's define $F=\eta\sqrt H q$. Since $F=0$ on both walls, $\Div(up)=g^2$ and $|u|\leq1$, by
    integrating $\Div(F^2up)$ over $C$ and applying the Cauchy--Schwarz inequality, we have
    \begin{align*}
        \int g^2 F^2=-2\int u Fp\cdot\nabla F\leq
                   2\|gF\|_2\|\nabla F\|_2,\qquad
        \int g^2 F^2\leq4\int|\nabla F|^2\leq48(X_0+Y_0).
    \end{align*}

    To prove the last inequality, we first observe that
    \begin{align*}
        \nabla F=\sqrt H q\nabla\eta
               +k\eta\sqrt H q\,\nabla h/h+\eta\sqrt H \nabla q,
        \qquad 0\leq q\leq1.
    \end{align*}
    Since the square of a sum of three terms is bounded by three times the sum of their squares,
    we obtain
    \begin{align*}
        \int|\nabla F|^2
        \leq 3Y_0+3\int\eta^2H\big(k_1^2|T|^2/h^2+4h^2\big)
        \leq12(X_0+Y_0).
    \end{align*}

    If $h<\alpha$ and $q\geq\tau$, then $|Mp|^2\leq h^2g^2\leq\alpha^2g^2q^2/\tau^2$. Combining
    the estimates on the two regions, we have
    \begin{align*}
        I_0\leq(2\tau+48\alpha^2/\tau^2)(X_0+Y_0).
    \end{align*}
    By taking $\tau=\alpha^{2/3}$, we have $\alpha^2/\tau^2=\tau$. We now choose $\alpha$
    sufficiently small so that $50C_0\alpha^{2/3}\leq1/2$. By substituting the above estimate
    into \eqref{eqn:5-5}, we obtain
    \begin{align*}
        X_0\leq C_0Y_0+\tfrac12(X_0+Y_0)
              \quad\Longrightarrow\quad X_0\leq(2C_0+1)Y_0.
    \end{align*}
    This proves \eqref{eqn:5-1}.

    \proofpart{The choice of the cutoff function}
    Finally, let's define $P_0=2+2k_1=5.06$. For any compactly supported Lipschitz function
    $\psi$ with $0\leq\psi\leq1$, we take $\eta=\psi^{P_0/2}$. Since $H^{2/P_0}\leq
    h^{2(P_0-2)/P_0}$, the integrand on the right hand side of \eqref{eqn:5-1} is bounded from
    above by
    \begin{align*}
        C_* (\psi^{P_0}H h^2)^{1-2/P_0} |\nabla\psi|^2.
    \end{align*}
    Indeed, this follows by writing $H=H^{1-2/P_0}H^{2/P_0}$ and using $P_0-2=P_0(1-2/P_0)$.
    Let's define $I=\int\psi^{P_0}Hh^2$. By H\"older's inequality with exponents $P_0/(P_0-2)$
    and $P_0/2$, we have
    \begin{align*}
        I\leq C_* I^{1-2/P_0}\left(\int|\nabla\psi|^{P_0}\right)^{2/P_0}.
    \end{align*}
    If $I>0$, then by dividing by $I^{1-2/P_0}$ and raising both sides to the power $P_0/2$, we
    obtain $I\leq C_*\int|\nabla\psi|^{P_0}$. This inequality also holds for $I=0$. In
    particular, by taking $\psi=\min(1,(2-|x-z|/R)_+)$, we obtain
    \begin{align*}
        \int_{C\cap B_R(z)}Hh^2\leq C_*\int|\nabla\psi|^{P_0}
        \leq C_* R^{-P_0}|B_{2R}|=C_*'R^{7-5.06}.
    \end{align*}
    Since $7-5.06=1.94$, this proves \eqref{eqn:1-3} and completes the proof of the proposition.
\end{proof}

\section{The distance to the two walls and angular estimates}\label{sec:6}

In this section we will show that every point in $\overline C$ is
close to both walls. We first establish a Sobolev inequality on $C$.
Since the level sets of $u$ are six-dimensional and $-1<u<1$ in $C$,
by integrating over the level sets we obtain an estimate with the
factor $R^{-6}$, although $C$ is an open subset of $\R^7$.

\subsection{Two inequalities on six-dimensional surfaces}
Let $\Sigma$ be a smooth six-dimensional surface immersed in $\R^7$.
By the Michael--Simon Sobolev inequality \cite{MS}, we have
\begin{align}\label{eqn:6-1}
    \|\varphi\|_3^2
       \leq K\int\big(|\nabla_\Sigma\varphi|^2+|\mathbf H|^2\varphi^2\big)
\end{align}
for any Lipschitz function $\varphi$ with compact support in the interior
of $\Sigma$. Here $\mathbf H=\Delta_\Sigma X$ is the trace of the
vector-valued second fundamental form of the immersion $X$. All the
integrals are taken with respect to the induced volume on $\Sigma$,
counting each branch separately.

Here we use the $L^1$ inequality with $|\varphi|^{5/2}$. Since
$(5/2)(6/5)=3$, by the Cauchy--Schwarz inequality, we have
\begin{align*}
    \left(\int_\Sigma|\varphi|^3\right)^{5/6}
    \leq K\left(\int_\Sigma|\varphi|^3\right)^{1/2}
         \left(\int_\Sigma\big(|\nabla_\Sigma\varphi|^2
                          +|\mathbf H|^2\varphi^2\big)\right)^{1/2}.
\end{align*}
For $\varphi\ne0$, division by $\|\varphi\|_3^{3/2}$ and squaring
yield \eqref{eqn:6-1}.

For a compact immersed minimal domain $D^6$ with smooth boundary, we
will also use the sharp isoperimetric inequality of Brendle
\cite[Corollary~2]{Br}, that is,
\begin{align}\label{eqn:6-2}
    |\partial D|\geq6(\omega_5/6)^{1/6}|D|^{5/6},
    \qquad \omega_5=|\mathbb S^5|.
\end{align}
Here we have identified $\R^7$ with $\R^7\times\{0\}$ in $\R^8$ and
applied the inequality to the constant function $1$, since
$|B_1^6|=\omega_5/6$. For the immersed case, see also
\cite[(7.8)]{HLW}.

\subsection{Estimates on a connected component}
In the following, if a function is defined only on $C$, then
$\int_{B_R(z)}$ denotes the integral over $C\cap B_R(z)$.

\begin{lemma}\label{lem:6-1}
    Let $C$ be as in \textbf{Section~\ref{sec:2}}. There exists a constant $D_0>0$
    such that for any $x\in\overline C$ and $\sigma=\pm1$, there exists
    some $z_*\in\partial C$ such that $u(z_*)=\sigma$ and $|x-z_*|\leq D_0$.
    Furthermore, for any $z\in\R^7$ and $R\geq1$, we have
    \begin{align}\label{eqn:6-3}
        \int_{B_R(z)}q\leq K R^5\qquad(R\geq1).
    \end{align}
    For any unit vector $e$, let's define the following quantities, where
    $f_e$ denotes the nonnegative square root.
    \begin{align*}
        P_e=I-e\otimes e,\quad f_e^2=|P_ep|^2+q^2/30,\quad
        B_0=(1+g^2)/2,\quad d_*=1/2000.
    \end{align*}
    Then for any $z\in\R^7$ and $R\geq1$, we have
    \begin{align}\label{eqn:6-4}
        \sup_{\overline C\cap B_{R/2}(z)}\min(f_e,d_*)^2
              \leq K R^{-6}\int_{B_R(z)}f_e^2.
    \end{align}
    For $0<2\beta\leq d_*$, let $F_\beta(s)=(s-\beta)_+^2$ if
    $s\leq2\beta$, and let $F_\beta$ agree with its tangent line at
    $2\beta$ if $s>2\beta$. Then $W_e=B_0F_\beta(f_e/B_0)$ is bounded
    and locally Lipschitz on $\overline C$. For any Lipschitz function
    $\eta$ with compact support in $\overline C$, we have
    \begin{align}\label{eqn:6-5}
        \int\eta^2|\nabla W_e|^2
              \leq K_\beta\int W_e^2|\nabla\eta|^2.
    \end{align}
\end{lemma}

\begin{proof}
    We first establish two integral inequalities for functions which
    need not vanish on $\partial C$. We will apply these inequalities
    to suitable functions of $g$ and $f_e$.

    \proofpart{A Poincar\'e inequality}
    Let $\phi$ be a Lipschitz function on $\overline C$ with compact
    support in $B_R(z)$, and let $X_1=\|\nabla\phi\|_2$ and
    $Y_1=\|\phi\|_2$. By \eqref{eqn:2-4}, we have
    $\|\mathcal T\|_{\rm op}\leq2$ and $\tr\mathcal T=7+5g^2$.
    Since $\mathcal T\nu=0$ on $\partial C$, by applying the divergence
    theorem to $\phi^2\mathcal T(x-z)$, we obtain
    \begin{align}\label{eqn:6-6}
        7Y_1^2\leq\int\phi^2\tr\mathcal T
          =-2\int\phi\,\nabla\phi\cdot\mathcal T(x-z)
          \leq4R X_1Y_1.
    \end{align}

    \proofpart{A Sobolev inequality on the level sets}
    Let $s\in(-1,1)$ be a regular value of $u$, $\Sigma_s=C\cap\{u=s\}$
    and $n=p/g$. Since $n\cdot D_n n=0$ and $\Delta u=0$, we have
    \begin{align*}
        |\mathbf H_{\Sigma_s}|=|\Div n|
        =\left|\frac{\Delta u}g-\frac{p\cdot Mp}{g^3}\right|
        \leq h/g.
    \end{align*}
    Let's define $v_1=g^{1/2}\phi$. Since $|u|=1$ on $\partial C$,
    $\Sigma_s\cap\supp\phi$ is a compact subset of $C$. On this
    compact set $g>0$, so $v_1$ is an admissible test function in
    \eqref{eqn:6-1}. No lower bound for $g$ independent of $s$ is needed.
    For almost every $s$ the ambient gradient of $\phi$ exists almost
    everywhere on $\Sigma_s$, by the coarea formula. At such points,
    by the product rule, we have
    \begin{align*}
        g|\nabla_\Sigma v_1|^2
          &\leq 2g^2|\nabla\phi|^2+\tfrac12|\nabla g|^2\phi^2,\\
        g|\mathbf H_{\Sigma_s}|^2 v_1^2&\leq h^2\phi^2 .
    \end{align*}
    Since almost every $s$ is a regular value, we can apply
    \eqref{eqn:6-1} to $v_1$ on $\Sigma_s$ and integrate with respect
    to $s$. By the coarea formula
    $\int_{-1}^1\int_{\Sigma_s}F\dd\HH^6\dd s=\int_C Fg$,
    $|\nabla g|\leq h$ and \eqref{eqn:2-1}, we obtain
    \begin{align*}
        \int_{-1}^1\|v_1\|_{L^3(\Sigma_s)}^2\,ds
          \leq K\int(g^2|\nabla\phi|^2+h^2\phi^2)\leq KX_1^2.
    \end{align*}

    \proofpart{An integral inequality on the component}
    In order to estimate $A(s)=\int_{\Sigma_s}g\phi^2=\int_{\Sigma_s}v_1^2$
    uniformly in $s$, let $\zeta\in C^\infty_c(-1,1)$.
    Since $\zeta(u)=0$ on $\partial C$, by the coarea formula and
    integration by parts, we have
    \begin{align*}
        \int_{-1}^1 \zeta'(s)A(s)\,ds
        =\int\zeta'(u)g^2\phi^2=-2\int\zeta(u)\phi p\cdot\nabla\phi.
    \end{align*}
    Taking the supremum over all such $\zeta$ with $|\zeta|\leq1$,
    we know that the total variation of $A$ on $(-1,1)$ is at most
    $2X_1Y_1$. Since the essential supremum of $A$ is at most its
    average plus its total variation, we have
    \begin{align*}
        \operatorname*{ess\,sup} A
             \leq\tfrac12\int_{-1}^1 A(s)\dd s+2X_1Y_1
             =\tfrac12\int g^2\phi^2+2X_1Y_1
             \leq Y_1^2/2+2X_1Y_1.
    \end{align*}
    Since $|v_1|^{8/3}=(|v_1|^3)^{2/3}(|v_1|^2)^{1/3}$ and
    $g|v_1|^{8/3}=g^{7/3}|\phi|^{8/3}$, by H\"older's inequality on
    each level set and the above two estimates, we obtain
    \begin{align*}
        \int g^{7/3}|\phi|^{8/3}
          \leq\int_{-1}^1\|v_1\|_{L^3(\Sigma_s)}^2 A(s)^{1/3}\,ds
          \leq K X_1^2(Y_1^2+X_1Y_1)^{1/3}.
    \end{align*}

    \proofpart[An estimate near g = 0]{An estimate near $g=0$}
    If $g\geq1/2$, then $g^{7/3}\geq2^{-7/3}$. To estimate the integral
    over $\{g\leq1/2\}$, let's define $\chi(t)=\min(1,(3-4t)_+)$ and
    $v_2=\chi(g)\phi$ in $C$. Since $g=1$ on $\partial C$, $v_2$
    vanishes near the walls and we can extend $v_2$ by zero outside $C$.
    By \eqref{eqn:2-1}, we have
    \begin{align*}
        \|v_2\|_2\leq Y_1,\qquad
        \|\nabla v_2\|_2\leq X_1+4\|h\phi\|_2\leq(1+4\sqrt7)X_1.
    \end{align*}
    Since $3/8=(1/8)(1/2)+(7/8)(5/14)$, by interpolation and the
    Sobolev inequality in $\R^7$, we obtain
    \begin{align*}
        \int_{\{g\leq1/2\}}|\phi|^{8/3}
        \leq\|v_2\|_{8/3}^{8/3}
        \leq \|v_2\|_2^{1/3}\|v_2\|_{14/5}^{7/3}\leq K Y_1^{1/3} X_1^{7/3}.
    \end{align*}
    Combining the estimates on $\{g\geq1/2\}$ and $\{g\leq1/2\}$ and
    using $Y_1\leq(4R/7)X_1$ in \eqref{eqn:6-6}, for any $R\geq1$ we have
    \begin{align*}
        \int|\phi|^{8/3}
          \leq K\big((R^2+R)^{1/3}+R^{1/3}\big)X_1^{8/3}
          \leq K R^{2/3}X_1^{8/3}.
    \end{align*}
    Raising this inequality to the power $3/4$ and multiplying by
    $R^{-9/2}$, we obtain
    \begin{align}\label{eqn:6-7}
        \left(R^{-6}\int |\phi|^{8/3}\right)^{3/4}
                        \leq K R^2 R^{-6}\int|\nabla\phi|^2.
    \end{align}

    \proofpart{Two subsolutions}
    We now consider the functions $(g^2+\varepsilon^2)^{1/2}$ and
    $(f_e^2+\varepsilon^2)^{1/2}$, where $0<\varepsilon\leq1$.
    Since $|P_ep|^2\leq g^2=1-q$ and $0\leq q\leq1$, we have
    $f_e^2\leq1-q+q^2/30\leq1$. Hence $\varepsilon\leq v\leq\sqrt2$
    in both cases. We claim that either function $v$ satisfies
    \begin{align}\label{eqn:6-8}
        v\Delta v\geq h^2/200,\quad |\nabla v|\leq2h,\quad
                    \partial_\nu v=b(v-\varepsilon^2/v).
    \end{align}

    \proofpart{Derivatives of the two subsolutions}
    If $v^2=g^2+\varepsilon^2$, then by direct computation we have
    \begin{align*}
        \nabla v=Mp/v,\qquad
        v\Delta v=h^2-|Mp|^2/v^2\geq h^2/7,\qquad
        v\partial_\nu v=p\cdot M\nu=b g^2.
    \end{align*}
    Here we have used $\|M\|_{\rm op}^2\leq6h^2/7$, since $\tr M=0$.

    We next consider $v^2=f_e^2+\varepsilon^2$. Let $s=|P_ep|$.
    If $s>0$, let $a_1=P_ep/s$. If $s=0$, we choose any unit vector
    $a_1\perp e$. Let $\xi_1,\ldots,\xi_5$ be such that
    $e,a_1,\xi_1,\ldots,\xi_5$ form an orthonormal basis of $\R^7$.
    For $s+q>0$, let's define
    \begin{align*}
        w=\frac{q a_1+2sp}{\sqrt{q^2+4s^2}},\qquad
        \lambda=\frac{q^2+4s^2}{q^2+30s^2}.
    \end{align*}
    Since $a_1\cdot p=s$ and $q+g^2=1$, we have
    $|q a_1+2sp|^2=q^2+4s^2$, which implies that $|w|=1$.
    Let $Z=(P_ep,q/\sqrt{30})$. Then $v^2=|Z|^2+\varepsilon^2$.
    For the $j$-th coordinate vector $e_j$, we have
    \begin{align*}
        \partial_j Z=(P_e Me_j,-2p\cdot Me_j/\sqrt{30}),\qquad
        \Delta Z=(0,-2h^2/\sqrt{30}).
    \end{align*}
    Since $v\,\partial_jv=Z\cdot\partial_jZ$, we obtain
    \begin{align*}
        v\Delta v=|\nabla Z|^2-\frac{\sum_j(Z\cdot\partial_jZ)^2}{v^2}
                          -\frac q{15}h^2.
    \end{align*}
    To estimate the first two terms, we observe that for any vector
    $Y$ and any $Z\ne0$, we have
    \begin{align*}
        |Y|^2-\frac{(Z\cdot Y)^2}{|Z|^2+\varepsilon^2}
        =|\operatorname{proj}_{Z^\perp} Y|^2
              +\frac{\varepsilon^2(Z\cdot Y)^2}{|Z|^2(|Z|^2+\varepsilon^2)}.
    \end{align*}
    We apply this identity to $Y=\partial_jZ$ for each $j$. In $Z^\perp$
    we consider the following six orthonormal vectors
    \begin{align*}
           (\xi_i,0)\quad(1\leq i\leq5),\qquad
        \frac{(q a_1,-\sqrt{30}\,s)}{\sqrt{q^2+30s^2}}.
    \end{align*}
    Since the components of $\partial_j Z$ in the last direction form the
    vector $M(q a_1+2sp)/\sqrt{q^2+30s^2}=\sqrt\lambda Mw$, by summing
    the squares of the components in the above six directions, we obtain
    \begin{align*}
        v\Delta v\geq L-\tfrac q{15}h^2,\qquad
              L=\lambda|Mw|^2+\sum_i|M\xi_i|^2.
    \end{align*}

    \proofpart{An estimate for the remaining diagonal entry}
    Since $w$ belongs to the plane spanned by $e,a_1$, we can choose a
    unit vector $\xi_6$ in this plane such that $\xi_6\perp w$.
    Let $m_{ij}$ denote the entries of $M$ in the orthonormal basis
    $w,\xi_1,\ldots,\xi_6$, where the index of $w$ is $0$. Let's define
    $d_0=\lambda,\ d_1=\cdots=d_5=1,\ d_6=0$.
    Since $\tr M=0$, by the Cauchy--Schwarz inequality, we have
    \begin{align*}
        L&=\sum_{i=0}^5 d_im_{ii}^2+\sum_{i<j}(d_i+d_j)m_{ij}^2,\\
        m_{66}^2&=\left(\sum_{i=0}^5 m_{ii}\right)^2
            \leq(1/\lambda+5)\sum_{i=0}^5 d_im_{ii}^2 .
    \end{align*}
    Since $d_i\geq\lambda$ for $0\leq i\leq5$ and $d_i+d_j\geq\lambda$
    for $i<j$, we have $\sum_{i=0}^5m_{ii}^2\leq\lambda^{-1}\sum_{i=0}^5 d_im_{ii}^2$
    and $2\sum_{i<j}m_{ij}^2\leq2\lambda^{-1}\sum_{i<j}(d_i+d_j)m_{ij}^2$.
    Combining these estimates with the estimate for $m_{66}^2$, we obtain
    $h^2\leq(2/\lambda+5)L$. Since $2/15\leq\lambda\leq1$, we have
    $2/\lambda+5\leq20$. To estimate $L-qh^2/15$, we observe that
    \begin{align*}
        q(2/\lambda+5)=7q+\frac{52q s^2}{q^2+4s^2}.
    \end{align*}
    We claim that
    \begin{align*}
        \frac{q s^2}{q^2+4s^2}\leq\frac18,\qquad
        q(2/\lambda+5)\leq7+52/8.
    \end{align*}
    In fact, since $s^2\leq1-q$ and the fraction is nondecreasing in
    $s^2$, we have
    \begin{align*}
        \frac{q s^2}{q^2+4s^2}
            \leq \frac{q(1-q)}{(2-q)^2},\qquad
        (2-q)^2-8q(1-q)=(3q-2)^2\geq0.
    \end{align*}
    It follows that
    \begin{align*}
        L-\tfrac q{15}h^2
        \geq \frac{1-q(2/\lambda+5)/15}{2/\lambda+5}h^2
        \geq \frac{1-13.5/15}{20}h^2=\frac{h^2}{200}.
    \end{align*}
    If $s=q=0$, then $\nabla v=0$ and
    $v\Delta v\geq |P_e M|^2=h^2-|Me|^2\geq h^2/7$.
    In either case, we have
    \begin{align*}
        |\nabla v|^2\leq |DZ|^2\leq(1+4/30)h^2,\qquad
        v\,\partial_\nu v=(P_ep)\cdot(P_eM\nu)=b s^2
                                 \quad\textnormal{on }\partial C
    \end{align*}
    since $q=0$ and $M\nu=b p$ on $\partial C$. This proves our claim.

    \proofpart{The Robin boundary condition}
    Let $t=v/B_0$ and $G=B_0 F(t)$, where $F$ is a nonnegative,
    nondecreasing convex function. By the chain rule, we have
    \begin{align*}
        \nabla G&=F'\nabla v+(F-tF')\nabla B_0,\\
        \Delta G&=F'\Delta v+(F-tF')\Delta B_0
                         +F''\nabla t\cdot(\nabla v-t\nabla B_0).
    \end{align*}
    Since $\nabla v-t\nabla B_0=B_0\nabla t$, $\Delta B_0=h^2$ in $C$
    and $B_0=1,\ \partial_\nu B_0=b$ on $\partial C$, we obtain
    \begin{equation}\label{eqn:6-9}
        \begin{aligned}
        \Delta G&=F'\Delta v-(tF'-F)h^2+B_0 F''|\nabla t|^2,\\
        \partial_\nu G-bG&=-b\varepsilon^2 F'/v\leq0 .
        \end{aligned}
    \end{equation}
    In the following we will choose $F$ such that
    $0\leq tF'-F\leq d_* F'$. Since $v\leq2$, by \eqref{eqn:6-8} we have
    $\Delta v\geq h^2/400\geq2d_*h^2$. This yields a lower bound for
    $\Delta G$. On the other hand, by \eqref{eqn:6-9} and the stability
    inequality applied to $\eta G$, we obtain
    \begin{align*}
        \int\eta^2 G\Delta G
        &=\int_{\partial C}\eta^2 G\partial_\nu G
            -\int\eta^2|\nabla G|^2-2\int\eta G\nabla\eta\cdot\nabla G\\
        &\leq\int|\nabla(\eta G)|^2
            -\int\eta^2|\nabla G|^2-2\int\eta G\nabla\eta\cdot\nabla G\\
        &=\int G^2|\nabla\eta|^2 .
    \end{align*}
    Combining the above two inequalities, we have
    \begin{align}\label{eqn:6-10}
        \int\eta^2 G\big(d_*F'h^2+B_0 F''|\nabla t|^2\big)
                 \leq \int\eta^2 G\Delta G\leq\int G^2|\nabla\eta|^2.
    \end{align}
    For each function $F$ considered below, $F'$ is continuous and locally
    Lipschitz on $(0,\infty)$. Since $t\geq\varepsilon>0$, the weak
    chain rule justifies \eqref{eqn:6-9} and \eqref{eqn:6-10}. At any point
    of discontinuity $t_0$ of $F''$, the choice of $F''(t_0)$ does not
    affect the integral, since $\nabla t=0$ almost everywhere on
    $\{t=t_0\}$.

    \proofpart{An estimate for the angular cutoff}
    We first consider $F=F_\beta$. By the definition of $F_\beta$, we have
    \begin{align*}
        \begin{array}{c|ccc}
         t & F_\beta & F_\beta' & tF_\beta'-F_\beta\\ \hline
         t\leq\beta & 0&0&0\\
         \beta<t<2\beta &(t-\beta)^2 &2(t-\beta)&(t+\beta)(t-\beta)\\
         t\geq2\beta &2\beta t-3\beta^2 &2\beta &3\beta^2
        \end{array}
    \end{align*}
    In particular, $0\leq tF'-F\leq(3\beta/2)F'\leq d_* F'$.
    Since $1/2\leq B_0\leq1$ and $|\nabla B_0|=|Mp|\leq h$, we have
    $0<t\leq4$ and $|\nabla t|\leq 2(|\nabla v|+t|\nabla B_0|)\leq12h$.
    It follows from $\nabla G=F\nabla B_0+B_0F'\nabla t$ that
    \begin{align*}
        |\nabla G|^2\leq2 F^2 h^2+2B_0^2(F')^2|\nabla t|^2.
    \end{align*}
    Here $F^2\leq t F F'\leq4FF'$. If $\beta<t<2\beta$, then
    $(F')^2=2FF''$. If $t\geq2\beta$, then $F\geq\beta^2$, which implies
    that $(F')^2\leq(2/\beta)FF'$. Hence
    \begin{align*}
        |\nabla G|^2
        \leq K_\beta G\big(d_*F'h^2+B_0F''|\nabla t|^2\big).
    \end{align*}
    For the second choice of $v$, we have $f_e=|Z|$, where
    $Z=(P_ep,q/\sqrt{30})$ is smooth up to the two walls. Since
    \begin{align*}
       |f_e(x)-f_e(y)|\leq |Z(x)-Z(y)|,\qquad
       0\leq f_e/B_0\leq2,\qquad 0\leq F_\beta'\leq2\beta,
    \end{align*}
    $f_e$ is locally Lipschitz even at its zeros. Since $B_0\geq1/2$,
    $W_e=B_0F_\beta(f_e/B_0)$ is bounded and locally Lipschitz on
    $\overline C$. Moreover, by \eqref{eqn:6-10} we have
    \begin{align*}
        |G-W_e|&\leq2\beta\big(\sqrt{f_e^2+\varepsilon^2}-f_e\big)
                       \leq 2\beta\varepsilon,\\
        \int\eta^2|\nabla G|^2&\leq K_\beta\int G^2|\nabla\eta|^2 .
    \end{align*}
    By taking a cutoff equal to one near $\supp\eta$, we obtain a
    uniform $L^2$ bound for $\nabla G$ there. The uniform convergence
    identifies every weak limit with $\nabla W_e$ in $C$. By weak
    lower semicontinuity, we obtain \eqref{eqn:6-5}.

    \proofpart{Estimates for powers of the truncated function}
    For $k=1$ or $k\geq4/3$, let $U_k=\min(t,d_*)^k$. We now consider
    \begin{align*}
        F(t)=
        \begin{cases}
         t^k,& t\leq d_*,\\
         d_*^k+k d_*^{k-1}(t-d_*),& t>d_* .
        \end{cases}
    \end{align*}
    If $F'>0$, then we have
    \begin{align*}
        \frac{tF'-F}{F'}=\frac{k-1}{k}\min(t,d_*),\quad
        U_k\leq2G\leq K k U_k,
    \end{align*}
    since $t\leq4$ and $d_*$ is fixed. If $k\geq4/3$ and $t<d_*$, then
    \begin{align*}
        FF''=\frac{k-1}{k}(F')^2\geq\tfrac14(F')^2,\qquad
        |\nabla U_k|^2=(F')^2|\nabla t|^2\leq16 G B_0 F''|\nabla t|^2.
    \end{align*}
    If $t>d_*$, then $\nabla U_k=0$. On the other hand, if $k=1$, then
    $G=v$ and
    \begin{align*}
        |\nabla U_1|^2\leq144h^2\leq 28800G\Delta G.
    \end{align*}
    In either case, by \eqref{eqn:6-10}, we have
    $\int\eta^2|\nabla U_k|^2\leq K\int G^2|\nabla\eta|^2$.
    Since $G\leq K k U_k$, by the product rule, we obtain
    \begin{align*}
        \int |\nabla(\eta U_k)|^2\leq K k^2\int U_k^2|\nabla\eta|^2.
    \end{align*}

    \proofpart{A uniform bound by iteration}
    Let $w_*=\min(t,d_*)$, $r_j=R(1/2+2^{-j-1})$ and $k_j=(4/3)^j$.
    For any $r\leq R$, let's define
    $\|w\|_{a,r}=(R^{-6}\int_{B_r(z)}|w|^a)^{1/a}$.
    We choose a cutoff $\eta$ which is equal to one on $B_{r_{j+1}}(z)$,
    has support in $B_{r_j}(z)$ and satisfies $|\nabla\eta|\leq K2^j/R$.
    By applying \eqref{eqn:6-7} to $\eta U_{k_j}$, we obtain
    \begin{align*}
        \|w_*\|_{2k_{j+1},r_{j+1}}
        \leq (K k_j 2^j)^{1/k_j}\|w_*\|_{2k_j,r_j}.
    \end{align*}
    Here we used $(8/3)k_j=2k_{j+1}$ and $R^2|\nabla\eta|^2\leq K4^j$
    in \eqref{eqn:6-7} before taking the $2k_j$-th root. Since $k_j=(4/3)^j$, the logarithm
    of the product of the factors on the right hand side is at most
    \begin{align*}
        \sum_{j\geq0}(3/4)^j\big(\log K+j\log(8/3)\big)
                             =4\log K+12\log(8/3).
    \end{align*}
    Since $\|w_*\|_{2k_j,R/2}$ tends to the essential supremum of $w_*$
    on $C\cap B_{R/2}(z)$ and $w_*$ is continuous up to the walls, by
    iteration we have
    \begin{align*}
        \sup_{\overline C\cap B_{R/2}(z)}\min(v,d_*)^2
        \leq\sup_{\overline C\cap B_{R/2}(z)}w_*^2
        \leq K R^{-6}\int_{B_R(z)}v^2,
    \end{align*}
    where $\min(v,d_*)\leq w_*\leq2v$. Letting $\varepsilon\downarrow0$,
    for the second choice of $v$ we obtain \eqref{eqn:6-4}. For the first
    choice, if $z\in\partial C$, then we have
    \begin{align}\label{eqn:6-11}
        \int_{B_R(z)}g^2\geq c_*R^6.
    \end{align}
    Indeed, $g(z)=1$ and hence $\min(g(z),d_*)=d_*$.

    \proofpart[An integral estimate for q times g squared]{An integral estimate for $qg^2$}
    In what follows, $B_R$ denotes a ball with arbitrary center, and
    balls of different radii have the same center unless otherwise indicated.
    By \eqref{eqn:2-1}, choosing a cutoff equal to one on $B_{2R}$ and
    supported in $B_{4R}$, we obtain
    \begin{align*}
        \int_{B_{2R}}h^2\leq 7 K R^{-2}|B_{4R}|\leq K'R^5.
    \end{align*}
    Let's define $w_0=1-u^2$. Then $\nabla w_0=-2up$ and
    $\Delta w_0=-2g^2$. Since $q=w_0=0$ on both walls, the vector field
    $q\nabla w_0-w_0\nabla q$ vanishes on $\partial C$. Moreover, we have
    \begin{align*}
        \Div(q\nabla w_0-w_0\nabla q)
            =q\Delta w_0-w_0\Delta q=2w_0h^2-2qg^2.
    \end{align*}
    Let $0\leq\eta\leq1$ be a cutoff equal to one on $B_R$ and supported in
    $B_{2R}$ with $|\nabla\eta|\leq K/R$, and let $I_q=\int\eta^2 qg^2$.
    Since $|q\nabla w_0|\leq2qg$ and $|w_0\nabla q|\leq2h$, by
    integration by parts and Young's inequality, we have
    \begin{align*}
        I_q&=\int\eta^2 w_0 h^2+
                      \int\eta\nabla\eta\cdot(q\nabla w_0-w_0\nabla q),\\
        2\int\eta|\nabla\eta|qg&\leq\tfrac12I_q+2\int q|\nabla\eta|^2,\\
        2\int\eta|\nabla\eta|h&\leq\int\eta^2h^2+\int|\nabla\eta|^2 .
    \end{align*}
    Combining the three estimates, we obtain
    \begin{align}\label{eqn:6-12}
        \int_{B_R}qg^2\leq I_q\leq K R^5.
    \end{align}
    Since $q\leq16qg^2$ on $\{g\geq1/4\}$, it remains to estimate the
    volume of $\{g\leq1/4\}\cap C\cap B_R$.

    \proofpart{An estimate for the volumes of two level sets}
    Let's define $F_0=\min(1,(2-4g)_+)$ in $C$ and $F_0=0$ outside $C$.
    Since $g=1$ on $\partial C$, $F_0$ is locally Lipschitz in $\R^7$.
    For $E=\{0<F_0<1\}$, we have
    \begin{align*}
        x\in E\quad\Longrightarrow\quad
        \tfrac14<g<\tfrac12,\qquad qg^2\geq\tfrac34\cdot\tfrac1{16}.
    \end{align*}
    By \eqref{eqn:6-12} and $|\nabla g|\leq h$, we have
    \begin{align*}
        |E\cap B_R|\leq K R^5,\qquad
        \int_{B_R}|\nabla F_0|
         \leq4|E\cap B_R|^{1/2}\left(\int_{B_R\cap C}h^2\right)^{1/2}
         \leq K R^5.
    \end{align*}
    In the following argument we consider the whole ball $B_R$.
    Let $a_R$ denote the average of $F_0$ on $B_R$.
    By the Sobolev--Poincar\'e inequality in $\R^7$
    \cite[Chapters~4--5]{EG}, we have
    \begin{align*}
        \|F_0-a_R\|_{L^{7/6}(B_R)}
                           \leq K\int_{B_R}|\nabla F_0|\leq K'R^5.
    \end{align*}
    Since $F_0$ vanishes outside $C$, we have
    $\int_{B_R}|\nabla F_0|=\int_{B_R\cap C}|\nabla F_0|$.
    The constant in the inequality is independent of $R$, since both
    sides scale as $R^6$. If $a_R\leq1/2$, then $|F_0-a_R|\geq1/2$
    on $\{F_0=1\}$. If $a_R>1/2$, then $|F_0-a_R|\geq1/2$ on
    $\{F_0=0\}$. In either case, we obtain
    \begin{align*}
        \min_{i=0,1}|\{F_0=i\}\cap B_R|\leq (2K' R^5)^{7/6}=K''R^{35/6}.
    \end{align*}
    Since $35/6<7$, we can choose a universal constant $R_0\geq1$ such
    that $K R^5+K''R^{35/6}\leq |B_R|/4$ for $R\geq R_0$.
    By the estimate for $|E\cap B_R|$, at least one of the sets
    $\{F_0=0\}$ and $\{F_0=1\}$ occupies at least $3|B_R|/4$.

    \proofpart{A lower bound for the volume of the zero set}
    We claim that $|\{F_0=0\}\cap B_R(x)|\geq3|B_R|/4$ for any $x$ and
    $R\geq R_0$. For a fixed $x$, let $z\in\partial C$. If
    $R>\max(2,2|z-x|)$, then $B_{R/2}(z)\subset B_R(x)$. Since
    $q\geq3/4$ wherever $F_0>0$, by \eqref{eqn:6-11} and
    \eqref{eqn:6-12}, we obtain
    \begin{align*}
        c_*2^{-6}R^6
          &\leq\int_{B_R(x)\cap C}g^2\\
          &\leq \tfrac43\int_{B_R(x)\cap C}qg^2
                              +|\{F_0=0\}\cap B_R(x)|\\
          &\leq K R^5+|\{F_0=0\}\cap B_R(x)| .
    \end{align*}
    Since $6>35/6$, for all sufficiently large $R$ we must have
    $|\{F_0=0\}\cap B_R(x)|>K''R^{35/6}$. Hence our claim holds for
    these $R$. To prove it for every $R\geq R_0$, let's define
    $m(R)=|\{F_0=0\}\cap B_R(x)|$. For $s\geq R$, we have
    \begin{align*}
        0\leq m(s)-m(R)\leq |B_s|-|B_R|.
    \end{align*}
    It follows that $m(R)/|B_R|$ is continuous on $[R_0,\infty)$.
    Since its values belong to $[0,1/4]\cup[3/4,1]$ and it is at least
    $3/4$ for large $R$, it must be at least $3/4$ for every $R\geq R_0$.
    This proves our claim.

    \proofpart{The distance to each wall}
    If $B_L(x)\subset C$ for some $L>2R_0$, then by the interior
    gradient estimate for harmonic functions we have
    \begin{align*}
        \sup_{B_{R_0}(x)} g\leq \frac K{L-R_0}\sup_{B_L(x)}|u|
                           \leq\frac K{L-R_0}.
    \end{align*}
    We choose $L$ so large that $K/(L-R_0)<1/4$. Then $F_0=1$
    throughout $B_{R_0}(x)$, which contradicts the preceding claim.
    Hence the distance from any point of $\overline C$ to $\partial C$
    is at most $L$.

    We next show that a wall of the opposite label must be nearby.
    Suppose that $u(z)=\sigma$ at some $z\in\partial C$ and that no
    point of $\partial C\cap B_{2R}(z)$ has value $-\sigma$.
    Let $w=1-\sigma u$ and let $\eta$ be a cutoff equal to one on
    $B_R(z)$ and supported in $B_{2R}(z)$. Since $\Delta w=0$ in $C$
    and $w\eta^2=0$ on $\partial C$, by integration by parts we have
    \begin{align*}
        \int\eta^2 g^2&=-2\int\eta w\,\nabla w\cdot\nabla\eta\\
        &\leq\tfrac12\int\eta^2g^2+2\int w^2|\nabla\eta|^2,\\
        c_*R^6&\leq\int_{B_R(z)}g^2\leq 16\int|\nabla\eta|^2\leq K R^5 .
    \end{align*}
    If $R>K/c_*$, then the last inequality is impossible. Fixing such
    an $R$, we obtain the desired distance estimate with $D_0=L+2R$.

    \proofpart[An integral estimate for q]{An integral estimate for $q$}
    Finally, let $B$ be any ball of radius $R_0$ and let $a$ be the
    average of $F_0$ over $B$. Since $|\{F_0=0\}\cap B|\geq3|B|/4$,
    by the $L^1$ Poincar\'e inequality, we obtain
    \begin{align*}
        \tfrac34\int_B F_0=\tfrac34|B|a
          \leq\int_B |F_0-a|\leq K R_0\int_B|\nabla F_0|.
    \end{align*}
    We cover $B_R$ by the balls of radius $R_0$ centered on a lattice
    of spacing $R_0/\sqrt7$ which meet $B_R$. Since each point belongs
    to at most a fixed number of these balls, depending only on the
    dimension, for any $R\geq1$ we obtain
    \begin{align*}
        |\{g\leq1/4\}\cap C\cap B_R|
              \leq\int_{B_R}F_0\leq K R_0\int_{B_{R+2R_0}}|\nabla F_0|
              \leq K' R^5.
    \end{align*}
    Since $\int_{B_R\cap C}q\leq|\{g\leq1/4\}\cap C\cap B_R|
    +16\int_{B_R\cap C}qg^2$, by \eqref{eqn:6-12} we obtain
    \eqref{eqn:6-3}. This completes the proof.
\end{proof}

\section{Two lower bounds at points of large curvature}\label{sec:7}

In this section, for a fixed $\gamma>0$, we call $z\in\overline C$
a marked point if $h(z)\geq\gamma$. We will establish two lower
bounds near any marked point. The constants may depend on $\gamma$,
but are independent of $C$ and the direction $e$.

\begin{lemma}\label{lem:7-1}
    Let $\gamma>0$, and let $H$ and the family $W_e$ depending on $\beta$ be as in
    \textbf{Proposition~\ref{prop:5-1}}
    and \textbf{Lemma~\ref{lem:6-1}}, respectively. On $\overline C$, let's define
    \begin{align*}
        X=\{h\geq\gamma\},\qquad d\mu=\mathbf1_C H(h)h^2\,dx.
    \end{align*}
    Then there exist constants $L_*\geq4$, $c_\gamma>0$ and
    $0<2\beta\leq d_*$ such that for any $z\in X$, we have
    \begin{align}\label{eqn:7-1}
        \mu(B_{L_*}(z))\geq c_\gamma,\qquad
             \int_{B_{L_*}(z)\cap C} W_e^2\geq c_\gamma
                \quad\textnormal{for all unit }e.
    \end{align}
\end{lemma}

\begin{proof}
    \proofpart{An angular estimate at a marked point}
    We first claim that for any $z\in X$ and any unit vector $e$, we have
    \begin{align}\label{eqn:7-2}
        \int_{B_4(z)\cap C} f_e^2\geq c_\gamma'>0.
    \end{align}
    We proceed by contradiction. If the above assertion is false, then
    after a translation and a rotation we can find a sequence of solutions
    with the same marked point $0$ and the same direction $e$ such that
    $\int_{B_4\cap C}f_e^2\to0$. For simplicity we omit the index of the
    sequence. By \eqref{eqn:6-4}, we have
    $\sup_{B_2\cap\overline C}\min(f_e,d_*)\to0$. Since $d_*>0$ is fixed,
    we have $f_e\to0$ uniformly on $B_2\cap\overline C$. In particular,
    \begin{align*}
        q\leq\sqrt{30}\,f_e\to0,\qquad
        1-(p\cdot e)^2=q+|P_ep|^2\leq q+f_e^2\to0.
    \end{align*}
    Suppose that along a subsequence $B_\rho\subset C$ for some fixed
    $0<\rho\leq1$. Since $|p\cdot e|>1/2$ for all sufficiently large
    indices, $p\cdot e$ has a constant sign $\theta=\pm1$ on $B_\rho$.
    By the interior gradient estimate for the harmonic function
    $p-\theta e$, we have
    \begin{align*}
        |p-\theta e|^2=|P_ep|^2+(1-|p\cdot e|)^2\to0,\qquad
        h(0)\leq K\rho^{-1}\sup_{B_\rho}|p-\theta e|\to0.
    \end{align*}
    This contradicts $h(0)\geq\gamma$.

    \proofpart{The inverse function near a wall}
    Consequently, if $x_*$ is a nearest point of $\partial C$ to the
    origin, then $x_*\to0$. Let $\sigma=u(x_*)$ and $w=1-\sigma u$.
    We choose coordinates $(y,z)\in\R^6\times\R$ centered at $x_*$
    with the $z$-axis parallel to $e$ and oriented so that $w_z(x_*)>0$.
    We still denote by $B_2$ the ball centered at the marked point.
    By the above estimates, we have
    \begin{align*}
        |w_z|=|p\cdot e|>1/2,\qquad |D_yw|=|P_ep|\to0
                             \quad\textnormal{on } B_2\cap\overline C.
    \end{align*}
    Since $w_z>0$ on the local branch through $x_*$, by the inverse
    function theorem the map $\Pi(y,z)=(y,w(y,z))$ has a smooth local
    inverse $\Phi(y,s)=(y,F(y,s))$ up to $s=0$. Moreover, the side
    where $w>0$ lies above the graph $z=F(y,0)$.

    We are going to show that $\Phi$ is defined on
    $Q_c^+=\{|y|<c,\ 0\leq s<c\}$ for some fixed $c>0$.
    For $P\in Q_c^+$, we follow the segment $(y(t),s(t))=tP$,
    $0\leq t\leq1$. Its lift is the path $(y(t),z(t))$ starting
    at $x_*$ such that $w(y(t),z(t))=s(t)$. By differentiation,
    \begin{align*}
        \dot z=\frac{\dot s-D_yw\cdot\dot y}{w_z},\qquad
        |\dot z|\leq2(|\dot s|+|\dot y|),\qquad
        |(\dot y,\dot z)|\leq4|(\dot y,\dot s)|.
    \end{align*}
    Let $0<c<1/100$. The length of the lift up to any time of
    existence is at most $4|P|\leq4\sqrt2 c$. Since $x_*\to0$, the lift
    stays in $B_{3/2}$ for all sufficiently large indices.
    If the lift could not be continued up to the endpoint, then by the
    above length estimate it would converge to some point of $\overline C$
    with $w_z\geq1/2$. If $0<s<c$, then this point belongs to $C$ since
    the only values of $w$ on $\partial C$ are $0$ and $2$. If $s=0$,
    then we can use the one-sided inverse at the wall. In either case
    we can continue the lift, a contradiction.

    \proofpart{A smooth inverse on the half cylinder}
    Let's define $\Phi(P)$ as the endpoint of this lift. To see why
    $\Phi$ is smooth, we divide $[0,1]$ into finitely many closed
    subintervals so that each lifted subarc lies in a neighborhood of
    local inversion. Two consecutive inverses agree near the common
    endpoint, since both take the same value there and $\Pi$ is locally
    one-to-one. Since the subintervals are compact and
    $\max_{0\leq t\leq1}|tP'-tP|=|P'-P|$, we can use the same
    inverses on the same subintervals for $P'$ sufficiently close to $P$.
    They agree at the division points and hence yield the lift of $tP'$.
    By local uniqueness, $\Phi(P')$ coincides with the last local
    inverse at $P'$. This argument also applies at $s=0$, where the
    neighborhoods in the image are open relative to $\{s\geq0\}$.

    Since $x_*$ is a nearest wall point, the segment from $x_*$ to the
    marked point lies in $\overline C$. Since $|\nabla w|\leq1$, the
    length of its projection under $\Pi$ is at most $\sqrt2\,|x_*|$.
    For all sufficiently large indices, this length is less than $c/2$.
    In particular, if $X(t)$ parametrizes the segment from $x_*$ to
    the marked point, then $\Pi(X(t))\in Q_{c/2}^+$. The identity
    $\Phi(\Pi(X(t)))=X(t)$ holds at $t=0$. The times when it holds
    form a closed set by continuity and an open set by local inversion.
    Hence the marked point belongs to $\Phi(Q_{c/2}^+)$.

    \proofpart{Application of the one-phase estimate}
    Let's define
    \begin{align*}
        \delta=\sup_{\Phi(Q_c^+)}\big(|D_yw|+|w_z-1|\big).
    \end{align*}
    Since $w_z>0$ on this branch and $|p\cdot e|\to1$ uniformly, we have
    $\delta\to0$. Differentiating $w(y,F(y,s))=s$, we obtain
    \begin{align*}
        |D_y F|=\frac{|D_y w|}{w_z}\leq2\delta,\qquad
        1\leq F_s=\frac1{w_z}\leq1+2\delta.
    \end{align*}
    Let $\psi(y)=F(y,0)$. Since $\psi(0)=0$, it follows that
    \begin{align*}
        |\psi(y)|\leq2\delta |y|,\qquad
        F(y,c/2)\geq \psi(y)+c/2,\qquad
        |F(y,s)-s|\leq2\delta(|y|+s).
    \end{align*}
    Let $r=c/8$. For $|y|<r$ and $\delta<1/2$, we have
    $F(y,c/2)\geq c/2-2\delta r>r$. Since $F_s\geq1$, each point
    of $B_r(x_*)$ above the graph $z=\psi(y)$ lies in the image of
    $\Phi$ with $0<s<c/2$. Let's define
    $w_*=w$ above this graph and $w_*=0$ on and below it. Since $w$ is
    harmonic above the graph and $|\nabla w|=1$ on the graph, $w_*$ is
    a classical one-phase solution in $B_r(x_*)$ with positive set
    $\{z>\psi(y)\}\cap B_r(x_*)$. In particular, the definition of $w_*$
    does not involve any other branch.

    Let $\mathcal R$ be the orthogonal matrix whose columns are the
    coordinate vectors of the above frame. In the original coordinates
    the point corresponding to $X=(y,z)\in B_1$ is $x_*+r\mathcal R X$.
    Let's define $v(X)=r^{-1}w_*(x_*+r\mathcal R X)$.
    If $v(X)>0$, then $rv(X)=s$ and $rz=F(ry,s)$. Since $w(x_*)=0$
    and $w$ is $1$-Lipschitz, we have $s\leq r$. Hence
    \begin{align*}
        |v(X)-z|\leq2\delta(|y|+s/r)\leq4\delta.
    \end{align*}
    If $\delta=0$, then $F(y,s)=s$ and $v=z_+$. If $\delta>0$,
    then for all sufficiently large indices we can apply
    \cite[Lemma~3.7]{CFFS} with $k=2$, since the flatness condition
    is required only on $\{v>0\}$.

    The marked point has coordinates $X_0=-\mathcal R^t x_*/r$.
    Since it belongs to the branch constructed above and
    $|X_0|=|x_*|/r\to0$, we have
    $X_0\in B_{1/2}\cap\overline{\{v>0\}}$ for all large indices.
    By the chain rule and the invariance of the norm under orthogonal
    changes of coordinates, we have
    \begin{align*}
        D_X^2v(X_0)&=-\sigma r\,\mathcal R^t D^2u(0)\mathcal R,\\
        r\,h(0)&=|D_X^2v(X_0)|
            \leq\|D^2v\|_{L^\infty(B_{1/2}\cap\{v>0\})}
            \leq K\delta\longrightarrow0.
    \end{align*}
    Here the estimate holds up to the graph by continuity. Since $r>0$
    is fixed, this contradicts $h(0)\geq\gamma$, which proves
    \eqref{eqn:7-2}.

    \proofpart[The angular cutoff]{A lower bound for the integral of $W_e^2$}
    With the marked point again at the origin, let $t=f_e/B_0$.
    If $t\leq2\beta$, then $f_e\leq2\beta$. If
    $t\geq2\beta$, then $2\beta t-3\beta^2\geq\beta t/2$, which implies
    that $W_e\geq\beta f_e/2$. Combining the two cases, we obtain
    \begin{align*}
        c_\gamma'\leq\int_{B_4\cap C}f_e^2
            \leq 4\beta^2|B_4|+4\beta^{-2}\int_{B_4\cap C}W_e^2.
    \end{align*}
    Choosing $0<2\beta\leq d_*$ so small that
    $4\beta^2|B_4|\leq c_\gamma'/2$, we obtain the second inequality
    in \eqref{eqn:7-1}.

    \proofpart{A lower bound for the weighted curvature integral}
    We proceed by contradiction. If the first inequality fails for every
    fixed radius, then after translations we can find solutions $u_j$
    and components $C_j$ such that $h_j(0)\geq\gamma$ and
    $\mu_j(B_j)<1/j$. Since all the constants in \textbf{Proposition~\ref{prop:5-1}}
    are universal, we can use the same function $H$ for every $j$.
    For any fixed $R>0$, $\tau>0$ and $j>R$, we have
    \begin{align*}
        \int_{B_R\cap C_j} h_j^2
        &\leq \tau^2 |B_R|+\frac1{H(\tau)}
                       \int_{\{h_j\geq\tau\}\cap B_R}\dd\mu_j\\
        &\leq \tau^2 |B_R|+\frac1{j H(\tau)} .
    \end{align*}
    Letting $j\to\infty$ and then $\tau\downarrow0$, we obtain
    $\lim_{j\to\infty}\int_{B_R\cap C_j}h_j^2=0$.

    Let's define $Q_j=\mathbf1_{C_j}q_j$. Since $q_j=0$ on $\partial C_j$,
    we have $\nabla Q_j=-2\mathbf1_{C_j}M_jp_j$ in the weak sense.
    Let $a_{j,R}$ be the average of $Q_j$ over $B_R$.
    By the Poincar\'e inequality, we have
    \begin{align*}
        \int_{B_R}|Q_j-a_{j,R}|^2
              \leq K R^2\int_{B_R}|\nabla Q_j|^2
              \leq 4K R^2\int_{B_R\cap C_j}h_j^2\longrightarrow0.
    \end{align*}
    Since $0\leq a_{j,R}\leq1$, by a diagonal argument we can choose a
    subsequence along which $a_{j,R}$ converges for every positive integer
    $R$. By the above inequality, the limits agree on nested balls.
    Denoting the common limit by $a$, by \eqref{eqn:6-3} we have
    \begin{align*}
        0\leq a|B_R|=\lim_j\int_{B_R}Q_j\leq K R^5.
    \end{align*}
    Dividing by $|B_R|$ and letting $R\to\infty$, we obtain $a=0$.
    Consequently, $Q_j\to0$ in $L^2_{\rm loc}$.

    \proofpart{The limit in the active set}
    By the global Lipschitz estimate in \textbf{Lemma~\ref{lem:2-1}}, after passing
    to a subsequence, we can assume that $u_j\to u_\infty$ locally
    uniformly. Since each connected component $D$ of $\{|u_\infty|<1\}$
    contains a rational point $x_D$, there are at most countably many such
    components. By a diagonal argument, we can further assume that
    \begin{align*}
        \mathbf1_{C_j}(x_D)\longrightarrow\epsilon_D\in\{0,1\}
            \qquad\textnormal{for every }D.
    \end{align*}
    For any compact subset $K_0\subset D$, we cover $K_0$ by finitely many
    closed balls inside $D$, and join their centers by paths in $D$
    to $x_D$. Their union with the paths is a compact connected set
    $K_1\subset D$. Hence, for large $j$,
    \begin{align*}
        \sup_{K_1}|u_j|\leq\sup_{K_1}|u_\infty|+
                            \sup_{K_1}|u_j-u_\infty|<1.
    \end{align*}
    Since $K_1$ is connected and contains $x_D$, it follows that
    $\mathbf1_{C_j}=\epsilon_D$ on $K_1$ for all sufficiently large $j$.

    If $\epsilon_D=1$, then by interior estimates for harmonic functions
    we have smooth convergence on compact subsets of $D$. Since
    $\int_{B_R\cap C_j}h_j^2\to0$ and $\int_{B_R}Q_j^2\to0$ for every
    $R>0$, we have $D^2u_\infty=0$ and $1-|\nabla u_\infty|^2=0$ in $D$.
    Hence there exist $a_D$ and $b_D$ such that
    \begin{align*}
        u_\infty(x)=a_D\cdot x+b_D,\qquad |a_D|=1,\qquad
        D\subset S_D=\{|a_D\cdot x+b_D|<1\}.
    \end{align*}
    By continuity, $|a_D\cdot x+b_D|=1$ on $\partial D$. Hence $D$ is
    both open and relatively closed in the connected slab $S_D$, which
    implies that $D=S_D$. If two of these slabs were nonparallel, then the
    two independent linear equations for their middle planes would have
    a common solution. Since distinct components are disjoint, all the
    slabs with $\epsilon_D=1$ are parallel.

    \proofpart{The limit on the pure phases}
    It remains to estimate the integral of $g_j^2$ where $|u_\infty|=1$.
    Let $\chi$ be a nonnegative cutoff equal to one on $B_{R+1}$ and
    supported in $B_{R+2}$. Since $u_jp_j\cdot\nu=\sigma^2=1$ on
    $\partial C_j$, by the divergence theorem we have
    \begin{align*}
        \HH^6(\partial C_j\cap B_{R+1})
        \leq\int_{\partial C_j}\chi
        =\int_{C_j}\chi g_j^2+\int_{C_j}u_jp_j\cdot\nabla\chi
        \leq K_R.
    \end{align*}
    For $0<\tau<1$, the function $\zeta_\tau$ is defined by
    \begin{align*}
        \zeta_\tau(s)=(s-1+\tau)_+-(-s-1+\tau)_+.
    \end{align*}
    Then $|\zeta_\tau|\leq\tau$ on $[-1,1]$ and
    $\sigma\zeta_\tau(\sigma)=\tau$ at either endpoint. We claim
    \begin{align}\label{eqn:7-3}
        \int_{B_R\cap C_j\cap\{|u_j|>1-\tau\}}g_j^2\leq K_R\tau.
    \end{align}
    In fact, let $0\leq\eta\leq1$ be a cutoff supported in $B_{R+1}$
    and equal to one on $B_R$. By integration by parts, we obtain
    \begin{align*}
        \int_{C_j}\eta\zeta_\tau'(u_j)g_j^2
          =\int_{\partial C_j}\eta\sigma\zeta_\tau(\sigma)
              -\int_{C_j}\zeta_\tau(u_j)p_j\cdot\nabla\eta
          \leq K_R\tau.
    \end{align*}
    Since $\zeta_\tau'=1$ on the two end intervals and $\zeta_\tau'=0$
    between them, the claim follows.

    Let $e$ be a common unit normal of the slabs with $\epsilon_D=1$.
    If there are no such slabs, we choose any unit vector $e$.
    For $x\in D$, if $\epsilon_D=1$, then $|P_ep_j(x)|\to0$ by smooth
    convergence. If $\epsilon_D=0$, then $\mathbf1_{C_j}(x)=0$ for all
    sufficiently large $j$. Let $O=\{|u_\infty|<1\}$. Since
    $\mathbf1_{C_j}|P_ep_j|^2\leq1$, by the dominated convergence theorem
    on $O\cap B_4$, we obtain
    \begin{align*}
        \lim_j\int_{O\cap B_4\cap C_j}|P_ep_j|^2=0.
    \end{align*}
    For fixed $\tau>0$, local uniform convergence implies that
    $B_4\setminus O$ lies inside $\{|u_j|>1-\tau\}$ for large $j$.
    By \eqref{eqn:7-3}, we then have
    \begin{align*}
        \limsup_j\int_{B_4\cap C_j} f_e^2
        \leq K_4\tau+\tfrac1{30}\lim_j\int_{B_4}Q_j^2=K_4\tau.
    \end{align*}
    Letting $\tau\downarrow0$, we obtain a contradiction to
    \eqref{eqn:7-2}. This proves the first inequality in \eqref{eqn:7-1}.
    Choosing $L_*\geq4$ and the smaller of the two positive lower bounds
    as $c_\gamma$, we complete the proof.
\end{proof}

\section{The choice of a common sequence of centers and radii}\label{sec:8}

Since the integrals of $W_e^2$ may grow at different rates for
different directions $e$, we will normalize each integral separately.
In this section we show how to choose the same centers and radii for
all these integrals by considering their product with suitable powers.

\begin{proposition}\label{prop:8-1}
    Suppose that $X\ne\varnothing$. Let the constants be as in
    \textbf{Lemma~\ref{lem:7-1}} and let $e_1,\ldots,e_N$ be a finite
    $\beta/10$-net of the unit sphere. Let's define
    \begin{align*}
        \mu_0=\mu,\qquad d\mu_i=\mathbf1_C W_{e_i}^2\,dx\quad(1\leq i\leq N).
    \end{align*}
    Then there exist sequences $z_j\in X$, $R_j\to\infty$ and a closed
    set $S$ containing the origin such that, for $S_j=(X-z_j)/R_j$,
    $\dist(\cdot,S_j)\to\dist(\cdot,S)$ locally uniformly.
    For any $A>0$, let $N_A(r)$ denote the least number of open
    balls of radius $r$ centered in $S\cap B_A$ needed to cover
    $S\cap B_A$. Then we have
    \begin{align}\label{eqn:8-1}
        N_A(r)\leq K_A r^{-1.95}\qquad(0<r\leq1).
    \end{align}
    Let $Y=(x-z_j)/R_j$. For each $1\leq i\leq N$, there exist constants
    $c_{ij}>0$ and a locally finite measure $\lambda_i$ such that
    \begin{align*}
        c_{ij}^{-1}Y_\#(a\mu_i)\rightharpoonup\lambda_i,\qquad
        \lambda_i\ne0,\qquad \lambda_i(S)=0.
    \end{align*}
    Here $Y_\#$ denotes the pushforward under the map $x\mapsto Y$,
    and the convergence is understood against continuous functions with
    compact support.
\end{proposition}

\begin{proof}
    \proofpart{The choice of the centers and radii}
    Since $h$ is continuous on $\overline C$, the set $X$ is closed
    in $\R^7$. In this proof the constants may depend on $\gamma$ and
    the fixed net, but are independent of $j$.
    Let $b_*=1/(1000N)$, $P=1.95$ and let $D_*>\max(8,4/b_*)$ be an
    integer. For $R>0$, let's define
    \begin{align*}
        \mathcal K_R(x)&=\min(1,(R/|x|)^{D_*}),\\
        M_i(z,R)&=\int\mathcal K_R(x-z)\,d\mu_i(x),\\
        \Phi(z,R)&=M_0(z,R)\prod_{i=1}^N M_i(z,R)^{b_*}.
    \end{align*}
    Here we use the convention $\mathcal K_R(0)=1$. Let $p_0=1.94$ and $p_i=7$ for
    $1\leq i\leq N$. By \textbf{Proposition~\ref{prop:5-1}}, we have
    $\mu_0(B_t(z))\leq K t^{p_0}$. Since $W_{e_i}$ is bounded, we also have
    $\mu_i(B_t(z))\leq K t^{p_i}$ for $i\geq1$. If
    $2^lR\leq|x-z|<2^{l+1}R$, then $\mathcal K_R(x-z)\leq 2^{-lD_*}$.
    Consequently, for $z\in X$ and $R\geq L_*$, by \eqref{eqn:7-1} and
    summation over these annuli, we obtain
    \begin{align*}
        c_\gamma&\leq\mu_i(B_R(z))\leq M_i(z,R)\\
        &\leq K R^{p_i}\left(1+2^{p_i}\sum_{l\geq0}2^{-l(D_*-p_i)}\right)
           \leq K'R^{p_i}.
    \end{align*}
    Since $1.94+7Nb_*<P$, we have
    \begin{align*}
        0<c\leq \Phi(z,R)\leq K R^{1.94+7Nb_*}=K R^{1.947}.
    \end{align*}
    For each integer $l\geq0$, the number $a_l$ is defined by
    \begin{align*}
        a_l=\inf_{z\in X}\frac{\Phi(z,2^lL_*)}{(2^lL_*)^P}.
    \end{align*}
    By the above inequalities, $a_l>0$ and
    $a_l\leq K(2^lL_*)^{-0.003}\to0$. Hence we can choose a strictly
    increasing sequence of positive integers $l_j$ such that $a_{l_j}<a_l$
    for $0\leq l<l_j$. Let $R_j=2^{l_j}L_*$. By the definition of
    $a_{l_j}$, there exists some $z_j\in X$ such that
    $\Phi(z_j,R_j)/R_j^P\leq2a_{l_j}$. For any $y\in X$ and
    $s=2^{-k}$ with $0\leq k\leq l_j$, we have
    \begin{align*}
        \frac{\Phi(y,sR_j)}{(sR_j)^P}\geq a_{l_j-k}\geq a_{l_j}
                               \geq\frac{\Phi(z_j,R_j)}{2R_j^P}.
    \end{align*}
    In particular, we obtain
    \begin{align}\label{eqn:8-2}
        \Phi(y,sR_j)\geq\tfrac12 s^P \Phi(z_j,R_j).
    \end{align}

    \proofpart{An estimate for the number of separated points}
    For simplicity, let $R=R_j$ and $z=z_j$. If $|y-z|\leq AR$, then
    by the triangle inequality and $0<s\leq1$, we have
    \begin{align*}
        \max\left(1,\frac{|x-z|}R\right)
        \leq(1+A)\max\left(1,\frac{|x-y|}{sR}\right).
    \end{align*}
    Raising both sides to the power $-D_*$, we obtain
    $\mathcal K_{sR}(x-y)\leq(1+A)^{D_*}\mathcal K_R(x-z)$, which implies
    that $M_i(y,sR)\leq(1+A)^{D_*}M_i(z,R)$. Dividing \eqref{eqn:8-2}
    by $\prod_{i=1}^N M_i(y,sR)^{b_*}$, for any $y\in X\cap B_{AR}(z)$
    and $c_A=\tfrac12(1+A)^{-D_*Nb_*}$ we obtain
    \begin{align}\label{eqn:8-3}
        M_0(y,sR)\geq c_A s^P M_0(z,R).
    \end{align}
    For the dyadic values of $s$ in \eqref{eqn:8-2}, let $Y_0$ be a
    subset of $X\cap B_{AR}(z)$ with mutual distances at least $sR$.
    Since the balls $B_{sR/2}(y)$, $y\in Y_0$, are pairwise disjoint,
    by comparing volumes we have
    \begin{align*}
        \#(Y_0\cap B_{t sR}(x))\leq(2t+1)^7,\qquad
                    \#Y_0\leq(2A+1)^7s^{-7}.
    \end{align*}
    If $|x-z|\leq2(A+1)R$, then summing first over $|x-y|<sR$ and
    then over $2^lsR\leq |x-y|<2^{l+1}sR$, we obtain
    \begin{align*}
        \sum_{y\in Y_0}\mathcal K_{sR}(x-y)
            \leq3^7+\sum_{l\geq0}(2^{l+2}+1)^7 2^{-lD_*}
            \leq K_A\mathcal K_R(x-z).
    \end{align*}
    Here we have used $\mathcal K_R(x-z)\geq(2(A+1))^{-D_*}$.
    On the other hand, if $|x-z|>2(A+1)R$, then $|x-y|>|x-z|/2$ and
    \begin{align*}
        \sum_{y\in Y_0}\mathcal K_{sR}(x-y)
              \leq (2A+1)^7s^{-7}(2s)^{D_*}\mathcal K_R(x-z)
              \leq K_A\mathcal K_R(x-z).
    \end{align*}
    In either case, integrating with respect to $\mu_0$ and using
    \eqref{eqn:8-3}, we obtain
    \begin{align*}
        (\#Y_0)c_A s^P M_0(z,R)\leq\sum_{y\in Y_0}M_0(y,sR)
               \leq K_A M_0(z,R),\qquad
                    \#Y_0\leq K_A' s^{-P}.
    \end{align*}

    \proofpart{Convergence of the closed sets}
    Let $d_j(Y)=\dist(Y,S_j)$. Since $0\in S_j$, we have $d_j(0)=0$
    and $0\leq d_j(Y)\leq |Y|$. Since the functions $d_j$ are
    $1$-Lipschitz, by the Arzelà--Ascoli theorem and a diagonal argument,
    we can assume that $d_j\to d_\infty$ locally uniformly. Let's define
    $S=\{d_\infty=0\}$. Clearly, $0\in S$.

    We claim that $d_\infty(Y)=\dist(Y,S)$. In fact, for any fixed $Y$,
    let $Y_j\in S_j$ be a nearest point to $Y$. Since $|Y-Y_j|\leq |Y|$,
    a subsequence converges to some $Z$. By local uniform convergence,
    $d_\infty(Z)=0$ and $|Y-Z|=d_\infty(Y)$. On the other hand,
    since $d_\infty$ is $1$-Lipschitz, for any $Z'\in S$ we have
    $d_\infty(Y)\leq d_\infty(Z')+|Y-Z'|=|Y-Z'|$. This proves our claim.

    Let $0<r\leq1$. A maximal subset of $S\cap B_A$ with mutual
    distances at least $r$ is
    finite, and the balls of radius $r$ centered at its points cover
    $S\cap B_A$. By local uniform convergence, for all sufficiently
    large $j$ we can choose a point of $S_j$ within $r/8$ of each center.
    The distance between any two of these points is at least $3r/4$.
    Choosing a dyadic number $r/4\leq s\leq r/2$ and $j$ so large that
    $sR_j\geq L_*$, we obtain in the original coordinates an
    $sR_j$-separated subset of $X\cap B_{(A+1)R_j}(z_j)$. By the
    preceding estimate for the number of separated points, we obtain
    \eqref{eqn:8-1}.

    \proofpart{A nonzero limit for each direction}
    Taking $y=z$ and $s=1/2$ in \eqref{eqn:8-2} and observing that
    $M_i(z,R/2)/\allowbreak M_i(z,R)\leq1$ for every $i$, we have
    \begin{align*}
        M_i(z,R/2)\geq 2^{-(P+1)/b_*}M_i(z,R)\quad(i\geq1).
    \end{align*}
    In fact, $\Phi(z,R/2)/\Phi(z,R)$ is at most any one of the factors
    $(M_i(z,R/2)/M_i(z,R))^{b_*}$ with $i\geq1$.
    Let $\delta_0=2^{-(P+1)/b_*}$. Since
    $\mathcal K_{R/2}=2^{-D_*}\mathcal K_R$ outside $B_R$ and
    $\mathcal K_{R/2}\leq1$ in $B_R$, we obtain
    \begin{align*}
        \delta_0 M_i(z,R)\leq M_i(z,R/2)
              \leq\mu_i(\overline B_R(z))+2^{-D_*}M_i(z,R).
    \end{align*}
    Since $D_*>4/b_*$, we have $2^{-D_*}<\delta_0$.
    Let's define $c_{ij}=M_i(z,R)$ and $\lambda_{ij}=Y_\#(a\mu_i)/c_{ij}$,
    that is,
    \begin{align*}
        \int\chi\dd\lambda_{ij}=\frac1{M_i(z,R)}
                 \int_C\chi\left(\frac{x-z}R\right)a(x)W_{e_i}(x)^2\dd x.
    \end{align*}
    Since $1\leq a\leq2$, we have
    \begin{align*}
        \lambda_{ij}(\overline B_1)\geq\delta_0-2^{-D_*}>0,\qquad
        \lambda_{ij}(\overline B_A)\leq 2\max(1,A^{D_*}).
    \end{align*}
    For the second inequality we have used
    $\mathcal K_R(x-z)\geq1/\max(1,A^{D_*})$ on $\overline B_{AR}(z)$.
    By weak compactness on successive balls, we can choose a common
    subsequence along which $\lambda_{ij}$ converges weakly to a locally
    finite measure $\lambda_i$ for each $i$. Equivalently, we can first
    take limits on a countable dense family of continuous functions with
    compact support and then apply the Riesz representation theorem.
    Choosing a nonnegative cutoff equal to one on $\overline B_1$, by
    the first inequality we obtain $\lambda_i\ne0$.

    \proofpart{A uniform estimate on small balls}
    It remains to show that $\lambda_i(S)=0$. For simplicity, let
    $M=M_i(z,R)$, $\mathcal C_j=(C-z)/R$ and $W(Y)=W_{e_i}(z+RY)$.
    We use the same convention for $a$ and $\mathcal T$. Let's define
    $\omega=Y_\#(\mathbf1_C\,dx)/M$. By changing variables, we have
    \begin{align*}
        d\omega=\frac{R^7}{M}\mathbf1_{\mathcal C_j}\dd Y,\qquad
        d\lambda_{ij}=aW^2\dd\omega,\qquad
        \nabla_YW=R\nabla_x W_{e_i}(z+RY).
    \end{align*}
    Applying \eqref{eqn:6-5} to $\eta(x)=\chi((x-z)/R)$ and
    multiplying by $R^2/M$, we obtain
    \begin{align*}
        \int\chi^2|\nabla_Y W|^2\dd\omega
        \leq K_\beta\int W^2|\nabla_Y\chi|^2\dd\omega.
    \end{align*}
    By choosing $\chi=1$ on $B_{A+2}$ with support in $B_{A+3}$ and
    $|\nabla_Y\chi|\leq2$, we have
    \begin{align*}
        \int_{B_{A+2}}|\nabla_YW|^2\dd\omega
          \leq K_\beta\int_{B_{A+3}}W^2\dd\omega
          \leq K_\beta\lambda_{ij}(B_{A+3})\leq K_A.
    \end{align*}
    For any fixed $|y|\leq A$, let's define $m(r)=\lambda_{ij}(B_r(y))$.
    Since $\lambda_{ij}$ has a density, $m$ is locally absolutely
    continuous. We consider the vector field
    \begin{align*}
        Z=(Y-y)W^2\chi(|Y-y|),\qquad
        \chi(t)=\min(1,(r+\epsilon-t)_+/\epsilon)
    \end{align*}
    on the rescaled component. Since $\Div_Y\mathcal T=R\Div_x\mathcal T=0$
    and $\mathcal T\nu=0$ on the walls, by integration by parts we have
    $\int\mathcal T:DZ\dd\omega=0$. Letting $n(Y)=(Y-y)/|Y-y|$ for
    $Y\ne y$, we obtain
    \begin{align*}
        0={}&\int\chi W^2\tr\mathcal T\dd\omega
              +2\int\chi W\mathcal T(Y-y)\cdot\nabla_YW\dd\omega\\
           &+\int\chi' |Y-y|W^2(\mathcal T n\cdot n)\dd\omega .
    \end{align*}
    Let's define $J(t)=\int_{B_t(y)}(\mathcal T n\cdot n)W^2\dd\omega$.
    By \eqref{eqn:2-4}, $0\leq\mathcal T\leq aI$. Hence $J$ is locally
    absolutely continuous and $0\leq J'(t)\leq m'(t)$ almost everywhere.
    By radial integration, at every Lebesgue point $r$ of $tJ'(t)$,
    the last term satisfies
    \begin{align*}
        \int\chi' |Y-y|W^2(\mathcal T n\cdot n)\dd\omega
           =-\frac1\epsilon\int_r^{r+\epsilon} tJ'(t)\dd t
                \longrightarrow -rJ'(r).
    \end{align*}
    Since $\tr\mathcal T=6a+q$ and $|\mathcal T(Y-y)|\leq a|Y-y|$,
    letting $\epsilon\downarrow0$ we obtain, for almost every $0<r<1$,
    \begin{align*}
        6m(r)&\leq\int_{B_r(y)}\tr\mathcal T\,W^2\,d\omega\\
        &=rJ'(r)
           -2\int_{B_r(y)}W\,\mathcal T(Y-y)\cdot\nabla_Y W\,d\omega\\
        &\leq r m'(r)+2r\int_{B_r(y)}a|W||\nabla_Y W|\,d\omega .
    \end{align*}
    Furthermore, by the Cauchy--Schwarz inequality, we have
    \begin{align*}
        \int_{B_r(y)}a|W||\nabla_Y W|\dd\omega
        \leq\sqrt{m(r)}\left(2\int_{B_{A+2}}|\nabla_YW|^2\dd\omega\right)^{1/2}.
    \end{align*}
    Combining the above two estimates, we obtain
    \begin{align}\label{eqn:8-4}
        6m(r)\leq r m'(r)+K_A r\sqrt{m(r)}.
    \end{align}
    If $m(r)>0$, then $m(t)>0$ for $r\leq t\leq1$, since $m$ is
    nondecreasing. Dividing \eqref{eqn:8-4} by $2r\sqrt{m}$ and using
    the integrating factor $r^{-3}$, we obtain
    \begin{align*}
        (r^{-3}\sqrt{m})'\geq -K_A r^{-3},\qquad
        \sqrt{m(r)}\leq r^3\sqrt{m(1)}+\tfrac12 K_A(r-r^3).
    \end{align*}
    In fact, by direct computation,
    \begin{align*}
        \frac{d}{dr}\big(r^{-3}\sqrt{m(r)}\big)
              =\frac{r m'(r)-6m(r)}{2r^4\sqrt{m(r)}}.
    \end{align*}
    Integrating from $r$ to $1$ and using
    $\int_r^1t^{-3}\dd t=(r^{-2}-1)/2$, we obtain the second inequality.
    Since $m(1)\leq K_A$, it follows that $m(r)\leq K_A r^2$. Clearly,
    this also holds if $m(r)=0$. For any continuous function
    $0\leq\chi\leq1$ with compact support in $B_r(y)$, we have
    \begin{align*}
        \int\chi\dd\lambda_i=\lim_j\int\chi\dd\lambda_{ij}\leq K_A r^2.
    \end{align*}
    Taking the supremum over all such $\chi$, we obtain
    $\lambda_i(B_r(y))\leq K_A r^2$. By \eqref{eqn:8-1}, we have
    \begin{align*}
        \lambda_i(S\cap B_A)\leq K_A r^{-1.95}r^2
                               =K_A r^{0.05}\longrightarrow0.
    \end{align*}
    Since $A>0$ is arbitrary, we obtain $\lambda_i(S)=0$.
    This completes the proof.
\end{proof}

\section{The two walls near a point of small curvature}\label{sec:9}

In this section we study the level sets of $u$ near a point where
the curvature is small on a large ball. We call $C\cap\{u=0\}$ the
central level. We will show that the two walls can be written as graphs
over the same disk in the tangent plane to the central level. We
consider one branch at a time, since other branches may enter the
same cylinder. The radius of the disk will be independent of the
size of the original coordinate neighborhoods of the walls.

\begin{lemma}\label{lem:9-1}
    Let $x\in\overline C$. Suppose that $h\leq K/L$ in $C\cap B_L(x)$.
    If $L$ is sufficiently large, depending only on $K$, then we have
    \begin{align*}
        g\geq1-K'/L\quad \textnormal{in }\overline C\cap B_{3L/4}(x).
    \end{align*}
    Moreover, the maximal integral curve of $p/g^2$ through any point
    of $\overline C\cap B_{L/2}(x)$ joins the two walls and has length
    at most four. At a wall we follow the curve into $C$.

    Let $U$ be the function obtained by dividing both lengths and function
    values by $L$, and let $\varepsilon=L^{-1}$. For any point of the
    central level in $B_{L/4}(x)$, we choose this point as the origin and
    $p/g$ at this point as the vertical direction. Then on one branch the
    equation $U(y,z)=s$ defines a function $z=F(y,s)$ for $|y|<c(K)$,
    $|s|\leq\varepsilon$, as in \textbf{Figure~\ref{fig:9-1}}. For $|y|\leq 3c(K)/4$,
    the derivatives of $F$ and the corresponding derivatives of $U$ of
    any fixed order are bounded by constants depending only on $K$ and
    the order.

    In these rescaled coordinates, for $|y|\leq 3c(K)/4$, the mean
    curvature of the central graph is $O(\varepsilon^2)$. If
    $N=\nabla U/|\nabla U|$, then throughout this smaller chart
    $|D^2U\,N|=O(\varepsilon)$. Along each phase curve starting on
    the central graph with $|y|\leq c(K)/2$, the change in $D^2U$
    is $O(\varepsilon)$.
\end{lemma}

\begin{proof}
    \proofpart{Integral curves joining the two walls}
    Let $D_0$ be the distance bound in \textbf{Lemma~\ref{lem:6-1}}. For any
    $P\in\overline C\cap B_{3L/4}(x)$, let $Q$ be a nearest point of
    $\partial C$ to $P$. If $L>4D_0$, then the segment joining $P$ and
    $Q$ is contained in $\overline C\cap B_L(x)$. Since $g(Q)=1$, we have
    \begin{align*}
        |p(P)-p(Q)|\leq(K/L)|P-Q|\leq KD_0/L,\qquad
        g(P)\geq1-KD_0/L.
    \end{align*}
    In particular, $g(P)>3/4$ for all sufficiently large $L$.
    For $P\in C\cap B_{L/2}(x)$, we consider the initial value problem
    \begin{align*}
        \dot X(t)=\frac{p(X(t))}{g(X(t))^2},\qquad X(u(P))=P.
    \end{align*}
    As long as $X(t)\in C\cap B_{3L/4}(x)$, we have
    \begin{align*}
        \frac d{dt}u(X(t))=\frac{|p|^2}{g^2}=1,\quad
        u(X(t))=t,\quad \int_{t_1}^{t_2}|\dot X|\dd t\leq2|t_2-t_1|\leq4.
    \end{align*}
    Since $4<L/4$, the curve cannot leave $B_{3L/4}(x)$. If either
    endpoint of its maximal interval of existence belonged to $(-1,1)$,
    then by the length estimate the curve would have a limit there.
    Since $u(X(t))=t$, this limit would be an interior point of $C$.
    By the local existence theorem we could continue the solution, a
    contradiction. Hence the curve extends to the two walls, with
    endpoint values $-1$ and $1$.

    If $P\in\partial C\cap B_{L/2}(x)$ and $u(P)=\sigma$, then we can use
    $t=\sigma-\sigma\tau$, $\tau\geq0$. Since the initial velocity with
    respect to $\tau$ is $-\sigma p/g^2=-\nu$, the curve enters $C$.
    Here we may extend the smooth vector field locally across the
    wall before solving the initial value problem. The same length
    estimate holds until the curve reaches $u=-\sigma$.
    By uniqueness of solutions of the initial value problem, the curves
    through distinct points of the central level do not meet.

    \proofpart{The inverse function after rescaling}
    Let $Y=(X-x)/L$, $\varepsilon=1/L$ and $U(Y)=u(x+LY)/L$.
    By direct computation, we have
    \begin{align*}
        |U|\leq\varepsilon,\quad \nabla_YU=p,\quad
        D_Y^2U=LM,\quad |D_Y^2U|\leq K,\quad |\nabla_YU|=1
                                        \quad\textnormal{on the two faces}.
    \end{align*}
    After rescaling, we translate the origin to the chosen point of the
    central level in $B_{L/4}(x)$ and take $p/g$ there as the vertical
    direction. In these coordinates the projection and its local
    inverse at the origin are defined by
    \begin{align*}
        \Pi(y,z)=(y,U(y,z)),\qquad \Phi(y,s)=(y,F(y,s)).
    \end{align*}
    Since $\det D\Pi=U_z$ and $U_z(0)=g(0)>0$, the inverse
    function theorem applies at the origin. As in
    \textbf{Lemma~\ref{lem:7-1}}, we will extend this inverse to
    \begin{align*}
        Q_\varepsilon=\{|y|<c,\ -\varepsilon\leq s\leq\varepsilon\}.
    \end{align*}
    We first choose $c>0$ so small that $6c(1+K)<1/8$, and then let
    $\varepsilon<c/16$. For $P\in Q_\varepsilon$, we lift
    $(y(t),s(t))=tP$, $0\leq t\leq1$, starting at the chosen central
    point. As long as $U_z\geq1/2$, the lift satisfies
    \begin{align*}
        \dot z=\frac{\dot s-D_y U\cdot\dot y}{U_z},\qquad
        |(\dot y,\dot z)|^2\leq|\dot y|^2+8(|\dot y|^2+|\dot s|^2).
    \end{align*}
    The length of the lift is at most $3|P|\leq3\sqrt2 c<6c$.
    Since the initial point lies in $B_{L/4}(x)$ before rescaling,
    the lift stays in the rescaled image of $B_{3L/8}(x)$. Hence
    \begin{align*}
        |U_z-U_z(0)|\leq 6cK<1/8,\qquad U_z(0)>3/4.
    \end{align*}
    Consequently, there cannot be a first point at which $U_z=1/2$.
    At a limiting endpoint, if $|s|<\varepsilon$, then we have an interior
    inverse. If $s=\sigma\varepsilon$ with $\sigma=\pm1$, then
    $\nu_z=\sigma U_z$. Hence the interior corresponds locally to
    $\sigma s<\varepsilon$, and we have a one-sided inverse up to the
    face. Consequently the lift exists up to $t=1$. By the subdivision
    argument in part (c) of \textbf{Lemma~\ref{lem:7-1}}, its endpoint
    depends smoothly on $P$ throughout $Q_\varepsilon$. In particular,
    the graphs for $s=-\varepsilon,0,\varepsilon$ belong to the same
    branch.

    \proofpart{The equation satisfied by the inverse function}
    Differentiating $U\circ\Phi=s$ once and twice, we obtain
    \begin{align*}
        F_s&=1/U_z\in[1,2],\qquad D_yF=-D_yU/U_z,\\
        0&=D^2U(\Phi)[\Phi_i,\Phi_j]+U_z(\Phi)F_{ij}.
    \end{align*}
    Since $|D^2 U|\leq K$ and $U_z>1/2$, we have
    $|DF|+|D^2F|\leq K'$.
    We claim that
    \begin{equation}\label{eqn:9-1}
        \begin{aligned}
         \Div D\mathscr L(DF)&=0,\qquad
                  \mathscr L(\xi,d)=(1+|\xi|^2)/d+d,\\
         \mathscr L_d(DF)&=0\quad\textnormal{on }s=\pm\varepsilon .
        \end{aligned}
    \end{equation}
    In fact, the derivatives at fixed height $z$ and in the vertical
    direction are given by
    \begin{align*}
        \partial_{y_i}\big|_z=\partial_{y_i}\big|_s
                     -\frac{F_i}{F_s}\partial_s,\qquad
        \partial_z=\frac1{F_s}\partial_s.
    \end{align*}
    In particular, for each $i$ without summation, we obtain
    \begin{align*}
        U_{ii}=-\frac{F_{ii}}{F_s}
                +\frac{2F_i F_{is}}{F_s^2}-\frac{F_i^2 F_{ss}}{F_s^3},
        \qquad U_{zz}=-\frac{F_{ss}}{F_s^3}.
    \end{align*}
    Since $D\mathscr L(DF)=(2D_yF/F_s,1-(1+|D_yF|^2)/F_s^2)$, we have
    \begin{align*}
        \Div D\mathscr L(DF)
        =\frac{2\Delta_yF}{F_s}
           -\frac{4D_y F\cdot D_yF_s}{F_s^2}
           +\frac{2(1+|D_yF|^2)F_{ss}}{F_s^3}
        =-2\Delta U=0.
    \end{align*}
    On the other hand, since $|\nabla U|=1$ on both faces, we have
    $\mathscr L_d(DF)=1-|\nabla U|^2=0$ there.
    Since $1\leq F_s\leq2$ and $|D_yF|\leq K'$, the matrix
    $\mathcal A=D^2\mathscr L(DF)$ is uniformly elliptic. In fact, we have
    \begin{align*}
        D^2\mathscr L(\xi,d)[(v,w),(v,w)]
                 =\tfrac2d|v-\xi w/d|^2+2w^2/d^3.
    \end{align*}

    \begin{figure}[tb]
    \centering
    \begin{tikzpicture}[font=\small,>=Stealth,line join=round]
    \begin{scope}[x=1.0cm,y=1cm]
      \fill[sea!7] (-2.45,-1.10) rectangle (2.45,1.10);
      \draw[ink!55,densely dotted] (-2.45,-1.10)--(-2.45,1.10)
                  (2.45,-1.10)--(2.45,1.10);
      \foreach \x in {-1.8,-0.9,0,0.9,1.8}{
        \draw[ink!45,thin] (\x,-1.10)--(\x,1.10);
        \draw[ink!65,->] (\x,-0.7)--(\x,-0.24);
      }
      \draw[ink,thick] (-2.45,1.10)--(2.45,1.10)
                       (-2.45,-1.10)--(2.45,-1.10);
      \draw[sea,thick] (-2.45,0)--(2.45,0);
      \node[above,ink] at (0,1.12) {$s=\varepsilon$};
      \node[below,ink] at (0,-1.12) {$s=-\varepsilon$};
      \node[fill=sea!7,inner sep=1.8pt,text=sea] at (1.28,0) {$s=0$};
      \node at (0,-2.02) {Phase coordinates $(y,s)$};
    \end{scope}
    \draw[ink,semithick,->] (2.88,0)--(5.20,0)
      node[midway,above=3pt,black]{$(y,F(y,s))$};
    \begin{scope}[xshift=8.15cm]
      \fill[sea!7] plot[domain=-2.45:2.45,samples=70] (\x,{0.94+0.041*\x*\x+0.08*\x})
                    --plot[domain=2.45:-2.45,samples=70] (\x,{-0.94+0.027*\x*\x+0.07*\x})--cycle;
      \foreach \x in {-2.45,2.45}{
        \draw[ink!60,densely dotted] (\x,{-0.94+0.027*\x*\x+0.07*\x})--(\x,{0.94+0.041*\x*\x+0.08*\x});
      }
      \foreach \x in {-1.8,-0.9,0,0.9,1.8}{
        \draw[ink!45,thin] (\x,{-0.94+0.027*\x*\x+0.07*\x})--(\x,{0.94+0.041*\x*\x+0.08*\x});
        \draw[ink!65,->] (\x,{-0.63+0.033*\x*\x+0.075*\x})--(\x,{-0.20+0.033*\x*\x+0.075*\x});
      }
      \draw[ink,thick] plot[domain=-2.45:2.45,samples=65] (\x,{0.94+0.041*\x*\x+0.08*\x});
      \draw[ink,thick] plot[domain=-2.45:2.45,samples=65] (\x,{-0.94+0.027*\x*\x+0.07*\x});
      \draw[sea,thick] plot[domain=-2.45:2.45,samples=65] (\x,{0.034*\x*\x+0.075*\x});
      \node[above,ink] at (-0.55,1.06) {$u=1$};
      \node[below,ink] at (-0.55,-1.03) {$u=-1$};
      \node[fill=sea!7,inner sep=1.8pt,text=sea] at (1.28,0.15) {$u=0$};
      \node at (0,-2.02) {One branch in space};
    \end{scope}
    \end{tikzpicture}
    \caption{A section of one inverse chart. The arrows keep $y$ fixed
    while the phase increases. The normal flow used to transfer stability
    can have a horizontal component.}
    \label{fig:9-1}
    \end{figure}

    \proofpart{Integral estimates independent of the width of the strip}
    In order to obtain estimates independent of $\varepsilon$, we
    integrate over the whole interval $[-\varepsilon,\varepsilon]$.
    An estimate on a ball of radius $\varepsilon$ would involve powers of
    $\varepsilon^{-1}$. The constants $K_*$ below may depend on the Hessian bound,
    the order of differentiation and the radii of the horizontal disks.
    All the derivatives exist up to the two faces, since $U$ is smooth
    from the side of the component and $U_z>1/2$. For simplicity, we
    use the following convention for integrals and $L^2$ norms on the strip
    \begin{align*}
        \int_{Q_\varepsilon} H
            \quad\textnormal{means}\quad
        \frac1{2\varepsilon}\int_{-\varepsilon}^{\varepsilon}
                         \int_{|y|<c}H(y,s)\dd y\dd s.
    \end{align*}
    Let $\eta\in C_c^\infty(\{|y|<c\})$ be a cutoff in the horizontal
    variables, and let $e_s$ denote the unit vector in the $s$ direction.
    For any horizontal multi-index $\alpha$ with $|\alpha|=m\geq2$,
    let $P=D_y^\alpha F$. Differentiating both the equation and its
    boundary condition in the horizontal variables, we obtain
    \begin{align*}
        \Div(\mathcal A\nabla P+\mathcal R_\alpha)=0,\qquad
          e_s\cdot(\mathcal A\nabla P+\mathcal R_\alpha)=0
                                 \quad(s=\pm\varepsilon).
    \end{align*}
    Indeed, by the chain rule, we have
    \begin{align*}
        D_y^\alpha D\mathscr L(DF)=\mathcal A\nabla P+\mathcal R_\alpha.
    \end{align*}
    For example, if $P=F_{ij}$, then
    $\mathcal R_\alpha=D^3\mathscr L(DF)[DF_i,DF_j,\cdot]$.
    In general, each term of $\mathcal R_\alpha$ is of the form
    \begin{align*}
        c_{\alpha_1,\ldots,\alpha_\ell}
        D^{\ell+1}\mathscr L(DF)
        [D_y^{\alpha_1}DF,\ldots,D_y^{\alpha_\ell}DF,\cdot],
        \quad \ell\geq2,\quad \sum\alpha_i=\alpha,\quad b_i=|\alpha_i|\geq1.
    \end{align*}
    Since $1\leq F_s\leq2$ and $|D_yF|\leq K'$, the derivatives of
    $\mathscr L$ are bounded on the range of $DF$.
    Multiplying the equation for $P$ by $\eta^2P$ and integrating by
    parts, by the conormal boundary condition on both faces we obtain
    \begin{align*}
        \int\eta^2\mathcal A\nabla P\cdot\nabla P
          ={}&-2\int\eta P\,\mathcal A\nabla P\cdot\nabla\eta\\
             &-\int\eta^2\mathcal R_\alpha\cdot\nabla P
               -2\int\eta P\,\mathcal R_\alpha\cdot\nabla\eta .
    \end{align*}
    If $\mathcal A\geq\kappa I$, then by Young's inequality the sum of
    the first two terms is bounded above by
    $\kappa\int\eta^2|\nabla P|^2/2$ plus a constant times
    $\int(P^2|\nabla\eta|^2+\eta^2|\mathcal R_\alpha|^2)$.
    Applying $2ab\leq a^2+b^2$ to the last term, we obtain
    \begin{align*}
        \int\eta^2|\nabla P|^2
              \leq K_*\int\big(P^2|\nabla\eta|^2+\eta^2|\mathcal R_\alpha|^2\big).
    \end{align*}
    Choosing $\eta=1$ on a smaller disk and summing over $|\alpha|=m$,
    we obtain an upper bound for $\|D_y^m DF\|_2$ on this disk by a
    constant times
    \begin{align*}
        \|D_y^m F\|_2+
        \sum_{\ell\geq2,\ b_i\geq1,\ \sum b_i=m}
                \left\|\prod_{i=1}^\ell |D_y^{b_i} DF|\right\|_2.
    \end{align*}

    \proofpart{An estimate for the products of horizontal derivatives}
    If $m=2$, then the only product is bounded by $|D_yDF|^2$, which
    is uniformly bounded. Suppose now that $m>2$. Let $r=m-2$ and fix
    $s$. We choose a cutoff $\chi$ equal to one on the disk where the
    products are evaluated and supported in a larger disk. Let
    $w=\chi D_yDF$, extended by zero to $\R^6$. Let's define
    \begin{align*}
        p_j=\frac{2r}{j}\quad(1\leq j\leq r),\qquad p_0=\infty,\qquad
        E_j=\|D_y^j w\|_{L^{p_j}(\R^6)}.
    \end{align*}
    By applying the Gagliardo--Nirenberg interpolation inequality
    \cite[Lecture~II, Theorem, p.~125]{Ni} to each component of $w$,
    with endpoint norms $\|w\|_\infty$ and $\|D_y^r w\|_2$ and
    interpolation parameter $j/r$ for $0<j<r$, we obtain
    \begin{align*}
        \frac1{p_j}=\frac j6+\frac jr\left(\frac12-\frac r6\right)
                   =\frac{j}{2r},\qquad
        E_j\leq K_r E_0^{1-j/r}E_r^{j/r}.
    \end{align*}
    Since $j/r<1$, this choice is allowed even if $r-j-3$ is a
    nonnegative integer. For each factor of order $b_i$, let $j_i=b_i-1$.
    Since $1\leq b_i\leq m-1$, we have $0\leq j_i\leq r$. For $j_i=0$
    and $j_i=r$ we use the endpoint norms directly. Consequently,
    \begin{align*}
        \sum_i j_i=m-\ell\leq r,\qquad
        \sum_i\frac1{p_{j_i}}\leq\frac12,\qquad
        \prod_i E_{j_i}\leq K_m(1+E_r),
    \end{align*}
    since $E_0$ is uniformly bounded. By H\"older's inequality on the
    bounded disk, we obtain
    \begin{align*}
        \left\|\prod_i |D_y^{b_i}DF|\right\|_{L^2_y}
            \leq K_m\big(1+\|D_yDF\|_{H_y^{m-2}}\big)
    \end{align*}
    where the norm on the right hand side is taken on the larger disk.
    Squaring and averaging over $s$, we see that only the derivatives
    $D_y^jDF$ with $j\leq m-1$ occur on the right hand side.
    Furthermore, $D_y^m F$ is a component of $D_y^{m-1}DF$.
    To carry out the induction, let's define
    \begin{align*}
        \mathcal E_m(a)=\frac1{2\varepsilon}\int_{-\varepsilon}^{\varepsilon}
            \int_{|y|<a}\sum_{\ell=0}^m |D_y^\ell DF|^2\dd y\dd s.
    \end{align*}
    For any $0<a<b<c$, we choose $\eta=1$ on $|y|\leq a$ with support in
    $|y|<(a+b)/2$ and $\chi=1$ on this latter disk with support in
    $|y|<b$. Combining the preceding two estimates, we have
    \begin{align*}
        \mathcal E_m(a)\leq K_{m,a,b}(1+\mathcal E_{m-1}(b))\quad(m\geq2),\qquad
        \mathcal E_1(c)\leq K_*.
    \end{align*}
    For any fixed $m$, applying this inequality successively to $m-1$
    nested pairs of radii, we obtain a bound independent of $\varepsilon$.

    \proofpart{Uniform estimates on each level set}
    Let $a=3c/4$, $b=7c/8$ and let $H^4_y$ denote the Sobolev space
    on $\{|y|<a\}$. For $P=D_y^m F$ or $P=D_y^m F_s$, $m\geq0$, there exists
    some $s_0\in[-\varepsilon,\varepsilon]$ such that
    $\|P(s_0)\|_{H^4_y}^2$ is at most its average on this interval.
    Since $P(s)=P(s_0)+\int_{s_0}^s\partial_tP(t)\dd t$, by the
    Cauchy--Schwarz inequality we have
    \begin{align*}
        \sup_s\|P(s)\|_{H^4_y}
        \leq \left(\frac1{2\varepsilon}\int_{-\varepsilon}^{\varepsilon}\|P(s)\|_{H_y^4}^2ds\right)^{1/2}
           +2\varepsilon\left(\frac1{2\varepsilon}\int_{-\varepsilon}^{\varepsilon}\|\partial_s P(s)\|_{H_y^4}^2ds\right)^{1/2}.
    \end{align*}
    Since $F(0,0)=0$ and $DF$ is bounded, $F$ is bounded. Hence
    the first term on the right is bounded by $K_*(1+\mathcal E_{m+4}(a))^{1/2}$.
    This also bounds the second term when $P=D_y^m F$. When
    $P=D_y^m F_s$, we solve \eqref{eqn:9-1} for $F_{ss}$ and obtain
    \begin{align*}
        F_{ss}=\frac{2F_sD_yF\cdot D_y F_s-F_s^2\Delta_yF}{1+|D_yF|^2}.
    \end{align*}
    Applying $D_y^k$ to the right hand side, we obtain terms of the form
    \begin{align*}
        B(DF)\prod_{i=1}^\ell D_y^{b_i}DF,\qquad
        b_i\geq1,\quad \sum_i b_i=k+1,\quad |B(DF)|\leq K_*.
    \end{align*}
    For $\ell=1$ the derivative has order $k+1$ in $DF$. For
    $\ell\geq2$ we apply the product estimate with total order $k+1$
    on the disks of radii $a$ and $b$. Squaring, averaging over $s$
    and summing over $m\leq k\leq m+4$, we obtain
    \begin{align*}
        \frac1{2\varepsilon}\int_{-\varepsilon}^{\varepsilon}
          \|D_y^m F_{ss}(s)\|_{H_y^4}^2\dd s
             \leq K_*\big(1+\mathcal E_{m+5}(b)\big)\leq K_*'.
    \end{align*}
    Since $4>6/2$, by the Sobolev embedding $H^4_y\subset L^\infty_y$
    we obtain uniform bounds for all derivatives of $F$
    involving at most one derivative with respect to $s$. The embedding
    constant depends only on the horizontal disk.

    Differentiating the equation for $F_{ss}$ $j$ times with respect to
    $s$ and any fixed number of times with respect to $y$, we see that
    the right hand side contains at most $j+1$ derivatives with respect
    to $s$ in each factor. By induction, we obtain uniform bounds for
    all derivatives of $F$. Since $F_s\geq1$, by the formulas for the
    coordinate derivatives following \eqref{eqn:9-1}, the same estimates
    hold for $U$ in the inverse coordinates.

    \proofpart{The mean curvature of the central level}
    Let $f(y)=F(y,0)$, $\lambda=(1+|D_y f|^2)^{1/2}$ and
    $B(s)=\mathscr L_d(DF(y,s))$. By the preceding derivative estimates,
    the remainder in Taylor's formula
    \begin{align*}
        B(\pm\varepsilon)=B(0)\pm\varepsilon B'(0)
                +\int_0^\varepsilon(\varepsilon-t) B''(\pm t)\dd t
    \end{align*}
    is $O(\varepsilon^2)$ even after any fixed number of horizontal
    derivatives. Since $B(\varepsilon)=B(-\varepsilon)=0$, adding these
    two identities cancels the linear terms and we obtain
    \begin{align*}
        0=\tfrac12(B(\varepsilon)+B(-\varepsilon))
          =1-\frac{1+|D_y f|^2}{F_s(y,0)^2}+O(\varepsilon^2).
    \end{align*}
    Since $F_s\geq1$, it follows that
    \begin{align*}
        F_s(y,0)-\lambda
             =\frac{B(0) F_s(y,0)^2}{F_s(y,0)+\lambda}
             =O(\varepsilon^2).
    \end{align*}
    The same estimate holds after any fixed number of horizontal
    derivatives. Integrating \eqref{eqn:9-1} with respect to $s$ and
    using $\mathscr L_\xi=2D_yF/F_s$, we obtain
    \begin{align*}
        \Div_y\left(\frac1{2\varepsilon}\int_{-\varepsilon}^{\varepsilon}
                     \frac{D_y F}{F_s}\,ds\right)
           =-\frac{\mathscr L_d(DF)(y,\varepsilon)-\mathscr L_d(DF)(y,-\varepsilon)}{4\varepsilon}=0.
    \end{align*}
    Let $J(y,s)=D_yF/F_s$. Since the integral of $sJ_s(y,0)$ over
    $[-\varepsilon,\varepsilon]$ vanishes, by Taylor's formula we have
    \begin{align*}
        \left|\frac1{2\varepsilon}\int_{-\varepsilon}^{\varepsilon}J(y,s)\dd s
                                -J(y,0)\right|
              \leq \frac{\varepsilon^2}6\sup_s|J_{ss}(y,s)|.
    \end{align*}
    The same inequality holds for $\partial_{y_i}J$.
    Substituting $J(y,0)=D_y f/\lambda+O(\varepsilon^2)$ into the
    preceding divergence identity, we obtain
    \begin{align}\label{eqn:9-2}
        \Div_y\frac{D_y f}{\lambda}
            =\frac1{\lambda}
               \left(\delta_{ij}-\frac{f_i f_j}{\lambda^2}\right)f_{ij}
            =O(\varepsilon^2).
    \end{align}
    The left hand side is the mean curvature of the graph of $f$ with
    the upward orientation.

    \proofpart{An estimate for the normal derivative of the gradient}
    Finally, let $v(y,s)=|\nabla_Y U|(\Phi(y,s))$. Since
    $v(y,\pm\varepsilon)=1$, we have
    \begin{align*}
        |D_y v(y,s)|\leq 2\varepsilon\|D_yv_s\|_\infty,\qquad
        |v_s(y,s)|\leq 2\varepsilon\|v_{ss}\|_\infty.
    \end{align*}
    In fact, the first inequality follows by integrating from either
    face, where $D_yv=0$. For the second inequality, by Rolle's theorem
    there exists some $s_0\in(-\varepsilon,\varepsilon)$ such that
    $v_s(y,s_0)=0$. Integrating from $s_0$, we obtain the second
    inequality. Since $\Phi^{-1}(y,z)=(y,U(y,z))$ on this branch and
    $|\nabla_Y U|\leq1$, for any vector $V=(V_y,V_z)$ we have
    \begin{align*}
        |D\Phi^{-1} V|^2&=|V_y|^2+|\nabla_Y U\cdot V|^2\leq2|V|^2,\\
        \left|D_Y^2U\,\frac{\nabla_YU}{|\nabla_YU|}\right|
              &=\big|\nabla_Y|\nabla_YU|\big|\leq \sqrt2\,|Dv|
              \leq K_*\varepsilon.
    \end{align*}
    Since the integral curves in the rescaled coordinates have length
    at most $4\varepsilon$, if $|y|\leq c/2$ at the initial point and
    $4\varepsilon<c/4$, then the horizontal projection of the curve is
    contained in $|y|<3c/4$. By local uniqueness of the height at each
    $(y,s)$ and continuation along the curve, the curve lies on the
    same branch of the inverse function. Applying the derivative estimates
    on $|y|\leq3c/4$, for any two points on this curve we obtain
    \begin{align*}
        |D^2_Y U(Y_1)-D^2_Y U(Y_2)|
            \leq 4\varepsilon
                \sup_{\substack{|y|\leq3c/4\\|s|\leq\varepsilon}}
                         |D^3_YU(\Phi(y,s))|.
    \end{align*}
    Since the third derivatives are uniformly bounded, this proves the
    last assertion and completes the proof.
\end{proof}

\section{Green functions on an immersion with an omitted set}\label{sec:10}

In this section, we begin the proof of \textbf{Theorem~\ref{thm:1-2}}. We are going to prove
two estimates for the Green function $G$ on the immersed hypersurface $M$. One
concerns the volume of $\{G>t\}$, and the other concerns the integral of $G$ over
the inverse image of a ball in $\R^7$. In the latter estimate we have to take into
account all the branches of the immersion.
From now on through \textbf{Section~\ref{sec:12}}, all derivatives are intrinsic. We denote
by $dV$ the induced volume element, by $A=\II$ the second fundamental form and by
$\omega_5=|\mathbb S^5|$ the area of the unit sphere in $\R^6$. By means of the
metric $g_M$, we identify $A$ with its associated endomorphism.
We will apply the pointwise inequalities of Hong, Li and Wang
\cite[Sections~3--7]{HLW}. Here the induced metric need not be complete, and we do
not know whether $G$ tends to zero along every divergent path. In particular, for
$0<t_1<t_2<\infty$, the set $\{t_1\leq G\leq t_2\}$ need not be compact. For this
reason, we first consider the Dirichlet Green functions on relatively compact
domains. In \textbf{Section~\ref{sec:11}} we introduce spatial cutoffs, which we remove in
\textbf{Section~\ref{sec:12}}.

\subsection{Some formulas in local coordinates}
Let $\iota=X(y)$ be a local parametrization of $M$. For $1\leq i,j\leq6$, let's
define $X_i=\partial_iX$, $g_{ij}=X_i\cdot X_j$, $(g^{ij})=(g_{ij})^{-1}$ and
$J_X=\sqrt{\det(g_{ij})}$. Then we have
\begin{align*}
    dV&=J_X\dd y,\qquad
    \nabla f=g^{ij}f_i X_j,\qquad |\nabla f|^2=g^{ij}f_if_j,\\
    \Div(Y^iX_i)&=J_X^{-1}\partial_i(J_XY^i),\qquad
    \Delta f=J_X^{-1}\partial_i(J_Xg^{ij}\partial_j f).
\end{align*}
We identify tangent vectors with their images under $d\iota$.

Since $M$ is two-sided, there exists a smooth unit normal $N$ on $M$. By decomposing
$X_{ij}$ into its tangential and normal parts, we have
\begin{align*}
    X_{ij}&=\Gamma^k_{ij}X_k+A_{ij}N,\qquad A_{ij}=X_{ij}\cdot N,\\
    \Gamma^k_{ij}&=\tfrac12 g^{km}(\partial_i g_{jm}
                            +\partial_j g_{im}-\partial_m g_{ij}),\\
    \partial_iN&=-g^{kj} A_{ij}X_k,\qquad
    (\nabla^2 f)_{ij}=\partial_i\partial_j f-\Gamma^k_{ij}\partial_k f .
\end{align*}
Since $M$ is minimal, we have
\begin{align*}
    \tr_{g_M} A=g^{ij} A_{ij}=0,\qquad
    \Delta\iota=(\tr_{g_M}A)N=0.
\end{align*}
In particular, if $X=(y,f(y))$ is a graph and $N$ is the upward unit normal, then
\begin{align*}
    g^{ij}=\delta_{ij}-\frac{f_i f_j}{1+|Df|^2},\qquad
    J_X=\sqrt{1+|Df|^2},\qquad A_{ij}=f_{ij}/J_X.
\end{align*}
In this case, $\tr_{g_M}A$ coincides with the expression in \eqref{eqn:9-2}. In the
following computations we use orthonormal frames for all contractions.

\subsection{Behavior at the pole and integration over an ambient ball}

\begin{lemma}\label{lem:10-1}
    Let $o\in M$. Translating both $\iota$ and $S$, we may assume that $\iota(o)=0$.
    Then there exists a positive Green function $G$ satisfying $-\Delta G=\delta_o$
    on $M$.
    Moreover, $G$ is bounded outside any sufficiently small intrinsic ball about $o$,
    and for any $t>0$, $z\in\R^7$ and $l>0$, we have
    \begin{align}
        |\{G>t\}|&\leq C_6 t^{-3/2},\qquad
                     C_6=\frac{1}{48\sqrt{\omega_5}},\label{eqn:10-1}\\
        \int_{\{|\iota-z|<l\}}G\,dV&\leq K\,\frac{l^6}{(l+|z|)^4}.
                                                      \label{eqn:10-2}
    \end{align}
    Furthermore, as $\rho=\dist_M(\cdot,o)\downarrow0$, we have
    \begin{align}\label{eqn:10-3}
        G=\frac{\rho^{-4}}{4\omega_5}+O(\rho^{-2}),\qquad
        \nabla G=-\frac{\rho^{-5}}{\omega_5}\nabla\rho+O(\rho^{-3}).
    \end{align}
\end{lemma}

\begin{proof}
    \proofpart{A volume estimate on relatively compact domains}
    We first show that the constant in the volume estimate is independent of the domain.
    If $M$ were compact, then each coordinate function of $\iota$ would be constant,
    since $\Delta\iota=0$. This contradicts the fact that $\iota$ is an immersion.
    Let $\{\Omega_j\}$ be an exhaustion of $M$ by smooth connected domains with
    $o\in\Omega_1\Subset\Omega_2\Subset\cdots\Subset M$. For each $j$, let $G_j$ be the
    positive Dirichlet Green function of $\Omega_j$ with $-\Delta G_j=\delta_o$.
    By \cite[Corollary~5.46 and the proof of Corollary~5.47]{Gr}, each $G_j$ is
    finite away from $o$ and $G_j\leq G_{j+1}$ after extension by zero.
    The smoothness of $\partial\Omega_j$ ensures that $G_j$ is smooth up to this
    boundary, with zero boundary values. Since
    $-\Delta(\omega_5G_j)=\omega_5\delta_o$ in $\Omega_j$, by \cite[Theorem~1.2 and Remark~1.3]{AB}
    with dimension six and exponent two, we have
    \begin{align*}
        \omega_5G_j=\tfrac14\rho^{-4}+e_j,\qquad
        e_j=O(\rho^{-(6+2-3\cdot2)/(2-1)})=O(\rho^{-2}),\qquad
        |\nabla e_j|=O(\rho^{-3}).
    \end{align*}

    We apply the argument of \cite[(7.18)]{HLW} on $\Omega_j$.
    For $t>0$, we include $o$ in the open set $\{G_j>t\}$. Its closure is compact
    in $\Omega_j$. It is connected, since on a component disjoint from a small
    ball about $o$ the maximum principle would imply that $G_j\leq t$.
    If $t$ is a regular value, then the outward unit normal on $\{G_j=t\}$ is $-\nabla
    G_j/|\nabla G_j|$. Integrating $\Delta G_j=0$ over $\{G_j>t\}\setminus
    B_\delta^M(o)$ for $\delta>0$ sufficiently small, we obtain
    \begin{align*}
        \int_{\{G_j=t\}} |\nabla G_j|\,dA
           =-\int_{\partial B_\delta^M(o)}\partial_\rho G_j\,dA=1.
    \end{align*}
    Here the last equality follows from $-\Delta G_j=\delta_o$. Let's define
    $V_j(t)=|\{G_j>t\}|$. Since $\{t/2\leq G_j\leq 2t\}$ is compact, all values
    sufficiently close to $t$ are regular. By the coarea formula, for all sufficiently
    small $|h|$ we have
    \begin{align*}
        V_j(t)-V_j(t+h)=\int_t^{t+h}\left(\int_{\{G_j=u\}}
                                      \frac{dA}{|\nabla G_j|}\right)\dd u .
    \end{align*}
    The inner integral is continuous near $t$ by the implicit function theorem
    and compactness. By \eqref{eqn:6-2} and the Cauchy--Schwarz inequality, we have
    \begin{align*}
        36(\omega_5/6)^{1/3}V_j(t)^{5/3}
        &\leq |\{G_j=t\}|_{\rm area}^2\\
        &\leq \int_{\{G_j=t\}}|\nabla G_j|\,dA
                    \int_{\{G_j=t\}}\frac{dA}{|\nabla G_j|}=-V_j'(t).
    \end{align*}
    By Sard's theorem, this holds for almost every $t>0$. For $0<s<t$, since
    $V_j^{-2/3}$ is increasing, we have
    \begin{align*}
        V_j(t)^{-2/3}-V_j(s)^{-2/3}
        &\geq \tfrac23\int_s^t\frac{-V_j'(u)}{V_j(u)^{5/3}}\dd u
          \geq24(\omega_5/6)^{1/3}(t-s).
    \end{align*}
    Letting $s\downarrow0$,
    we obtain $V_j(t)\leq[24(\omega_5/6)^{1/3}t]^{-3/2}=C_6t^{-3/2}$ for all $j$.

    \proofpart{Passage to the limit}
    If $E$ has finite volume and $T>0$, then integration in $t$ yields
    \begin{align*}
        \int_E G_j\,dV\leq T|E|+\int_T^\infty C_6t^{-3/2}\dd t
                              =T|E|+2C_6T^{-1/2}.
    \end{align*}
    By the monotone convergence theorem, $G=\lim_{j\to\infty}G_j$ belongs to $L^1_{\rm
    loc}(M)$ and satisfies \eqref{eqn:10-1}. On each sufficiently small ball away from
    $o$, by Harnack's inequality, the supremum of $G_j$ on the concentric ball of half
    the radius is bounded by a constant times its average on the original ball. By the
    interior estimates, $G_j$ converges smoothly to $G$ on compact subsets of
    $M\setminus\{o\}$. Testing the equation for $G_j$ against any compactly supported
    smooth function and letting $j\to\infty$ in $L^1_{\rm loc}$, we obtain $-\Delta
    G=\delta_o$.
    Let $B\Subset\Omega_1$ be a small intrinsic ball about $o$. By the maximum
    principle, we have
    \begin{align*}
        \sup_{\Omega_j\setminus B}G_j\leq\max_{\partial B}G_j
                                  \leq\max_{\partial B}G<\infty.
    \end{align*}
    Letting $j\to\infty$, we conclude that $G$ is bounded on $M\setminus B$.
    Moreover, in the sense of distributions on $\Omega_1$, we have
    \begin{align*}
        -\Delta(G-G_1)=\delta_o-\delta_o=0 .
    \end{align*}
    By interior elliptic regularity, $G-G_1$ is smooth across $o$.
    Hence the expansion of $\omega_5G_1$ yields \eqref{eqn:10-3}
    without any uniform bound on $e_j$.

    \proofpart{The integral over the inverse image of a ball}
    It remains to estimate the integral of $G$ over the inverse image of a ball. For any
    $z\in\R^7$, let $r=|\iota-z|$. Since $\iota$ is minimal and $\{E_1,\ldots,E_6\}$ is
    a local orthonormal frame, we have
    \begin{align*}
        \Delta r^2=2\sum_{i=1}^6|d\iota(E_i)|^2+2(\iota-z)\cdot\Delta\iota=12,
        \qquad |\nabla r|=\left|\left(\frac{\iota-z}{r}\right)^{\!T}\right|\leq1
    \end{align*}
    for $r>0$, where $T$ denotes the tangential projection. Since $r^{-4}=(r^2)^{-2}$,
    we obtain
    \begin{align*}
        \Delta r^{-4}=-2r^{-6}\Delta r^2+6r^{-8}|\nabla r^2|^2
                      =24r^{-6}(|\nabla r|^2-1)\leq0.
    \end{align*}
    We are going to construct a nonnegative function satisfying $-\Delta P_l=1$ for
    $r<l$ and $-\Delta P_l\geq0$ for $r>l$. For this purpose, let's define
    \begin{align*}
        P_l(r)=
        \begin{cases}
        l^2/8-r^2/12,&r\leq l,\\
        l^6/(24r^4),&r\geq l.
        \end{cases}
    \end{align*}
    A direct computation yields
    \begin{align*}
        P_l(l-)=P_l(l+)=l^2/24,\qquad
        P_l'(l-)=P_l'(l+)=-l/6.
    \end{align*}
    Since the first derivatives agree at $r=l$, no boundary term occurs there in the
    weak Laplacian. Moreover, $P_l$ is locally $C^{1,1}$ as a function of $r^2$. If
    $\{r=l\}$ had positive volume, then the first and second derivatives of $r^2$ would
    vanish almost everywhere on this set, which contradicts $\Delta r^2=12$.
    Indeed, in each chart we apply the zero derivative property on a fixed level
    \cite[Chapter~4]{EG} first to $r^2$ and then to each $\partial_i r^2$.
    Consequently, $-\Delta P_l(r)\geq\mathbf1_{\{r<l\}}$ in the weak sense. By Green's
    formula, we have
    \begin{align*}
        \int_{\Omega_j\cap\{r<l\}}G_j\dd V
         &\leq\int_{\Omega_j}G_j(-\Delta P_l)\dd V\\
         &=P_l(|z|)+\int_{\partial\Omega_j}P_l\partial_\nu G_j\,dA
          \leq P_l(|z|).
    \end{align*}
    Here we have used $\partial_\nu G_j\leq0$, where $\nu$ denotes the outward unit
    normal. To see the contribution at $o$, we remove a ball of radius $\delta$ about
    $o$. On its boundary, $P_l(r)=P_l(|z|)+O(\delta)$ and the outward normal of
    the punctured domain is $-\nabla\rho$. By the expansion of $G_j$ and
    $-\int_{\partial B_\delta^M(o)}\partial_\rho G_j\,dA=1$, we have
    \begin{align*}
        \int_{\partial B_\delta^M(o)}
            (G_j\partial_\rho P_l-P_l\partial_\rho G_j)\,dA
        &=P_l(|z|)+O\big((\delta^{-4}+\delta\cdot\delta^{-5})\delta^5\big)\\
        &\longrightarrow P_l(|z|).
    \end{align*}
    Letting $j\to\infty$, we obtain $\int_{\{r<l\}}G\dd V\leq P_l(|z|)$. If $|z|\leq l$,
    then $P_l(|z|)\leq l^2/8$ and $l+|z|\leq2l$. If $|z|\geq l$, then
    $P_l(|z|)=l^6/(24|z|^4)$ and $l+|z|\leq2|z|$. In both cases we obtain
    \eqref{eqn:10-2} for the entire inverse image of the ball. This completes the proof.
\end{proof}

\section{Estimates for spatial cutoffs}\label{sec:11}

In this section, we are going to prove \eqref{eqn:11-6} for an arbitrary spatial
cutoff $\chi(x)$. Since the support of a function of $G$ alone may approach the
omitted set, we first derive the integral identities for test functions depending on
$x$.

\subsection{Some pointwise identities and inequalities}
Let $U=|A|$, $T=\nabla A$ and $a=\nabla U$.
We use the Gauss, Codazzi and Simons identities and the improved
Kato inequality in dimension six
\cite[Lemma~3.2, (3.4) and Section~4.1]{HLW}. The tensor $T$
is symmetric and trace-free, and
\begin{align}\label{eqn:11-1}
    \operatorname{Ric}=-A^2,\qquad
    \Div A^2=Ua,\qquad \tfrac12\Delta U^2=|T|^2-U^4,\qquad
    |a|^2\leq\tfrac34|T|^2.
\end{align}
Here $(\Div A^2)_j=\sum_{i,k} A_{ik}T_{ijk}
=\tfrac12\partial_j U^2$, since $\sum_i T_{iik}=0$.
For any fixed $2\leq\sigma\leq5/2$, let's define
\begin{gather*}
    \alpha=3-\sigma,\qquad l=\nabla\log G,\qquad p=|l|,\qquad e=l/p,\qquad
    dm=G^\alpha dV,\\
    Z=G^{-1}\nabla^2 G-\tfrac{\sigma}{10}(6l\otimes l-p^2g_M),\\
    L_1=Ze+p^2e/2,\qquad L_2=a+\alpha U l/2 .
\end{gather*}
We write $Z_\sigma$ for $Z$ when comparing two exponents. We have
\begin{align*}
    \tr Z=\frac{\Delta G}G-\frac{\sigma}{10}(6p^2-6p^2)=0
                                        \quad\textnormal{off }o.
\end{align*}
On $\{p=0\}$ we choose a measurable unit vector field $e$ by using local orthonormal
frames on a countable cover.
A locally Lipschitz function has zero derivative almost everywhere
on each fixed level \cite[Chapter~4]{EG}. Applying this to the
components of $l,A$ in a smooth frame and to their lengths yields
\begin{align*}
    p=0&\ \Longrightarrow\ \nabla l=Z=\nabla p=0
                   &&\textnormal{almost everywhere on this set},\\
    U=0&\ \Longrightarrow\ T=a=0
                   &&\textnormal{almost everywhere on this set}.
\end{align*}
If $U>0$, then $a_i=\sum_{j,k}A_{jk}T_{ijk}/U$.

\par\noindent\textit{The pointwise inequalities in our notation.}\enspace
Let $F_i$ be the functions in \cite[Sections~4.1, 5.1 and~6.1]{HLW}. If $pU>0$, then
the relation between the two sets of variables is as follows.
\begin{gather*}
    \nu_{\rm HLW}=e,\qquad \rho_{\rm HLW}=U^2/p^2,\qquad
    \widehat A_{\rm HLW}=A/U,\qquad Z_\sigma^{\rm HLW}=Z/p^2,\\
    d\mu_\sigma^M=p^4\,dm,\qquad X_i=p^4 F_i .
\end{gather*}
Indeed, by a direct computation we have
\begin{gather*}
    |\nabla G|^4G^{-1-\sigma}\dd V=p^4G^{3-\sigma}\dd V=p^4\,dm,\\
    p^4\rho_{\rm HLW}\,\widehat A_{\rm HLW}^{\,2}:Z_\sigma^{\rm HLW}
          = A^2:Z,\quad
    p^4\rho_{\rm HLW}\frac{G^2|\nabla A|^2}{U^2|\nabla G|^2}=|T|^2,\\
    p^2\sqrt{\rho_{\rm HLW}}
       \left(\frac{G\nabla U}{U|\nabla G|}+\frac\alpha2 e\right)=L_2 .
\end{gather*}
The first nine products $p^4 F_i$ have the following expressions.
With our conventions for $e$ and $a$, the right-hand sides also make sense
almost everywhere on $\{pU=0\}$.
\begin{equation}\label{eqn:11-2}
    \begin{aligned}
    X_1&=U^2p^2-|Ze|^2-p^4/4,\\
    X_2&=|Z|^2-|Al|^2+\sigma(5-2\sigma)p^4/10,\\
    X_3&=A^2:Z+2(1-\sigma/5)|Al|^2-(1-2\sigma/5)U^2p^2,\\
    X_4&=p^2Z(e,e),\\
    X_5&=|T|^2-|a|^2-\alpha^2 U^2p^2/4,\\
    X_6&=U^4-|T|^2-\alpha(\sigma-2)U^2p^2/2,\\
    X_7&=U a\cdot l-(\sigma-2)U^2p^2/2,\\
    X_8&=p^2a\cdot e+Up Z(e,e)+(1-\sigma/2)Up^3,\\
    X_9&=U^3p-L_1\cdot L_2.
    \end{aligned}
\end{equation}
For $j=1,2,3$ let
\begin{equation}\label{eqn:11-3}
    \begin{gathered}
     W_1=A^4/U^2,\qquad W_2=(\tr A^3) A/U^2,\qquad
                         W_3=(\tr A^4)g_M/U^2,\\
     X_{9+j}=W_j:Z+2(1-\sigma/5)W_j(l,l)
         -\tfrac{\sigma}{10}p^2\tr W_j+(\Div W_j)\cdot l .
    \end{gathered}
\end{equation}
To check the terms containing derivatives of $W_j$, let $pU>0$.
Since $\nabla G=Gpe$, by \cite[(6.1), (6.4) and (6.8)]{HLW} we have
\begin{align*}
 p^4 F_{9+j}
  &=\frac{p^4}{p^2}\left[W_j:\frac{Z}{p^2}
       +2(1-\sigma/5)W_j(e,e)-\frac{\sigma}{10}\tr W_j\right]
       +\frac{p^4}{p^3}(\Div W_j)\cdot e\\
  &=X_{9+j}.
\end{align*}
In particular, the divergence is taken after division by $U^2$.
We define $W_j=0$ where $U=0$. By \cite[Lemma~6.2]{HLW}, these tensors are $C^1$, with
\begin{align*}
    |W_j|\leq K U^2,\qquad |\Div W_j|\leq K U|T|.
\end{align*}

\subsection{Integral identities for spatial test functions}
For any compactly supported Lipschitz function $v$ on $M\setminus\{o\}$, let's
define
\begin{align*}
    I_i(v)=\int_M X_i v\,dm,\qquad
    Q(f,h)=\int_M(\nabla f\cdot\nabla h-U^2fh)\,dV.
\end{align*}
If $v=\psi^2$, where $\psi$ is also a compactly supported Lipschitz function on
$M\setminus\{o\}$, then let's define
\begin{align*}
    f_1&=G^{\alpha/2}p\psi,& f_2&=G^{\alpha/2}U\psi,\\
    R_1&=I_1(v)+Q(f_1,f_1),& R_5&=I_5(v)+Q(f_2,f_2),\\
    R_9&=I_9(v)+Q(f_1,f_2),& R_i&=I_i(v)\quad(i\ne1,5,9).
\end{align*}
By stability, $Q(f,f)\geq0$ for smooth functions $f$ with compact support.
The same holds for compactly supported Lipschitz functions. Indeed, smooth
approximation $f_k\to f$ in $W^{1,2}$ with supports in a fixed compact
neighborhood $K_0$ suffices, since
\begin{align*}
   \|U(f_k-f)\|_{L^2}\leq \max_{K_0} U\,\|f_k-f\|_{L^2}\longrightarrow0 .
\end{align*}
In particular, $I_1(v)\leq R_1$ and $I_5(v)\leq R_5$. In the expression
for $R_9$ we will use the mixed term $Q(f_1,f_2)$.
\begin{lemma}\label{lem:11-1}
    Let $v$ be a compactly supported Lipschitz function on $M\setminus\{o\}$. Then the
    following identities hold without any sign assumption on $v$.
    \begin{equation}\label{eqn:11-4}
        \begin{aligned}
        I_2(v)&=-\int [Zl+(2\sigma/5-1/2)p^2 l]\cdot\nabla v\,dm,\\
        I_3(v)&=\int [U^2 l/2-A^2l]\cdot\nabla v\,dm,\\
        I_4(v)&=-\tfrac12\int p^2 l\cdot\nabla v\,dm,\\
        I_6(v)&=\int (Ua-\tfrac{\alpha}2 U^2 l)\cdot\nabla v\,dm,\\
        I_7(v)&=-\tfrac12\int U^2 l\cdot\nabla v\,dm,\\
        I_8(v)&=-\int Up l\cdot\nabla v\,dm,\qquad
        I_{9+j}(v)=-\int W_j l\cdot\nabla v\,dm .
        \end{aligned}
    \end{equation}
    If $v=\psi^2$ as above, then
    \begin{equation}\label{eqn:11-5}
        \begin{aligned}
        R_1&=I_4(v)+\int (2\psi p L_1\cdot\nabla\psi+p^2|\nabla\psi|^2)\,dm,\\
        R_5&=\int U^2(\alpha\psi l\cdot\nabla\psi+|\nabla\psi|^2)\,dm,\\
        R_9&=\int [\psi (pL_2+U L_1)\cdot\nabla\psi+Up|\nabla\psi|^2]\,dm.
        \end{aligned}
    \end{equation}
\end{lemma}

\begin{proof}
    \proofpart{The weighted product rule}
    For any compactly supported $v$ as above and any locally Lipschitz vector field $Y$,
    integration by parts yields
    \begin{align*}
        \Div_m Y=G^{-\alpha}\Div(G^\alpha Y)=\Div Y+\alpha\,l\cdot Y,
        \qquad \int v\Div_m Y\dd m=-\int Y\cdot\nabla v\dd m.
    \end{align*}
    By the chain rule, we have
    \begin{align*}
        \nabla l=\frac{\nabla^2G}G-l\otimes l,\qquad
        \nabla p=\frac{(\nabla l)l}p=(\nabla l)e
                          \quad\textnormal{where }p>0.
    \end{align*}
    Substituting the expression for $Z$, we obtain
    \begin{align*}
        \nabla l=Z+(3\sigma/5-1)l\otimes l-(\sigma/10)p^2g_M,\qquad
        \nabla p=Ze+(\sigma/2-1)pl.
    \end{align*}

    Taking the trace, we have $\Div l=-p^2$, which implies that $\Div_m
    l=(\alpha-1)p^2$. For any symmetric tensor $B$, we have
    \begin{align*}
        \Div_m(Bl)
          &=(\Div B)\cdot l+B:\nabla l+\alpha B(l,l)\\
          &=(\Div B)\cdot l+B:Z+
              (2-2\sigma/5)B(l,l)-(\sigma/10)p^2\tr B .
    \end{align*}
    Here $(3\sigma/5-1)+\alpha=2-2\sigma/5$.
    For the first calculation below the coefficient of $p^4$ is
    $2(\sigma/2-1)+(\alpha-1)=0$. We obtain
    \begin{align*}
        \Div_m(p^2l)&=2p\nabla p\cdot l+(\alpha-1)p^4=2X_4,\\
        \Div_m(U^2l)&=2Ua\cdot l+(\alpha-1)U^2p^2=2X_7,\\
        \Div_m(A^2l)&=Ua\cdot l+A^2:Z+
            (2-2\sigma/5)|Al|^2-(\sigma/10)U^2p^2=X_3+X_7,\\
        \Div_m(Up l)&=p\,a\cdot l+U\nabla p\cdot l+(\alpha-1)Up^3=X_8,\\
        \Div_m(W_j l)&=(\Div W_j)\cdot l+W_j:\nabla l+\alpha W_j(l,l)=X_{9+j}.
    \end{align*}
    By the above identities for $A^2l$ and $U^2l$, we obtain $X_3=\Div_m(A^2l-U^2l/2)$.
    Since $Ua=\nabla(U^2/2)$, by \eqref{eqn:11-1} we have
    \begin{align*}
        \Div_m(\alpha U^2l/2-Ua)
          &=\alpha Ua\cdot l+\tfrac{\alpha(\alpha-1)}2U^2p^2
                          -(|T|^2-U^4+\alpha Ua\cdot l)\\
          &=U^4-|T|^2-\tfrac{\alpha(\sigma-2)}2U^2p^2=X_6 .
    \end{align*}
    Multiplying these identities by $v$ and integrating by parts with respect to $dm$,
    we obtain all the identities in \eqref{eqn:11-4} except the one for $I_2$.

    \proofpart[The identity for the second integral]{The identity for $I_2$}
    Since $G$ is harmonic away from $o$ and $\operatorname{Ric}=-A^2$, by the Bochner
    formula in \cite[Section~3.3]{HLW}, we have
    \begin{align*}
        \tfrac12\Delta|\nabla G|^2=|\nabla^2G|^2-|A\nabla G|^2.
    \end{align*}
    We multiply the above equation by $G^{1-\sigma}v$ and integrate by parts. Let
    $H_1=G^{-1}\nabla^2G$. Then
    \begin{align*}
        \tfrac12\nabla|\nabla G|^2=G^2 H_1l,\qquad
        \nabla(G^{1-\sigma}v)=G^{1-\sigma}(\nabla v+(1-\sigma)vl),
        \quad G^{3-\sigma}=G^\alpha.
    \end{align*}
    It follows that
    \begin{align*}
        \int v\big[|H_1|^2-|Al|^2+(1-\sigma)H_1(l,l)\big]\,dm
              =-\int H_1 l\cdot\nabla v\,dm.
    \end{align*}

    Let $B=6l\otimes l-p^2g_M$. Its eigenvalues are $5p^2$
    in the $e$-direction and $-p^2$ in the five orthogonal directions.
    Hence
    \begin{align*}
        |B|^2=30p^4,\qquad B:Z=6Z(l,l)=6X_4,\qquad Bl=5p^2 l.
    \end{align*}
    Since $H_1=Z+\sigma B/10$, we have
    \begin{align*}
        |H_1|^2=|Z|^2+\tfrac{6\sigma}5 X_4+
                         \tfrac{3\sigma^2}{10}p^4,\qquad
        H_1l=Zl+\tfrac\sigma2p^2l.
    \end{align*}
    The coefficient of $X_4$ in the bracket is
    $6\sigma/5+1-\sigma=1+\sigma/5$. That of $p^4$ is
    \begin{align*}
        3\sigma^2/10+(1-\sigma)\sigma/2=\sigma(5-2\sigma)/10.
    \end{align*}
    Therefore
    \begin{align*}
        I_2(v)+(1+\sigma/5)I_4(v)
                   =-\int(Zl+\tfrac{\sigma}2p^2l)\cdot\nabla v\dd m.
    \end{align*}
    Substituting the formula for $I_4$, we obtain the desired identity for $I_2$, since
    the coefficient inside the integral with the minus sign is
    $\sigma/2-(1+\sigma/5)/2=2\sigma/5-1/2$.

    \proofpart{Application of the stability inequality}
    In the gradient of $G^{\alpha/2}p$ the coefficient of $pl$
    is $\sigma/2-1+\alpha/2=1/2$. By the product rule, we have
    \begin{align*}
        G^{-\alpha/2}\nabla f_1=\psi L_1+p\nabla\psi,\qquad
        G^{-\alpha/2}\nabla f_2=\psi L_2+U\nabla\psi.
    \end{align*}
    To see which terms cancel, we first observe that
    \begin{align*}
        |L_1|^2-U^2p^2
          &=|Ze|^2+p^2 Z(e,e)+p^4/4-U^2p^2=X_4-X_1,\\
        L_1\cdot L_2-U^3p&=-X_9.
    \end{align*}
    Adding $I_1(v)$ and $I_9(v)$ to the corresponding expressions, we obtain the first
    and the last identities in \eqref{eqn:11-5}, respectively. To prove the second
    identity, we apply \cite[(3.9)]{HLW}, first for smooth functions $h$ with
    compact support and then by the same approximation for Lipschitz functions
    with compact support. Since $U$ is locally Lipschitz and $T$ is locally bounded,
    both sides are continuous under this approximation. We have
    \begin{align*}
        Q(Uh,Uh)=\int_M\left(U^2|\nabla h|^2-(|T|^2-|a|^2)h^2\right)dV.
    \end{align*}
    Let $h=G^{\alpha/2}\psi$. Then
    \begin{align*}
        G^{-\alpha}|\nabla h|^2
            =|\nabla\psi|^2+\alpha\psi l\cdot\nabla\psi
                                             +\tfrac{\alpha^2}4p^2\psi^2.
    \end{align*}
    Multiplying the last term by $U^2$, we see that it cancels the last term in
    $X_5\psi^2$. The two terms involving $T$ and $a$ also cancel. This proves the second
    identity. Since the norm of a smooth tensor is locally Lipschitz, the above product
    rules hold in the weak sense. By approximation on compact subsets, the formulas hold
    for Lipschitz test functions.
\end{proof}

\subsection{A uniform estimate for subcritical exponents}

\begin{proposition}\label{prop:11-1}
    Let $2\leq\sigma_*<5/2$. Then for any $2\leq\sigma\leq\sigma_*$ and any compactly
    supported Lipschitz function $\chi$ on $M\setminus\{o\}$, we have
    \begin{align}\label{eqn:11-6}
        \int_M \chi^4\mathcal D\,dm
        \leq K_{\sigma_*}\int_M|\nabla\chi|^4\,dm,\qquad
        \mathcal D=|Z|^2+p^4+U^4+|T|^2.
    \end{align}
\end{proposition}

\begin{proof}
    Let $\psi=\chi^2$ and $v=\chi^4$. For simplicity, let's define
    \begin{align*}
        (I,M_4,Y_2,J_4,T_2)&=\int (|Z|^2,p^4,U^2p^2,U^4,|T|^2)v\,dm,\\
        E&=\sum_{i=1}^{12}|R_i|.
    \end{align*}
    By $2U^2p^2\leq p^4+U^4$ and the formulas for $X_2$ and $X_5$, we have
    \begin{align}\label{eqn:11-7}
        2Y_2\leq M_4+J_4,\qquad I\leq E+Y_2,\qquad
        T_2\leq 4E+\alpha^2Y_2.
    \end{align}
    Indeed $\sigma(5-2\sigma)\geq0,\ |Al|^2\leq U^2p^2$ and
    $E\geq R_5\geq I_5(v)\geq (T_2-\alpha^2Y_2)/4$ by
    \eqref{eqn:11-1}. It remains to obtain
    \begin{align}\label{eqn:11-8}
        M_4+J_4\leq K_{\sigma_*} E.
    \end{align}
    To prove the above inequality, we consider the following three cases according to
    the value of $\sigma$. In each case we use the pointwise bounds in \cite{HLW}. In
    applying \textbf{Lemma~\ref{lem:11-1}}, we have to estimate the derivatives of the cutoff in
    all spatial directions.

    \proofpart[First range]{First range, $2\leq\sigma\leq2.46$}
    Following \cite[proof of Proposition~3.11, (3.31)--(3.36)]{HLW}, let's define
    \begin{align*}
        c=2(1-\sigma/5),\qquad
        a_0=1-2\sigma/5+\tfrac3{40}\alpha(4-\sigma).
    \end{align*}
    Since the terms involving $|Al|^2$ cancel in $cX_2+X_3$, we will use the following
    three inequalities.
    \begin{align*}
        A^2:Z&\geq-\tfrac89|Z|^2-\tfrac3{20}U^4,\\
        X_6+4X_5&\geq U^4-\tfrac12\alpha(4-\sigma)U^2p^2,\\
        X_1&\geq U^2p^2-\tfrac56|Z|^2-p^4/4 .
    \end{align*}
    The first inequality follows from \cite[(3.31)--(3.32)]{HLW}. Indeed, since $\tr
    Z=0$, we have
    \begin{align*}
        |A^2:Z|
          =|(A^2-U^2g_M/6):Z|
          \leq \sqrt{8/15}\,U^2|Z|
          \leq \tfrac89|Z|^2+\tfrac3{20}U^4.
    \end{align*}
    The second inequality follows from $3|T|^2-4|a|^2\geq0$.
    For the third one, if $B$ is any symmetric trace-free tensor with eigenvalues
    $\lambda_i$, then
    \begin{align*}
       \lambda_i^2=\Big(\sum_{j\ne i}\lambda_j\Big)^2
           \leq5(|B|^2-\lambda_i^2),\qquad
       |Be|^2\leq \max_i\lambda_i^2\leq\tfrac56|B|^2 .
    \end{align*}
    This applies to $B=Z$. Since $a_0>0$, combining the above inequalities yields
    \begin{align*}
        cX_2+X_3+\tfrac3{20}(X_6+4X_5)+a_0 X_1
            &\geq b_1|Z|^2+b_2p^4,\\
        b_1=c-\tfrac89-\tfrac56a_0,\qquad
        b_2&=\sigma(1-\sigma/5)(1-2\sigma/5)-a_0/4.
    \end{align*}
    Both coefficients are uniformly positive by \cite[(3.36)]{HLW}.
    Their lower bounds on this interval are $b_1(2)=7/360$ and
    $b_2(2.46)=20119/50000000$.
    Integrating against $v\,dm$ and using $I_1\leq R_1,\ I_5\leq R_5$
    yields $I+M_4\leq KE$. By the second bound above, we also have
    \begin{align*}
        J_4\leq 5E+\tfrac12\alpha(4-\sigma)Y_2
                   \leq 5E+\tfrac12(M_4+J_4),
    \end{align*}
    which proves \eqref{eqn:11-8} in this range.

    \proofpart[Middle range]{Middle range, $2.46\leq\sigma\leq2.4962$}
    The consecutive endpoints in \cite[Table~A.1]{HLW} are
    \begin{align*}
        (s_0,\ldots,s_5)&=(2.46,2.4845,2.4895,2.492,2.4933,2.4941),\\
        (s_6,\ldots,s_{11})&=(2.4947,2.4951,2.4954,2.4957,2.496,2.4962).
    \end{align*}
    Let $k$ be the smallest index such that $s_{k-1}\leq\sigma\leq s_k$. We use the same
    row $k$ throughout the integration. The entries following the interval in this row
    are $c_3,c_4,c_6,c_7,c_8,m_{11},m_{22},m_{12}$, in this order. Let
    $P=(m_{ij})_{i,j=1}^2$ with $m_{21}=m_{12}$.
    By \cite[(A.3)]{HLW}, we have $m_{11}>0,\ \det P>0,\ m_{22}>4c_6>0$.
    In particular, $P$ is positive definite. The quantity $\Gamma$ is defined by
    \begin{align*}
        \Gamma=\frac{|pL_2-U L_1|^2}{m_{11}p^2+2m_{12}pU+m_{22}U^2},
    \end{align*}
    with value zero at $p=U=0$. For $pU>0$,
    \begin{align*}
        pL_2-U L_1=p^2U\left(\frac{a}{pU}-\frac{Ze}{p^2}
                                           +(1-\sigma/2)e\right).
    \end{align*}
    Then $\Gamma=p^4\Gamma_\sigma^{\rm HLW}$ in the notation of \cite[(5.3)]{HLW}.
    Since $A/U$ is trace-free with norm one, the preceding eigenvalue estimate
    yields $|\lambda_i(A/U)|\leq\sqrt{5/6}$. Also $\rho_{\rm HLW}\geq0$ and
    $Z/p^2$ is symmetric and trace-free. By Codazzi and minimality the tensor
    $T/(pU)$ is symmetric and trace-free in its three indices, with
    \begin{align*}
        \sum_{j,k}\frac{A_{jk}}U\frac{T_{ijk}}{pU}
           =\frac{a_i}{pU}.
    \end{align*}
    These are the local algebraic conditions for both this range and the last
    range. After multiplication by $p^4$, the pointwise bound
    \cite[(5.8), Proposition~5.7 and (5.21)]{HLW} is
    \begin{align*}
        &X_2+c_3X_3+c_4X_4+c_6X_6+c_7X_7+c_8X_8\\
        &\qquad +m_{11}X_1+2m_{12}X_9+m_{22}X_5+(\det P)\Gamma
                 \geq10^{-7}(p^4+U^2p^2+U^4).
    \end{align*}
    To integrate the last term, let's define $f=(f_1,f_2)^t$ and
    $F=\sqrt{f^tPf}=|P^{1/2}f|$. Since $P$ is constant on $M$, the function $F$
    is Lipschitz with compact support and $Q(F,F)\geq0$. By \cite[(5.2)]{HLW}, we have
    \begin{align*}
        \sum_{i,j=1}^2 m_{ij}Q(f_i,f_j)
           =Q(F,F)+(\det P)\int
                      \frac{|f_1\nabla f_2-f_2\nabla f_1|^2}{F^2}\dd V.
    \end{align*}
    Here the quotient is defined to be zero on $\{F=0\}$. In fact, since $P$ is positive
    definite, we have $f_1=f_2=0$ on this set. Then $\nabla f_1$, $\nabla f_2$ and
    $\nabla F$ vanish almost everywhere there. A direct computation shows that the terms
    involving $\nabla\psi$ cancel for any direction of $\nabla\psi$. Indeed, we have
    \begin{align*}
        f_1\nabla f_2-f_2\nabla f_1
          &=G^\alpha\psi
             [p(\psi L_2+U\nabla\psi)-U(\psi L_1+p\nabla\psi)]\\
          &=G^\alpha\psi^2(pL_2-U L_1),\\
        \frac{|f_1\nabla f_2-f_2\nabla f_1|^2}{F^2}\dd V
          &=\Gamma v\,dm .
    \end{align*}
    Consequently the three matrix terms together with the positive
    $\Gamma$ term satisfy
    \begin{align*}
        &m_{11}I_1(v)+2m_{12}I_9(v)+m_{22}I_5(v)+(\det P)\int\Gamma v\,dm\\
        &\qquad =m_{11}R_1+2m_{12}R_9+m_{22}R_5-Q(F,F)\\
        &\qquad \leq m_{11}R_1+2m_{12}R_9+m_{22}R_5 .
    \end{align*}
    All remaining terms are multiples of $R_i$. In all eleven rows
    the absolute values of $1,c_3,c_4,c_6,c_7,c_8,m_{11},2m_{12},m_{22}$
    are at most six. Then $10^{-7}(M_4+Y_2+J_4)\leq 6E$, which proves
    \eqref{eqn:11-8} uniformly in this range.

    \proofpart[Last range and the critical exponent]{Last range, $2.4962\leq\sigma\leq5/2$}
    We include $\sigma=5/2$ in the following pointwise estimate, since we will also need
    it at this value. By \cite[Proposition~6.5, (6.11)--(6.13)]{HLW}, we have
    \begin{equation}\label{eqn:11-9}
        \begin{aligned}
        &X_2+2.67X_3+6.04X_5+0.52X_6-4.18X_7\\
        &\qquad -1.25X_{10}+0.37X_{11}+1.98X_{12}\\
        &\hspace{25mm}\geq\frac{5/2-\sigma}{3800000}\,p^4
                                     +10^{-8}(U^2p^2+U^4).
        \end{aligned}
    \end{equation}
    If $\sigma\leq\sigma_*<5/2$, then the coefficient of $p^4$ is at least
    $(5/2-\sigma_*)/3800000$. Integrating with respect to $v\,dm$ and using $6.04
    I_5(v)\leq6.04 R_5$, we obtain \eqref{eqn:11-8}.

    \proofpart{Zero sets in the last two inequalities}
    It remains to check that the last two pointwise inequalities hold almost everywhere
    on $\{pU=0\}$. On $\{U=0,\ p>0\}$, we have $T=a=0$ almost everywhere. In the
    algebraic inequalities we take $A=\tau B$ and $T=0$, where $B$ is trace-free and
    $|B|=1$. Letting $\tau\downarrow0$, we obtain the desired inequalities. On
    $\{p=0\}$, we have $Z=L_1=0$ almost everywhere. In this case the two left-hand sides
    reduce to
    \begin{align*}
        b(|T|^2-|a|^2)+c_6(U^4-|T|^2)
              \geq (b/4-c_6)|T|^2+c_6 U^4.
    \end{align*}
    Here $b=m_{22}$, $b/4>c_6\geq0.249$ in \cite[Table~A.1]{HLW},
    and $b=6.04,\ c_6=0.52$ in \eqref{eqn:11-9}.
    This justifies both integrations on all of $M\setminus\{o\}$.

    \proofpart{Absorption of the cutoff terms}
    By \eqref{eqn:11-7} and \eqref{eqn:11-8},
    $\int\chi^4\mathcal D\,dm\leq K_{\sigma_*}E$.
    We can replace $\chi$ by $|\chi|$. Let $x=\chi\mathcal D^{1/4}$
    and $y=|\nabla\chi|$. Each vector multiplying $\nabla v$ in
    \eqref{eqn:11-4} has size at most $K\mathcal D^{3/4}$, since
    $U,p\leq\mathcal D^{1/4}$ and $|T|,|Z|\leq\mathcal D^{1/2}$.
    In \eqref{eqn:11-5}, for instance,
    \begin{align*}
        |\psi(pL_2+U L_1)\cdot\nabla\psi|\leq K x^3 y,\qquad
                     Up|\nabla\psi|^2\leq4x^2 y^2.
    \end{align*}
    By Young's inequality, for any $\eta>0$ we have
    \begin{align*}
        E\leq K\int(x^3y+x^2y^2)\,dm
              \leq\eta\int x^4\,dm+K_\eta\int y^4\,dm.
    \end{align*}
    Choosing $\eta>0$ sufficiently small such that $K_{\sigma_*}\eta\leq1/2$, we absorb
    the first term into the left-hand side and obtain \eqref{eqn:11-6}. This completes
    the proof.
\end{proof}

\subsection{Construction of cutoffs near the omitted set and at infinity}
\begin{lemma}\label{lem:11-2}
    Let $B_o$ be a sufficiently small intrinsic ball about the pole. Then
    \begin{align}\label{eqn:11-10}
        \int_{M\setminus B_o}\mathcal D\,G\,dV<\infty.
    \end{align}
    There are compactly supported Lipschitz functions $0\leq\theta_j\leq1$
    on $M$ equal to one on $B_o$ such that
    \begin{align*}
        \theta_j\to1\ \textnormal{locally uniformly},\qquad
            \int_M G|\nabla\theta_j|^4\,dV\longrightarrow0.
    \end{align*}
\end{lemma}

\begin{proof}
    \proofpart{Cutoffs in the ambient space}
    We first construct the functions $\theta_j$. For this purpose we estimate the
    integral $\mathcal E(\chi)=\int_M G|\nabla\chi|^4\dd V$ for each of the cutoffs used
    below.
    For $R>1$, the outer cutoff is defined by
    $\chi_R=\min(1,(2-|\iota|/R)_+)$.
    By \eqref{eqn:10-2},
    \begin{align*}
        \mathcal E(\chi_R)\leq R^{-4}\int_{\{|\iota|<2R\}}G\dd V
                      \leq K R^{-4}(2R)^2\leq K'R^{-2}.
    \end{align*}
    Let $d_o=\dist(0,S)>0$ and $\xi>0$. Since $\HH^2(S)=0$ and $S\cap\overline
    B_{2R+1}(0)$ is compact, we can cover the latter set by finitely many open balls
    $B_{l_i}(z_i)$ such that $z_i\in S$, $\sum_i l_i^2<\xi$ and all the radii are as
    small as we wish. Indeed, starting with a sum less than $\xi/4$, we can move the
    centers to points of $S$ and double the radii. The cutoffs near $S$ are defined by
    \begin{align*}
        \chi_i=\min\big(1,(|\iota-z_i|/l_i-1)_+\big),\qquad
        \chi_S=\min_i\chi_i.
    \end{align*}
    If the family is empty, then we take $\chi_S=1$. Whenever two functions attain the
    minimum, their gradients agree almost everywhere on their equality set. Then
    $|\nabla\chi_S|^4\leq\sum_i|\nabla\chi_i|^4$ almost everywhere, independently of the
    number of balls containing a point. By \eqref{eqn:10-2}, for each $i$ we have
    \begin{align*}
        \mathcal E(\chi_i)
          \leq l_i^{-4}\frac{K(2l_i)^6}{(2l_i+|z_i|)^4}
          \leq 64K d_o^{-4}l_i^2.
    \end{align*}
    Summing over $i$ and using $\sum_i l_i^2<\xi$, we obtain
    \begin{align}\label{eqn:11-11}
        \int G|\nabla\chi_S|^4\,dV\leq K_o\sum_i l_i^2.
    \end{align}

    \proofpart{Compact support on the immersed hypersurface}
    Since the support of $\chi_R\chi_S$ need not be compact in $M$, we introduce one
    more cutoff. Let $\widehat g=d^{-2}g_M$ and let $\widehat r(x)$ denote the distance
    from $o$ to $x$ in this metric. By the length formula following
    \textbf{Theorem~\ref{thm:1-2}} and the continuity of $d>0$, the resulting length space is
    locally compact. Indeed, on any sufficiently small coordinate ball the metric is
    comparable to the Euclidean metric, and the length of any path from the center to
    the boundary has a fixed positive lower bound.
    Since this metric is complete by hypothesis, closed bounded balls
    are compact by the metric Hopf--Rinow theorem \cite[Theorem~2.5.28]{BBI}.
    Consequently, $\chi_B=\min(1,(2-\widehat r/B)_+)$ has compact support. Since the
    change of the distance function along any short curve is bounded by its length, at
    each point of differentiability we have
    \begin{align*}
        |d\widehat r(V)|\leq |V|_{g_M}/d,\qquad
                  |\nabla\chi_B|_{g_M}\leq1/(Bd).
    \end{align*}
    On the support of $\chi_R\chi_S$, the image lies in
    $\overline B_{2R}\setminus\bigcup_i B_{l_i}(z_i)$.
    This is a compact set disjoint from $S$, so $d\geq\delta_{R,\xi}>0$
    for the chosen cover, unless the support is empty. Hence
    \begin{align*}
        \int G(\chi_R\chi_S)^4|\nabla\chi_B|^4\dd V
               \leq\frac{1}{B^4\delta_{R,\xi}^4}
                             \int_{\{|\iota|\leq2R\}}G\dd V
                    \leq \frac{K R^2}{B^4\delta_{R,\xi}^4}.
    \end{align*}
    \proofpart{The sequence of test functions}
    For each $j$, we first take $R=j$ and then choose a cover with $\sum_i l_i^2<1/j$
    and $l_i<1/j$ for all $i$. Finally, we choose $B>j$ sufficiently large such that the
    last bound is less than $1/j$. The product cutoff is defined by
    $\theta_j=\chi_R\chi_S\chi_B$. By the product rule and
    $(a+b+c)^4\leq27(a^4+b^4+c^4)$, we have
    \begin{align*}
        \mathcal E(\theta_j)
             \leq 27\big(K j^{-2}+K_o j^{-1}+j^{-1}\big)\to0.
    \end{align*}
    If $K_0\subset M$ is compact, then for all sufficiently large $j$ we have
    \begin{align*}
        \max_{K_0}|\iota|<j,\qquad \max_{K_0}\widehat r<j,\qquad
        |\iota(x)-z_i|\geq\min_{K_0}d>2/j>2l_i
                \quad(x\in K_0).
    \end{align*}
    Then $\theta_j=1$ on $K_0$. By discarding finitely many terms, we may assume that $\theta_j=1$ on
    $\overline B_o$ for every $j$.

    To prove the integral bound, let $0\leq\zeta\leq1$ be a Lipschitz function
    which is zero near $o$ and one outside $B_o$. Then $\nabla\zeta$ is supported on a compact annulus.
    Since $dm=G\,dV$ when $\sigma=2$, taking $\chi=\zeta\theta_j$ in \eqref{eqn:11-6}
    and applying Fatou's lemma, we have
    \begin{align*}
        \int_{M\setminus B_o}\mathcal D G\dd V
           &\leq\liminf_{j\to\infty}\int(\zeta\theta_j)^4\mathcal D G\dd V\\
           &\leq8K\liminf_{j\to\infty}
                       \big(\mathcal E(\zeta)+\mathcal E(\theta_j)\big)<\infty .
    \end{align*}
    This proves \eqref{eqn:11-10} at $\sigma=2$. The identity
    \begin{align*}
        |Z_\sigma-Z_2|^2
           =\frac{(\sigma-2)^2}{100}|6l\otimes l-p^2 g_M|^2
           =\tfrac3{10}(\sigma-2)^2p^4
    \end{align*}
    shows that all the densities $\mathcal D$ used here are comparable.
\end{proof}

\section{The endpoint estimate and flatness}\label{sec:12}

In this section, we complete the proof of the flatness theorem for the immersed
hypersurface. We first justify the use of test functions depending only on $G$. Then
we estimate the integral of $p^4$ on $\{G<1\}$ and compare this estimate with the
contribution of the pole.
\subsection{Test functions depending on the Green function}
Let $0<t_1<t_2<\infty$ and $D=\{t_1\leq G\leq t_2\}$. Since $G(x)\to\infty$ as $x\to
o$, we can choose a sufficiently small intrinsic ball about $o$ disjoint from $D$.
By \eqref{eqn:10-1} and \textbf{Lemma~\ref{lem:11-2}}, we have
\begin{align*}
    |D|\leq K(t_1/2)^{-3/2},\quad
    \int_D\mathcal D\dd V\leq t_1^{-1}\int_D\mathcal D G\dd V<\infty,\quad
    \int_{\{G\geq t_1\}}|\nabla\theta_j|^4\dd V
    \leq t_1^{-1}\mathcal E(\theta_j)\to0.
\end{align*}
Since $t_1\leq G\leq t_2$ on $D$, the measures $dm$ and $dV$ are comparable there.
Moreover, by the definitions we have
\begin{align*}
    |\nabla G|\leq t_2p,\quad |L_1|+|L_2|\leq K\mathcal D^{1/2},
    \quad |\Div W_i|\leq K U|T|,\quad |X_i|\leq K\mathcal D
\end{align*}
for each index in its respective range. Let $v$ and $\psi$ be smooth functions
supported in $[t_1,t_2]$. In \eqref{eqn:11-4} we take $\theta_jv(G)$ as a test
function, and in \eqref{eqn:11-5} we use $\theta_j\psi(G)$ and its square. By the
above inequalities, each term involving $\nabla\theta_j$ is bounded in absolute
value by a constant times one of the following two integrals. By H\"older's
inequality, we have
\begin{align*}
    \int_D\mathcal D^{3/4}|\nabla\theta_j|\dd V
        &\leq\left(\int_D\mathcal D\dd V\right)^{3/4}
                        \|\nabla\theta_j\|_{L^4(D)}\to0,\\
    \int_D\mathcal D^{1/2}|\nabla\theta_j|^2\dd V
        &\leq\left(\int_D\mathcal D\dd V\right)^{1/2}
                        \|\nabla\theta_j\|_{L^4(D)}^2\to0.
\end{align*}
We now consider the term in the stability inequality which we will use at the
critical exponent. For $f_2=G^{\alpha/2}U\psi(G)$, we have
\begin{align*}
    G^{-\alpha/2}\nabla f_2
       =\psi(G)L_2+U\psi'(G)G l,\qquad
    |\nabla f_2|^2+U^2 f_2^2\leq K_{D,\psi}\mathcal D.
\end{align*}
By dominated convergence, both $(\theta_j-1)\nabla f_2$ and
$(\theta_j-1)Uf_2$ tend to zero in $L^2$.
The remaining term satisfies
\begin{align*}
    \int_D |f_2\nabla\theta_j|^2\dd V
    \leq K_{D,\psi}\left(\int_D U^4\dd V\right)^{1/2}
                        \|\nabla\theta_j\|_{L^4(D)}^2\to0.
\end{align*}
Consequently, $Q(f_2,f_2)=\lim_j Q(\theta_j f_2,\theta_j f_2)\geq0$. Replacing
$L_2,U$ by $L_1,p$, respectively, we obtain the same estimates for $f_1$.
Since both $\nabla(\theta_j f_i)$ and $U\theta_j f_i$ converge in $L^2$ for
$i=1,2$, the Cauchy--Schwarz inequality yields
\begin{align*}
    \lim_{j\to\infty}Q(\theta_j f_1,\theta_j f_2)=Q(f_1,f_2).
\end{align*}
All the other terms without $\nabla\theta_j$ converge by dominated
convergence, since their integrands are bounded by a constant times
$\mathbf1_D\mathcal D$ with respect to $dV$.
Similarly, we can apply \textbf{Proposition~\ref{prop:11-1}} to $\chi(G)$ for any smooth
function $\chi$ supported in $[t_1,t_2]$. In fact, we have
\begin{align*}
    \|\nabla(\theta_j\chi(G))-\nabla\chi(G)\|_{L^4(D)}
    \leq \|\chi\|_\infty\|\nabla\theta_j\|_{L^4(D)}
       +\|(\theta_j-1)\chi'(G)\nabla G\|_{L^4(D)}\to0.
\end{align*}

\begin{lemma}\label{lem:12-1}
    For any $0<\epsilon<1/2$, we have
    \begin{align}\label{eqn:12-1}
        \int_{\{G\leq1\}}(p^4+U^4)G^{1/2+\epsilon}\dd V<\infty.
    \end{align}
\end{lemma}

\begin{proof}
    Let $s=-\log G$. In order to improve the exponent of $G$, let's define a measure
    $\mu$ on $[0,\infty)$ by
    \begin{align*}
        \int_{[0,\infty)} f(s)\dd\mu
          =\int_{\{G\leq1\}} f(-\log G)(p^4+U^4)G^3\dd V
                              \qquad (f\geq0).
    \end{align*}
    Let $\sigma_*=5/2-\epsilon$ and $2\leq\sigma\leq\sigma_*$. For any nonnegative
    function $\zeta\in C_c^\infty((0,\infty))$, we extend $\zeta$ by zero and take
    $\chi=\zeta(s)$ in \eqref{eqn:11-6}. Indeed, if
    $\supp\zeta\subset[a,b]\subset(0,\infty)$, then the preceding argument applies with
    $e^{-b}\leq G\leq e^{-a}$. Since $G^{3-\sigma}=G^3e^{\sigma s}$ and
    $|\nabla\chi|=p|\zeta'|$, we obtain
    \begin{align*}
        \int\zeta^4 e^{\sigma s}\dd\mu
          \leq K_{\sigma_*}\int|\zeta'|^4 e^{\sigma s}\dd\mu.
    \end{align*}
    Taking $B_o\subset\{G>1\}$ in \eqref{eqn:11-10}, we have $\int e^{2s}\dd\mu<\infty$.
    We now apply \cite[Proposition~2.3]{HLW} with power four. Let $I(\sigma)=\int
    e^{\sigma s}\dd\mu$. For a positive Borel measure on $[0,\infty)$, the hypotheses of
    this proposition are $I(2)<\infty$ and
    \begin{align*}
        \int\zeta^4 e^{\sigma s}\dd\mu
        \leq K\int (|\zeta'|^4+|\zeta''|^4)e^{\sigma s}\dd\mu
        \qquad(2\leq\sigma\leq\sigma_*).
    \end{align*}
    Here the inequality is required for all nonnegative functions
    $\zeta\in C_c^\infty((0,\infty))$, with $K$ independent of $\zeta$ and $\sigma$.
    We have proved this bound with $K=K_{\sigma_*}$ even without the term
    $|\zeta''|^4$. Then $I(\sigma)<\infty$ for all
    $2\leq\sigma\leq\sigma_*$. In particular, since $3-\sigma_*=1/2+\epsilon$, the
    inequality $I(\sigma_*)<\infty$ is precisely \eqref{eqn:12-1}.
\end{proof}

\subsection{A sharp lower bound from the Green function identity}
Since the coefficient of $p^4$ in \eqref{eqn:11-9} vanishes when $\sigma=5/2$, we
need a lower bound for the integral of $p^4$ as $\sigma$ increases to $5/2$. We are
going to show that the constant in this lower bound coincides with the one obtained
at the pole.

\begin{lemma}\label{lem:12-2}
    Let $J_*=32\sqrt{\omega_5}$. Then
    \begin{align}\label{eqn:12-2}
        \liminf_{\epsilon\downarrow0}\epsilon
              \int_{\{G<1\}} p^4 G^{1/2+\epsilon}\dd V\geq J_*.
    \end{align}
\end{lemma}

\begin{proof}
    \proofpart{Integration over all components of each level}
    For any $f\in C_c^\infty((0,\infty))$, let $H_f(t)=\int_0^t f(u)\dd u$ and choose
    $0<t_1<\inf\supp f$. Since $G\to\infty$ at $o$ and $\theta_j=1$ on $B_o$, we have
    $\theta_j H_f(G)=\int_0^\infty f$ in a neighborhood of $o$. Taking $\theta_j H_f(G)$
    as a test function in $-\Delta G=\delta_o$, we obtain
    \begin{align*}
        \int_0^\infty f(t)\dd t
        =\int_M\theta_j f(G)|\nabla G|^2\dd V
              +\int_M H_f(G)\nabla\theta_j\cdot\nabla G\dd V.
    \end{align*}
    Indeed, by \eqref{eqn:10-3} we have
    \begin{align*}
        \int_{B_\delta^M(o)}|\nabla G|\dd V=O(\delta),\qquad
        \int_{\partial B_\delta^M(o)}G\,dA=O(\delta).
    \end{align*}
    Then the classical gradient off $o$ is the weak gradient on $M$, by
    integration by parts outside $B_\delta^M(o)$ and passage to the limit.
    We may approximate the Lipschitz test function by smooth functions in
    $W^{1,2}$, keeping it unchanged on a smaller ball about $o$ and keeping
    all supports in a fixed compact neighborhood. Since the second integrand
    vanishes outside $E=\{G\geq
    t_1\}\setminus B_o$, it suffices to estimate the integral over $E$. By the estimates
    for $G$, we have
    \begin{align*}
        |E|<\infty,\qquad
        \int_E|\nabla G|^4\dd V
          =\int_Ep^4G^4\dd V\leq(\sup_E G)^3\int_Ep^4G\dd V<\infty.
    \end{align*}
    By H\"older's inequality with exponents $2,4,4$, the absolute value of the second
    integral is bounded by
    \begin{align*}
        \|H_f\|_\infty |E|^{1/2}
                 \|\nabla G\|_{L^4(E)}\|\nabla\theta_j\|_{L^4(E)}
           \longrightarrow0.
    \end{align*}
    Since $f$ has compact support in $(0,\infty)$, by the estimates at the beginning of
    this section the first integral converges. Letting $j\to\infty$, we obtain
    \begin{align*}
        \int_M f(G)|\nabla G|^2\,dV=\int_0^\infty f(t)\dd t.
    \end{align*}
    That is, the image of the measure $|\nabla G|^2dV$ under $G$ is Lebesgue measure on
    $(0,\infty)$. Indeed, both measures are finite on compact intervals and agree on
    smooth functions with compact support. Consequently, the above identity holds for
    any nonnegative Borel function $f$, even if its support approaches zero.

    \proofpart{Application of the Cauchy--Schwarz inequality}
    For any $0<\epsilon<1/2$, let $f(t)=\epsilon t^{-1+\epsilon}\mathbf1_{(0,1)}(t)$.
    Since $\int_0^1 f(t)\dd t=1$ and $|\nabla G|^2=p^2G^2$, by the preceding identity
    and the Cauchy--Schwarz inequality, we have
    \begin{align*}
        1&=\epsilon\int_{\{G<1\}} p^2G^{1+\epsilon}\dd V,\\
        1&\leq\left(\epsilon\int_{\{G<1\}}p^4G^{1/2+\epsilon}\dd V\right)
             \left(\epsilon\int_{\{G<1\}}G^{3/2+\epsilon}\dd V\right).
    \end{align*}
    By \textbf{Lemma~\ref{lem:12-1}}, the first factor is finite. Integrating with respect to $t$
    and using \eqref{eqn:10-1}, we estimate the second factor as follows.
    \begin{align*}
        \epsilon\int_{\{G<1\}} G^{3/2+\epsilon}\dd V
        &\leq\epsilon(3/2+\epsilon)
                    \int_0^1 t^{1/2+\epsilon}|\{G>t\}|\dd t\\
        &\leq\epsilon(3/2+\epsilon)C_6\int_0^1 t^{-1+\epsilon}\dd t
          =(3/2+\epsilon)C_6 .
    \end{align*}
    Then the first factor is bounded below by $1/[(3/2+\epsilon)C_6]$. Letting
    $\epsilon\downarrow0$, we obtain the desired lower bound
    $2/(3C_6)=32\sqrt{\omega_5}$.
\end{proof}

\subsection{Comparison of the two integrals}

\begin{proof}[Proof of \textbf{Theorem~\ref{thm:1-2}}]
    In the remainder of this section, let's define
    \begin{align*}
        \sigma=5/2,\qquad dm=\sqrt G\,dV,\qquad
        H=U^2p^2+U^4,\qquad \kappa=10^{-8}.
    \end{align*}
    In terms of the variable $s=-\log G$, the limits $G\to0$ and $G\to\infty$ correspond
    to $s\to\infty$ and $s\to-\infty$, respectively. We estimate the two contributions
    separately.

    \proofpart{The inequality on a finite interval}
    Let $\psi\in C_c^\infty(\R)$ and $v=\psi^2$. In the following, the prime denotes
    differentiation with respect to $s$, and we write $v$ for $v(-\log G)$. By the
    argument at the beginning of this section, we may take both $v$ and $v'$ as test
    functions in \eqref{eqn:11-4}. Since $\nabla v=-v'l$ and $\nabla v'=-v''l$, we have
    \begin{align*}
        I_4(v')=\tfrac12\int p^4v''\,dm,\qquad
        I_7(v')=\tfrac12\int U^2p^2v''\,dm.
    \end{align*}
    Since $2\sigma/5-1/2=1/2$ and
    $(\sigma-2)/2=\alpha/2=1/4$, we find
    \begin{align*}
        I_2(v)&=I_4(v')+\tfrac12\int p^4v'\,dm
                      =\tfrac12\int p^4(v''+v')\,dm,\\
        I_6(v)&=-I_7(v')=-\tfrac12\int U^2p^2 v''\,dm,\\
        R_5&=\int U^2p^2\big((\psi')^2-\tfrac12\psi\psi'\big)\,dm .
    \end{align*}
    The last line uses \eqref{eqn:11-5}. The remaining terms in
    \eqref{eqn:11-9} satisfy
    \begin{align*}
        I_3(v)&=\int (|Al|^2-U^2p^2/2)v'\,dm,\qquad
        I_7(v)=\tfrac12\int U^2p^2v'\,dm,\\
        I_{9+j}(v)&=\int W_j(l,l)v'\,dm\qquad(1\leq j\leq3).
    \end{align*}
    Since $|Al|^2\leq U^2p^2$ and $|W_j|\leq K U^2$, each of these integrals
    is bounded in absolute value by $K\int U^2p^2|v'|\,dm$.
    Integrating \eqref{eqn:11-9} with respect to $v\,dm$ and using $I_5\leq R_5$ and
    $v''=2(\psi')^2+2\psi\psi''$, we obtain
    \begin{equation}\label{eqn:12-3}
        \begin{aligned}
        \kappa\int H\psi^2\,dm
         &\leq \tfrac12\int p^4(v''+v')\,dm\\
         &\quad+K\int H\big(|\psi\psi'|+|\psi'|^2+|\psi\psi''|\big)\,dm .
        \end{aligned}
    \end{equation}
    Here $K$ is independent of the interval containing $\supp\psi$.
    Indeed, after taking $j\to\infty$ in the spatial cutoffs, only the
    numerical coefficients of \eqref{eqn:11-9} and the bounds for $W_j$
    enter this estimate. This is the form of \cite[(7.4)]{HLW} that we need
    when the inverse image of the interval is noncompact.

    \proofpart{The contribution from small values of the Green function}
    Let $\eta$ be a smooth nondecreasing function satisfying $0\leq\eta\leq1$, $\eta=0$
    on $(-\infty,0]$ and $\eta=1$ on $[1,\infty)$.
    For $B,L>2$, the functions $b$ and $\psi$ are defined by
    \begin{align*}
        b(s)=s\eta(s+1),\qquad
        \psi(s)=\eta(s+B)\eta(L+1-s)e^{-\epsilon b(s)/2}.
    \end{align*}
    If $0\leq s\leq L$, then $\psi(s)=e^{-\epsilon s/2}$ and
    \begin{align*}
        v''+v'&=-\epsilon(1-\epsilon)e^{-\epsilon s},\\
        |\psi\psi'|+|\psi'|^2+|\psi\psi''|
           &=(\epsilon/2+\epsilon^2/2)e^{-\epsilon s}.
    \end{align*}
    We choose $0<\epsilon<1/2$ sufficiently small such that
    $K(\epsilon+\epsilon^2)\leq\kappa$. Then on $[0,L]$ the second integral on the
    right-hand side is at most one half of the integral on the left-hand side. Moving
    the negative term to the left-hand side, we obtain a positive integral involving
    $p^4$.
    For $L\leq s\leq L+1$, we have
    \begin{align*}
        |\psi|+|\psi'|+|\psi''|
        &\leq K e^{-\epsilon s/2},\qquad
        |v'|+|v''|\leq K e^{-\epsilon s}.
    \end{align*}
    Since $2H\leq p^4+3U^4$ and $e^{-\epsilon s}=G^\epsilon$, the absolute
    values of the integrals on this interval are bounded by
    \begin{align*}
        K\int_{\{s\geq L\}}(p^4+U^4)G^{1/2+\epsilon}\dd V
                           \longrightarrow0
    \end{align*}
    as $L\to\infty$ for fixed $\epsilon$, by \eqref{eqn:12-1}.
    On $[-1,0]$ both derivatives of the exponential are $O(\epsilon)$,
    uniformly in $B,L$, because $b,b',b''$ are bounded there.
    The error from this interval is at most
    \begin{align*}
        K\epsilon\int_{\{1\leq G\leq \exp(1)\}}(p^4+U^4)\sqrt G\,dV
        \leq K'\epsilon
    \end{align*}
    by the band estimate. On $[-B+1,-1]$ the test is constant.

    \proofpart{The cutoff near the pole}
    By \textbf{Lemma~\ref{lem:10-1}}, $\{-B\leq s\leq-B+1\}$ shrinks to $o$.
    By \eqref{eqn:10-3}, in normal polar coordinates with
    $\rho=\dist_M(\cdot,o)$ we have
    \begin{align*}
        s&=4\log\rho+\log(4\omega_5)+O(\rho^2),\\
        \partial_\rho s&=\tfrac4\rho(1+O(\rho^2)),\qquad
        p=\tfrac4\rho(1+O(\rho^2)),\\
        dV&=\rho^5(1+O(\rho^2))\dd\rho\,d\theta,\qquad
        \sqrt G=\frac{\rho^{-2}}{\sqrt{4\omega_5}}(1+O(\rho^2)).
    \end{align*}
    Here we used $g_{ij}=\delta_{ij}+O(\rho^2)$ in normal coordinates to compute the
    volume element. Since $U$ is bounded near $o$, we have
    $H\,dm=O(\rho)\dd\rho\,d\theta$. Then the integrals involving $H$ on this interval
    tend to zero as $B\to\infty$.
    Let $F$ be a continuous function supported in $[0,1]$. Since $\partial_\rho s>0$ for
    all sufficiently small $\rho$, uniformly in $\theta$, we may make the change of
    variables $t=s+B$ along each ray. For $0\leq t\leq1$, we have
    \begin{align*}
        \rho=O(e^{-B/4}),\qquad
        p^4\,dm=\frac{4^4}{\sqrt{4\omega_5}}
                  (1+O(\rho^2))\frac{d\rho}{\rho}\,d\theta
          =\frac{4^3}{\sqrt{4\omega_5}}(1+O(e^{-B/2}))\,dt\,d\theta.
    \end{align*}
    It follows that
    \begin{align*}
        \lim_{B\to\infty}\int p^4 F(s+B)\,dm
          =\frac{4^4\omega_5}{4\sqrt{4\omega_5}}\int_0^1 F(t)\dd t
          =J_*\int_0^1 F(t)\dd t.
    \end{align*}
    On $[-B,-B+1]$ we have $v''+v'=F(s+B)$, where $F=(\eta^2)''+(\eta^2)'$. Since $\eta$
    is smooth and constant on each of $(-\infty,0]$ and $[1,\infty)$, we obtain
    \begin{align*}
        \int_0^1 F(t)\dd t
           =\big[(\eta^2)'(t)+\eta(t)^2\big]_{t=0}^{t=1}=1.
    \end{align*}

    \proofpart{Equality of the two constants}
    We now combine the estimates before letting the parameters tend to their
    limits. On the interval near the pole, the error in replacing
    $\int p^4 F(s+B)\,dm$ by $J_*$ is $O(e^{-B/2})$. The same bound holds for the terms involving $H$, since
    $\int_0^{K e^{-B/4}}\rho\dd\rho=O(e^{-B/2})$. Then \eqref{eqn:12-3} yields
    \begin{align*}
        &\frac\kappa2\int_M H\psi^2\,dm+
          \frac{\epsilon(1-\epsilon)}2
             \int_{\{0<s<L\}} p^4 G^{1/2+\epsilon}\dd V\\
        &\qquad\leq\frac{J_*}2+K\epsilon+K e^{-B/2}
                    +K\int_{\{s\geq L\}}(p^4+U^4)G^{1/2+\epsilon}\dd V .
    \end{align*}
    For fixed $\epsilon$, the last integral tends to zero independently of $B$.
    Letting first $L\to\infty$ and then $B\to\infty$, by Fatou's lemma we have
    \begin{align*}
        \frac\kappa2\int H e^{-\epsilon b(s)}\,dm
        +\frac{\epsilon(1-\epsilon)}2
              \int_{\{G<1\}}p^4G^{1/2+\epsilon}\dd V
              \leq \frac{J_*}2+K\epsilon.
    \end{align*}
    By \textbf{Lemma~\ref{lem:12-2}}, the lower limit of the second term on the left-hand side is
    at least $J_*/2$ as $\epsilon\downarrow0$. Since this is exactly the constant on the
    right-hand side, applying Fatou's lemma once more, we obtain
    \begin{align*}
        \frac\kappa2\int_M (U^2p^2+U^4)\sqrt G\dd V\leq0.
    \end{align*}
    Since $G>0$ and $A$ is continuous, we conclude that $U=|A|\equiv0$ on $M$. This
    completes the proof.
\end{proof}

\section{Compactness and stability of the central levels}\label{sec:13}

In this section, we return to the classical stable solutions in $\R^7$. We are going
to show that, after rescaling and passing to a subsequence, a branch of the
zero level set converges locally to a stable minimal immersion. Two points on the same level may be very close in $\R^7$, even
though every path on the level joining them is long. For this reason, we first study
convergence with respect to a rescaled intrinsic distance.

\subsection{Compactness of one branch}

Let $u_j$ be a classical stable solution as in \textbf{Theorem~\ref{thm:1-1}}, and let $C_j$
be a connected component of its active set with $\partial C_j\ne\varnothing$. In the
coordinates $Y=(x-z_j)/L_j$, where $L_j\to\infty$, the central level is defined by
\begin{align*}
    \Sigma_j=\{Y:z_j+L_jY\in C_j,\ u_j(z_j+L_jY)=0\}.
\end{align*}
Let $\Omega_j$ be an open subset of $\R^7$ and $\rho_j$ be a positive $1$-Lipschitz
function in $\Omega_j$ vanishing on $\partial\Omega_j$. Assume that $\Sigma_j$ is
regular in $\Omega_j$. We choose the base point $o_j$ and the connected component
$M_j$ as follows.
\begin{align*}
    o_j\in\Sigma_j\cap\Omega_j,\quad |o_j|\leq K,\quad
    K^{-1}\leq\rho_j(o_j)\leq K,\quad
    M_j=\textnormal{the component of }\Sigma_j\cap\Omega_j\textnormal{ through }o_j.
\end{align*}
Let $g_j$ be the induced metric on $M_j$. We first observe that
$\Sigma_j\cap\Omega_j$ is relatively closed in $\Omega_j$. Indeed, if a sequence of
points of this level converges to a point of $\Omega_j$, then the value of the
rescaled solution at the limit point is zero. Since a sufficiently small ball about
this point is contained in the active set and meets the chosen component, the entire
ball belongs to that component. Consequently, the limit point belongs to the same
central level. Since a connected component is relatively closed in the level, $M_j$
is also relatively closed in $\Omega_j$.

\begin{lemma}\label{lem:13-1}
    Assume that for each $Y\in M_j$, a neighborhood of $Y$ in $M_j$ is a graph over the
    tangent disk of radius $c\rho_j(Y)$, where $c>0$ is independent of $Y$ and $j$.
    Assume also that all derivatives of the graph are uniformly bounded after dividing
    lengths by $\rho_j(Y)$. Then there exist smooth functions $\widetilde\rho_j$
    comparable to $\rho_j$ such that the metrics $\widehat g_j=\widetilde\rho_j^{-2}g_j$
    are complete.
    Moreover, after passing to a subsequence, $(M_j,o_j,\widehat g_j)$ converges to a
    complete connected pointed manifold $(M,o,\widehat g)$. On compact subsets of $M$
    there exist embeddings into $M_j$ under which the metrics, the inclusion maps, the
    functions $\widetilde\rho_j$ and the unit normals converge smoothly. The limits
    satisfy
    \begin{align*}
        \iota^*g_{\mathrm{eucl}}=\widetilde\rho^{\,2}\widehat g,\qquad
        \widetilde\rho>0,\qquad |N|=1,\qquad N\perp d\iota(TM).
    \end{align*}
    In particular, $\iota$ is a two-sided immersion without boundary.
\end{lemma}

\begin{proof}
    \proofpart{A smooth approximation of the scale function}
    We first extend $\rho_j$ by zero outside $\Omega_j$. Since $\rho_j$ vanishes on
    $\partial\Omega_j$, by considering the first point at which a line segment leaves
    $\Omega_j$, we see that the extension is still $1$-Lipschitz. Let
    $E_j=\{(Z,\rho_j(Z)):Z\in\R^7\}$ be its closed graph in $\R^8$, and let
    $d_j^*(Y)=\dist((Y,0),E_j)$. Then
    \begin{align*}
        \rho_j(Y)&\leq |Y-Z|+\rho_j(Z)
               \leq\sqrt2\big(|Y-Z|^2+\rho_j(Z)^2\big)^{1/2},\\
        \rho_j(Y)/\sqrt2&\leq d_j^*(Y)\leq\rho_j(Y).
    \end{align*}
    The upper bound follows by taking $Z=Y$. Let $\widetilde\rho_j(Y)$ be the value at
    $(Y,0)$ of Stein's regularized distance to $E_j$. By \cite[Chapter~VI,
    Theorem~2]{St} and the above inequalities, $\widetilde\rho_j$ is smooth in
    $\Omega_j$ and satisfies
    \begin{align}\label{eqn:13-1}
        K^{-1}\rho_j\leq\widetilde\rho_j\leq K\rho_j,\qquad
        |D^m\widetilde\rho_j|\leq K_m\rho_j^{1-m}.
    \end{align}

    \proofpart{Completeness after rescaling}
    If $ds$ and $d\widehat s$ denote the two length elements, then
    along any rectifiable path
    \begin{align*}
        |d\log\rho_j|\leq ds/\rho_j\leq K\,d\widehat s,\qquad
        ds\leq K\rho_j\,d\widehat s.
    \end{align*}
    If a path of $\widehat g_j$-length at most $B$ starts at
    $P$, then by integration we have, for each point $Q$ on the path,
    \begin{equation}\label{eqn:13-2}
        \begin{aligned}
        e^{-KB}\rho_j(P)&\leq\rho_j(Q)\leq e^{KB}\rho_j(P),\\
        |Q-P|&\leq\int ds\leq K B e^{KB}\rho_j(P).
        \end{aligned}
    \end{equation}
    Consequently, on any ball of fixed radius about $o_j$, the functions $\rho_j$ are
    uniformly bounded from above and below by positive constants, and the images of
    these balls lie in a bounded subset of $\R^7$.

    We now prove that $\widehat g_j$ is complete. For fixed $j$, let $\{P_k\}$ be a
    Cauchy sequence with respect to $\widehat g_j$. Then all the points $P_k$ lie in a
    ball of finite radius about $o_j$. Applying \eqref{eqn:13-2} to short paths joining
    $P_k$ and $P_m$, we see that $\{P_k\}$ is also a Cauchy sequence in $\R^7$. Since
    $\rho_j(P_k)$ is bounded away from zero, the limit of $\{P_k\}$ lies in $\Omega_j$, and
    hence in $M_j$ by relative closedness. In a regular level chart about this point,
    $P_k$ converges to it with respect to $\widehat g_j$. This proves the completeness
    of $\widehat g_j$.

    \proofpart{Uniform estimates in local coordinates}
    For $P\in M_j$, let $r=\rho_j(P)$ and choose an orthonormal frame $E\colon\R^6\to T_PM_j$.
    With $p(P)=\nabla u_j(z_j+L_jP)$ and $N_P=p(P)/|p(P)|$, we write the graph as
    \begin{align*}
        \Phi(\xi)=P+r(E\xi+f(\xi)N_P),\quad |\xi|<c,
           \quad f(0)=0,\quad Df(0)=0.
    \end{align*}
    By taking $c>0$ sufficiently small, independently of $P$ and $j$, we may assume that
    $|\Phi(\xi)-P|\leq r/2$. Since $\rho_j$ is $1$-Lipschitz, we have
    $r/2\leq\rho_j(\Phi)\leq3r/2$. Moreover,
    \begin{align*}
        \Phi^*\widehat g_j
          =\frac{r^2}{\widetilde\rho_j(\Phi)^2}
                                   (I+Df\otimes Df).
    \end{align*}
    By \eqref{eqn:13-1} and the graph bounds this matrix has
    bounded derivatives of all orders and satisfies
    $\kappa^2 I\leq\Phi^*\widehat g_j\leq K^2I$, uniformly.
    For example $D(\widetilde\rho_j(\Phi)/r)
                    =D\widetilde\rho_j(\Phi)D\Phi/r=O(1)$.

    \proofpart{Application of the pointed compactness theorem}
    We restrict each chart to $|\xi|<c/2$. Since the chart extends to $|\xi|<c$, the
    image of the closed disk of radius $c/2$ is compact. If a path on $M_j$ starting at
    the center leaves the open image, then it must meet the image of $|\xi|=c/2$. By the
    lower bound for the metric, its $\widehat g_j$-length is at least $\kappa c/2$.
    Consequently, the image of the chart contains the intrinsic ball of radius $\kappa
    c/4$ about its center.

    Denote two overlapping charts by $\Phi_P,\Phi_Q$, their scales
    by $r_P,r_Q$, and the tangent frame at $Q$ by $E_Q$.
    At a common point the scale lies between $r_P/2$ and $3r_P/2$,
    and likewise for $r_Q$. Hence
    \begin{align*}
        \tfrac13\leq r_P/r_Q\leq3,\qquad
        \Phi_Q^{-1}\circ\Phi_P(\xi)=r_Q^{-1}E_Q^t\big(\Phi_P(\xi)-Q\big).
    \end{align*}
    The image has norm at most $c/2$. Every derivative of order
    $m\geq1$ has norm at most $K_m r_P/r_Q\leq3K_m$.
    The metric bounds above control both chart differentials. Derivative
    bounds of order $k+1$ imply Lipschitz bounds through order $k$
    on each parameter disk by integration on segments.

    We now verify the hypotheses of Petersen's pointed compactness theorem in the form
    stated in \cite[Section~5.1, Theorem~5.2]{Le}. In the notation of that theorem, let
    $r=c/2$. For each $k$, we choose $Q$ sufficiently large such that $e^{-Q}r/10<\kappa
    c/4$ and the estimates for the chart differentials, the metric entries through order
    $k+1$ and the transition functions through order $k+2$ satisfy the four bounds
    there. By the preceding computations, we may choose $Q=Q(k)$ independently of $j$.
    Applying the theorem for each $k$ and using the diagonal argument described before
    Section~5.1 of the same reference, we obtain a complete connected pointed limit
    $(M,o,\widehat g)$ and embeddings $I_j$ on an exhaustion of $M$ such that
    \begin{align*}
        I_j(o)=o_j,\qquad I_j^*\widehat g_j\longrightarrow\widehat g
                                \quad\textnormal{smoothly on compact sets}.
    \end{align*}
    In particular every fixed compact set is eventually in the domain
    of $I_j$.

    \proofpart{Convergence of the immersions and their unit normals}
    Let $\iota_j$ be the inclusion map and $N_j=p/g$ be the unit normal. By
    \eqref{eqn:13-2}, on any fixed ball about the base point, $\rho_j$ is bounded above
    and away from zero and $|\iota_j|$ is bounded. In each graph chart we consider the
    maps
    \begin{align*}
        \iota_j\circ\Phi=\Phi,\qquad
        N_j\circ\Phi=\frac{N_P-E Df}{\sqrt{1+|Df|^2}},\qquad
        \widetilde\rho_j\circ\Phi.
    \end{align*}
    Their derivatives of every order are bounded, by the graph bounds
    and \eqref{eqn:13-1}. The same holds for their covariant
    derivatives in $\widehat g_j$. For example for a scalar component
    $w$, $\nabla^2_{ab}w=\partial_{ab}w-\Gamma^d_{ab}\partial_d w$,
    and the Christoffel symbols and their derivatives are bounded by
    the metric bounds.

    Let $K_0$ be any compact subset of $M$, and choose $B>0$ such that $K_0\subset
    B_{\widehat g}(o,B)$. Since $\widehat g$ is complete, by the Hopf--Rinow theorem the
    closed ball is compact. For any point of the ball, there exists a minimizing
    geodesic $\gamma$ joining $o$ to this point and lying in the ball. Since
    $I_j^*\widehat g_j\leq4\widehat g$ on the closed ball for all sufficiently large
    $j$, we have
    \begin{align*}
        L_{\widehat g_j}(I_j\gamma)
            =L_{I_j^*\widehat g_j}(\gamma)\leq2L_{\widehat g}(\gamma)
            \leq 2B.
    \end{align*}
    Then all the images lie in a fixed pointed ball. Covariant
    derivatives of the pulled-back functions for $I_j^*\widehat g_j$
    are the pullbacks of their $\widehat g_j$ derivatives. In fixed local
    coordinates, the formula for $\nabla^2w$ and its successive
    derivatives yield bounds on ordinary derivatives of every order.
    By the Arzelà--Ascoli theorem and a diagonal argument, there exists a subsequence
    converging smoothly to $\iota,N,\widetilde\rho$, respectively. To identify the
    limits, we use the identities
    \begin{align*}
        (\iota_j I_j)^*g_{\rm eucl}
           =(\widetilde\rho_j\circ I_j)^2 I_j^*\widehat g_j,\qquad
        |N_j|=1,\qquad N_j\cdot d\iota_j=0.
    \end{align*}
    Letting $j\to\infty$ in the first equality, since $\widetilde\rho>0$, we see that
    $d\iota$ has rank six. By the last two equalities, $N$ is a globally defined unit
    normal along $\iota$. This completes the proof.
\end{proof}

\subsection{Minimality and stability of the limiting immersion}

\begin{lemma}\label{lem:13-2}
    Under the assumptions of \textbf{Lemma~\ref{lem:13-1}}, suppose that on each ball of fixed
    radius about $o_j$ in $(M_j,\widehat g_j)$, \textbf{Lemma~\ref{lem:9-1}} applies at physical
    scales comparable to $L_j$, with uniform constants on that ball for all sufficiently
    large $j$. Then the limiting immersion is minimal and its second fundamental form
    $A$ satisfies
    \begin{align}\label{eqn:13-3}
        \int_M |A|^2\phi^2\leq\int_M|\nabla_M\phi|^2
    \end{align}
    for all $\phi\in C^\infty_c(M)$, in the induced metric.
\end{lemma}

\begin{proof}
    \proofpart{Minimality and the choice of a test function}
    We first prove that the limiting immersion is minimal. Let $l$ be the local physical
    scale in \textbf{Lemma~\ref{lem:9-1}} at a point of a ball of fixed radius $B$ about $o_j$.
    Then $c_B L_j\leq l\leq C_B L_j$. By \eqref{eqn:9-2}, the mean curvature $H^{(l)}$
    in the coordinates divided by $l$ is $O(l^{-2})$. Consequently, in the coordinates
    divided by $L_j$, we have
    \begin{align*}
        H^{(L_j)}=(L_j/l)H^{(l)}=O_B(L_j^{-2}).
    \end{align*}
    Since the pulled-back immersions and unit normals converge smoothly, letting
    $j\to\infty$, we have $\tr A=0$.
    To prove the stability inequality, let $\phi\in C_c^\infty(M)$. We choose open
    subsets $O_1,O_2$ such that $\supp\phi\subset O_1\Subset O_2\Subset M$. For all
    sufficiently large $j$, the embeddings $I_j$ are defined on a neighborhood of
    $\overline O_2$. In this proof we use the induced metrics $g_j$ and $g_M$. The
    function $\phi_j$ on the central level is defined by $\phi_j(I_j(x))=\phi(x)$ for
    $x\in O_2$ and $\phi_j=0$ outside $I_j(O_2)$.

    In the rescaled coordinates $Y$ with center $z_j$, let's define
    \begin{align*}
        \varepsilon_j=L_j^{-1},\qquad
        U_j(Y)=L_j^{-1}u_j(z_j+L_jY),\qquad
                 p=\nabla_Y U_j,\quad g=|p|.
    \end{align*}
    The sets $I_j(\overline O_2)$ lie in a fixed pointed ball by the
    preceding proof. At $P\in I_j(\overline O_2)$, let
    $x_P=z_j+L_jP$ and $V_{j,l}(\xi)=l^{-1}u_j(x_P+l\xi)$.
    For $k\geq1$, the change of scale yields
    \begin{align*}
       U_j(P+Y)&=\frac{l}{L_j}V_{j,l}\left(\frac{L_j}lY\right),\\
       D^k U_j(P+Y)&=\left(\frac{L_j}l\right)^{k-1}
                          D^k V_{j,l}\left(\frac{L_j}lY\right).
    \end{align*}
    The curve joining the two walls through $x_P$ has physical length
    at most four. In the coordinates $\xi$ its displacement is at most
    $4/l<c(K)/2$ for all sufficiently large $j$. It stays in the
    graph of \textbf{Lemma~\ref{lem:9-1}} by local uniqueness and
    continuation up to both walls. Since $l/L_j$ is bounded above
    and away from zero, on the union of these curves we have
    \begin{align*}
        g=1+O(\varepsilon_j),\qquad
                        |D_Y^2U_j|+|D_Y^3U_j|\leq K.
    \end{align*}

    \proofpart{Extension of the test function to both walls}
    For any $P\in I_j(O_2)$, let $\Phi_j(P,s)$ be the solution of the following initial
    value problem.
    \begin{align*}
        \partial_s\Phi_j(P,s)=V_j(\Phi_j(P,s)),\qquad
             V_j=p/g^2,\quad \Phi_j(P,0)=P,\quad |s|\leq\varepsilon_j.
    \end{align*}
    Since $p\cdot V_j=1$ and $U_j(P)=0$, we have $U_j(\Phi_j(P,s))=s$. If
    $\Phi_j(P,s)=\Phi_j(Q,t)$, then $s=t$. By the uniqueness of solutions of the
    ordinary differential equation from time $s$ to time $0$, we have $P=Q$. For any fixed $s$ the flow
    has an inverse on its image. At either wall we may use a smooth local extension of
    the one-sided velocity field to apply the same result. Since $p\cdot V_j=1$, the
    vector $V_j$ is transverse to each level. Consequently, the product parametrization
    is nonsingular up to both walls. The extension $\varphi_j$ is defined by
    \begin{align*}
        \varphi_j(\Phi_j(P,s))=\phi_j(P).
    \end{align*}
    Outside the tube we extend $\varphi_j$ by zero in the closed active component. To
    verify that this is an admissible test function, let's define
    \begin{align*}
        K_j=\Phi_j(I_j(\overline O_1)\times[-\varepsilon_j,\varepsilon_j]),
        \qquad
        T_j=\Phi_j(I_j(O_2)\times[-\varepsilon_j,\varepsilon_j]).
    \end{align*}
    Since $K_j\subset T_j$ is compact and $T_j$ is relatively open in the closed active
    component by the one-sided inverse function theorem at each wall, the distance from
    $K_j$ to the relative complement of $T_j$ is positive for each $j$. On $T_j$,
    $\varphi_j$ is smooth up to both walls and vanishes outside $K_j$. Covering $K_j$ by
    finitely many interior or one-sided coordinate balls, we obtain a Lipschitz bound
    for pairs of points whose distance is less than some $\delta>0$. If the distance is
    at least $\delta$, then the Lipschitz quotient is bounded by
    $2\|\phi\|_\infty/\delta$. Consequently, $\varphi_j$ is an admissible test function
    for each $j$. We need no uniform bound on the Lipschitz constant or on the distance
    to the other sheets.

    \proofpart{Differentiation of the flow}
    The derivative of the velocity is
    \begin{align*}
        D_Y V_j=g^{-2}D^2_YU_j-2g^{-4}p\otimes(D^2_YU_j p),
        \qquad \|D_YV_j\|\leq3g^{-2}|D^2_YU_j|\leq K.
    \end{align*}
    For any vector $v$ tangent to the central level at $P$, let
    $J_v(s)=D_P\Phi_j(P,s)[v]$. Differentiating with respect to $P$, we have
    \begin{align*}
        J_v'=D_YV_j(\Phi_j)J_v,\qquad J_v(0)=v.
    \end{align*}
    By Gronwall's inequality and integration, we obtain
    \begin{align*}
        |J_v(s)|\leq e^{K|s|}|v|,\qquad
                    |J_v(s)-v|\leq(e^{K|s|}-1)|v|\leq K' \varepsilon_j |v|.
    \end{align*}
    Also $p\cdot J_v(s)=0$, by differentiating $U_j(\Phi_j(P,s))=s$
    in $P$. In local coordinates $a,b$ on the central level, the metric coefficients are defined by
    $(g_{j,s})_{ab}=\partial_a\Phi_j\cdot\partial_b\Phi_j$.
    The full metric of the tube, its volume and the gradient are
    \begin{align*}
        (D\Phi_j)^tD\Phi_j
             &=\begin{pmatrix}g_{j,s}&0\\0&g^{-2}\end{pmatrix},
             &g_{j,s}&=g_j+O(\varepsilon_j),\\
        dY&=J_{j,s}\dd A_j\dd s,
             &J_{j,s}&=g^{-1}\sqrt{\det g_{j,s}/\det g_j}
                          =1+O(\varepsilon_j),\\
        |\nabla_Y\varphi_j|^2
             &=g_{j,s}^{ab}\partial_a\phi_j\,\partial_b\phi_j,
             &\partial_s(\varphi_j\circ\Phi_j)&=0 .
    \end{align*}
    The metric error is measured in a $g_j$-orthonormal frame.
    Indeed, if $v_a$ is such a frame and $E_a=J_{v_a}-v_a$, then
    \begin{align*}
        (g_{j,s})_{ab}-\delta_{ab}
           =E_a\cdot v_b+v_a\cdot E_b+E_a\cdot E_b=O(\varepsilon_j).
    \end{align*}
    Since $J_{v_a}\cdot V_j=g^{-2}J_{v_a}\cdot p=0$, all the mixed coefficients of the
    metric vanish. Moreover, by the definition of $\varphi_j$, we have
    $\partial_s(\varphi_j\circ\Phi_j)=0$. This explains why only tangential derivatives
    occur in the formula for the gradient.

    \proofpart{The curvature term}
    Taking $u=U_j$ in \eqref{eqn:2-3} and choosing an orthonormal tangent frame on the
    level $U_j=s$ with unit normal $N=p/g$, we have
    \begin{align*}
        D_Y^2U_j(v,w)=-g A_{j,s}(v,w),\qquad
        |D_Y^2U_j|^2-|\nabla_Y g|^2
           =g^2|A_{j,s}|^2+|\nabla_{\rm tan}g|^2
    \end{align*}
    for tangent vectors $v,w$.

    \proofpart{Averaging the stability inequality}
    We now apply the geometric inequality in \eqref{eqn:2-1} to the function
    $x\mapsto\varphi_j((x-z_j)/L_j)$. By the change of variables $x=z_j+L_jY$, we have
    \begin{align*}
        (h^2-|\nabla_xg|^2)\dd x
               &=L_j^5\big(|D^2_Y U_j|^2-|\nabla_Yg|^2\big)\dd Y,\\
        g^2|\nabla_x\varphi_j((x-z_j)/L_j)|^2\dd x
               &=L_j^5g^2|\nabla_Y\varphi_j|^2\dd Y .
    \end{align*}
    After cancelling $L_j^5$ and omitting the nonnegative term involving $|\nabla_{\rm
    tan}g|^2$, we use the above flow coordinates and divide both sides by
    $2\varepsilon_j$. Then we obtain
    \begin{align*}
        &\int_{M_j}\phi_j^2
            \frac1{2\varepsilon_j}\int_{-\varepsilon_j}^{\varepsilon_j}
              g^2|A_{j,s}|^2J_{j,s}\,ds\,dA_j\\
        &\hspace{12mm}\leq
        \int_{M_j}\frac1{2\varepsilon_j}\int_{-\varepsilon_j}^{\varepsilon_j}
              g^2 g_{j,s}^{ab}\,\partial_a\phi_j\,\partial_b\phi_j
                          J_{j,s}\,ds\,dA_j .
    \end{align*}
    Here we integrate over the image of the parametrization and extend the integrands by
    zero wherever the test function vanishes outside the patch. To pass to the limit, we
    first estimate the change of the second fundamental form along each phase curve. By
    \textbf{Lemma~\ref{lem:9-1}}, the length of the curve from $0$ to $s$ is at most
    $2\varepsilon_j$. Then
    \begin{align*}
        |D_Y^2U_j(\Phi_j(P,s))-D_Y^2U_j(P)|
                          \leq2\varepsilon_j\sup_{\rm tube}|D_Y^3 U_j|.
    \end{align*}
    Moreover $J_v(s)=v+O(\varepsilon_j)|v|$.
    In the formula
    \begin{align*}
        g\, A_{j,s}(J_v(s),J_w(s))
            =-D_Y^2U_j(\Phi_j(P,s))[J_v(s),J_w(s)]
    \end{align*}
    the right side therefore differs from the value at $s=0$
    by $O(\varepsilon_j)|v||w|$, uniformly. Also
    $g_{j,s}^{-1}=g_j^{-1}+O(\varepsilon_j)$ by the inverse matrix
    identity $B^{-1}-A^{-1}=B^{-1}(A-B)A^{-1}$. More explicitly,
    let $v_1,\ldots,v_6$ be orthonormal at $P$ in the central level.
    With respect to the basis $J_{v_a}(s)$, the matrices of the metric
    and the weighted second fundamental form are defined by
    \begin{align*}
        (G_s)_{ab}&=J_{v_a}(s)\cdot J_{v_b}(s),&
        (\mathcal B_s)_{ab}&=g A_{j,s}(J_{v_a}(s),J_{v_b}(s)).
    \end{align*}
    Since $G_s=I+O(\varepsilon_j)$, $\mathcal B_s=\mathcal B_0+O(\varepsilon_j)$
    and $|\mathcal B_0|$ is uniformly bounded, we have
    \begin{align*}
        g^2|A_{j,s}|^2
          &=\tr(G_s^{-1}\mathcal B_sG_s^{-1}\mathcal B_s)
            =\sum_{a,b=1}^6(\mathcal B_0)_{ab}^2+O(\varepsilon_j).
    \end{align*}
    After pulling the integrals back by $I_j$, since the induced central metrics and
    their second fundamental forms converge smoothly, we have, uniformly for
    $|s|\leq\varepsilon_j$ on $\supp\phi$,
    \begin{align*}
        g^2 |A_{j,s}|^2 J_{j,s}&\longrightarrow |A|^2,\\
        g^2 g_{j,s}^{ab}\partial_a\phi_j\partial_b\phi_j J_{j,s}
                               &\longrightarrow|\nabla_M\phi|^2 .
    \end{align*}
    For each of these integrands $B_j$ with limit $B$ we have
    \begin{align*}
        \left|\frac1{2\varepsilon_j}
             \int_{-\varepsilon_j}^{\varepsilon_j}B_j(x,s)\dd s-B(x)\right|
          \leq\sup_{|s|\leq\varepsilon_j}|B_j(x,s)-B(x)|.
    \end{align*}
    Since the density of the pullback of $dA_j$ with respect to $dV$ is
    $\sqrt{\det(I_j^*g_j)/\det g_M}\to1$, letting $j\to\infty$, we obtain
    \eqref{eqn:13-3}.
    We remark that $\iota$ may have self-intersections. For each fixed $j$, $I_j$ is an
    embedding and $\Phi_j$ is injective. Consequently, each point of $O_2$ occurs
    exactly once in the integrals, and the values of $\phi$ at different preimages of
    the same limit point can be prescribed independently.
\end{proof}

\subsection{A bound for the Hessian away from the marked points}

\begin{lemma}\label{lem:13-3}
    In the setting of \textbf{Section~\ref{sec:2}} there are universal $\gamma_0>0$ and
    $K$ such that, for $X=\{h\geq\gamma_0\}\subset\overline C$,
    \begin{align}\label{eqn:13-4}
        h(x)\dist(x,X)\leq K\quad(x\in\overline C),
    \end{align}
    where $X=\varnothing$ means that $h$ must vanish identically.
\end{lemma}

\begin{proof}
    \proofpart{Selection of a maximum point}
    We proceed by contradiction. If the assertion is false, then there exist
    $\gamma_j\downarrow0$, solutions with components $C_j$, points $x_j\in\overline C_j$
    and radii $r_j>0$ such that
    \begin{align*}
        h(x_j)r_j>j,\qquad
        h<\gamma_j\ \textnormal{on } B_{r_j}(x_j)\cap\overline C_j.
    \end{align*}
    Indeed, for each $j$ we consider the proposed estimate with constant $2j$ and marked
    set $\{h\geq\gamma_j\}$. If this set is nonempty and the estimate fails at $x_j$,
    then we take $r_j$ equal to half the distance from $x_j$ to this set. If it is
    empty, then we choose $x_j$ with $h(x_j)>0$ and take $r_j$ sufficiently large.

    Let $y_j$ be a maximum point of $h(y)(r_j-|y-x_j|)$ on $\overline
    B_{r_j}(x_j)\cap\overline C_j$. Since the maximum is positive, we have
    $|y_j-x_j|<r_j$. Let's define $m_j=h(y_j)$ and $b_j=(r_j-|y_j-x_j|)/2$. Then
    \begin{align*}
        0<m_j<\gamma_j,\qquad
        2m_j b_j\geq h(x_j)r_j>j.
    \end{align*}
    If $y\in\overline C_j$ and $|y-y_j|<b_j$, then by the triangle
    inequality we have $r_j-|y-x_j|>b_j$. By maximality,
    \begin{align*}
        b_j h(y)\leq h(y)(r_j-|y-x_j|)\leq2m_j b_j.
    \end{align*}
    Dividing both sides by $b_j$, we obtain $h(y)\leq2m_j$.

    \proofpart{Rescaling at the maximum point}
    Let $L_j=1/m_j$. After translating $y_j$ to the origin and dividing lengths by
    $L_j$, let's define $U_j(Y)=u_j(y_j+L_jY)/L_j$ and $\mathcal C_j=(C_j-y_j)/L_j$. By
    the preceding estimates, we have
    \begin{gather*}
        D^2U_j(Y)=m_j^{-1}D^2u_j(y_j+L_jY),\qquad
        L_j,\ m_j b_j\longrightarrow\infty,\\
        |D^2U_j(0)|=1,\qquad
        |D^2U_j|\leq2\quad\textnormal{on }\overline{\mathcal C_j}\cap B_{m_j b_j}.
    \end{gather*}
    Let $\Omega_j=B_{m_jb_j/2}$ and $\rho_j=\min(1,\dist(\cdot,\partial\Omega_j))$.
    Since $m_jb_j\to\infty$, for all sufficiently large $j$ each unit ball centered at a
    point of $\Omega_j\cap\overline{\mathcal C_j}$ is contained in $B_{m_jb_j}$. On the
    corresponding physical balls of radius $L_j$, we have $h\leq2/L_j$. Then
    \textbf{Lemma~\ref{lem:9-1}} applies on the chosen component. Following the phase curve
    through the origin, we obtain a point $o_j$ on the central level. If the origin lies
    on a wall, then we start in the inward direction. Consequently,
    $|o_j|\leq4/L_j=4m_j$ and $\rho_j(o_j)=1$ for all sufficiently large $j$.

    The central level is regular throughout $\Omega_j$ and admits graph disks with
    uniform estimates in the rescaled coordinates. At each $P$, we restrict the graph to
    a disk of radius $c\rho_j(P)$ so that it lies in $\Omega_j$. Let $f$ be the height
    over the tangent plane and $r=\rho_j(P)\leq1$. By the chain rule, we have
    \begin{align*}
        D^k_\xi\big(r^{-1}f(r\xi)\big)
                  =r^{k-1}(D^k f)(r\xi)\qquad(k\geq1).
    \end{align*}
    Since $f(0)=0$, the estimate for the height follows from that for the first
    derivative. Then all the estimates remain uniform after rescaling the smaller disks,
    and we may apply \textbf{Lemma~\ref{lem:13-1}}.

    \proofpart{The limit has nonzero curvature}
    By \eqref{eqn:13-2}, the image of each fixed pointed ball is
    contained in an ambient ball $B_{K_B}$ independent of $j$.
    Since $m_jb_j/2-K_B>1$ for all sufficiently large $j$, we
    have $\rho_j=1$ throughout this pointed ball.
    Taking limits in \eqref{eqn:13-1} shows
    $K^{-1}\leq\widetilde\rho\leq K$ on all of $M$, with the same
    constant. The induced metric $\widetilde\rho^2\widehat g$ is
    therefore complete. By \textbf{Lemma~\ref{lem:13-2}} the immersion is
    stable and minimal.

    In the scaled unit ball centered at $o_j$ we can use
    \textbf{Lemma~\ref{lem:9-1}} for large $j$. The phase curve from $o_j$
    passes through the origin by uniqueness. Its length in the rescaled
    coordinates is at most $4m_j$. Integrating $D^3U_j$ along this curve
    and using the normal derivative estimate in the same lemma, we have
    \begin{align*}
        |D^2U_j(o_j)-D^2U_j(0)|=O(m_j),\qquad
        |D^2U_j(o_j)N_j|=O(m_j),\qquad g(o_j)\to1.
    \end{align*}
    By \eqref{eqn:2-3}, the squared norm of the tangential block is
    \begin{align*}
        g(o_j)^2 |A_{j,0}(o_j)|^2
          &=|D^2U_j(o_j)|^2-2|D^2U_j(o_j)N_j|^2
                             +|D^2U_j(o_j)[N_j,N_j]|^2\\
          &=1+O(m_j).
    \end{align*}
    By smooth convergence, we obtain $|A|(o)=1$. On the other hand, by the Bernstein
    theorem for complete stable minimal hypersurfaces \cite[Theorem~1.1]{HLW}, we have
    $|A|(o)=0$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:13-1}
    Let $\gamma=\gamma_0$ be the constant in \textbf{Lemma~\ref{lem:13-3}}. Under the assumptions
    of \textbf{Proposition~\ref{prop:8-1}}, let $\{x_j\}$ be any sequence of points in $\overline
    C$ whose rescaled positions converge to $Y\notin S$. Then, after projecting to the
    central level and passing to a subsequence, we obtain by \textbf{Lemma~\ref{lem:13-1}} a
    connected two-sided stable minimal immersion
    \begin{align*}
        \iota:M^6\longrightarrow\R^7\setminus S.
    \end{align*}
    Its base point satisfies $\iota(o)=Y$.
    The immersion has no boundary and $d^{-2}g_M$ is complete, where $d=\dist(\iota,S)$
    and $g_M$ is the induced metric. Its base normal is the limit
    of the corresponding $p/g$.
\end{proposition}

\begin{proof}
    \proofpart{Selecting the physical radius}
    In the coordinates $Y=(x-z_j)/R_j$, we have
    \begin{align*}
        d_j(Y)=\dist(Y,S_j),\qquad \dist(x,X)=R_j d_j(Y).
    \end{align*}
    For $d_j(Y)>0$, the radius is defined by $L=R_jd_j(Y)/2$. If $|x'-x|<L$,
    then $\dist(x',X)\geq R_jd_j(Y)-L=L$.
    By \eqref{eqn:13-4},
    \begin{align*}
        h(x')\leq K/L\qquad(x'\in B_L(x)\cap\overline C).
    \end{align*}
    We fix $L'_0$ sufficiently large such that all the estimates of \textbf{Lemma~\ref{lem:9-1}}
    hold whenever $L>L'_0/2$. The domain and the scale function are defined by
    \begin{align*}
        \Omega_j=\{Y:d_j(Y)>L'_0/R_j\},\qquad
        \rho_j(Y)=d_j(Y)-L'_0/R_j\quad(Y\in\Omega_j).
    \end{align*}
    Since $\rho_j$ is $1$-Lipschitz and vanishes on $\partial\Omega_j$, we can restrict
    each graph of the central level to a disk of radius proportional to $\rho_j(Y)$ as
    follows. The central level of $C$ is regular in $\Omega_j$. In the $Y$-coordinates,
    the smaller disk in \textbf{Lemma~\ref{lem:9-1}} has radius
    $c_0L/R_j=c_0d_j(Y)/2$, where $c_0=3c(K)/4$. Let
    $r=\rho_j(Y)$, $D=d_j(Y)$ and let $f$ be the height of the graph
    in these coordinates. Then $|Df|\leq C_1$ and $f(0)=0$. Choose
    $0<c'<\min\{c_0/2,1/(2+2C_1)\}$. If $|\xi|<c'r$, then
    \begin{align*}
        |\xi|<c_0D/2,\qquad |(\xi,f(\xi))|
            \leq(1+C_1)|\xi|<r/2.
    \end{align*}
    Consequently, this smaller graph lies inside $\Omega_j$. Moreover, we have
    \begin{align*}
        |D^k_\xi(r^{-1}f(r\xi))|
           \leq C_k r^{k-1}D^{1-k}
           = C_k(r/D)^{k-1}\leq C_k\qquad (k\geq1).
    \end{align*}
    This verifies the graph hypothesis of \textbf{Lemma~\ref{lem:13-1}}
    even where $r/D$ is small.

    \proofpart{The base point and completeness}
    For the chosen rescaled points $Y_j\to Y\notin S$, we have
    $d_j(Y_j)\to d_S(Y):=\dist(Y,S)>0$ by
    \textbf{Proposition~\ref{prop:8-1}}. Projection to the central
    point $o_j$ has scaled length at most $4/R_j$. In particular
    \begin{align*}
        |o_j-Y_j|\leq4/R_j,\qquad
               |\rho_j(o_j)-d_j(Y_j)|\leq(4+L'_0)/R_j.
    \end{align*}
    Along this physical curve the change of $p$ is at most
    $4K/L=8K/(R_j d_j(Y_j))$. Indeed the curve has length at most
    four and stays in $B_L(x)$ for large $j$. For $N=p/g$,
    \begin{align*}
        D_xN=g^{-1}(I-N\otimes N)D_x^2u,\qquad
        |N(z_j+R_j o_j)-N(z_j+R_jY_j)|\leq 8K/L=o(1).
    \end{align*}
    We now apply \textbf{Lemma~\ref{lem:13-1}}. By the pointed convergence, we have
    $\iota(o)=\lim_j o_j=Y$. The above estimate for the unit
    normal implies that the normal at $o$ is the limit of the original normals along the
    chosen subsequence.
    By \eqref{eqn:13-2}, on each fixed ball about the
    base point, we have
    \begin{align*}
        0<c_B\leq d_j\leq C_B,\qquad
          c_B R_j/2\leq L\leq C_B R_j/2.
    \end{align*}
    Then by \textbf{Lemma~\ref{lem:13-2}} with scale $R_j$, the limiting immersion is stable and
    minimal. To pass to the limit in \eqref{eqn:13-1}, we use the locally uniform
    convergence of the ambient distance functions and the inclusion maps. Indeed, let
    $X_j=\iota_j\circ I_j$. Then on each compact subset of $M$ we have uniformly
    \begin{align*}
        |\rho_j(X_j)-d_S(\iota)|
        \leq L'_0/R_j+|X_j-\iota|+|d_j(\iota)-d_S(\iota)|\to0.
    \end{align*}
    As $\widetilde\rho>0$, we have $d>0$. The comparison is
    \begin{align*}
        K^{-1}d\leq\widetilde\rho\leq Kd,\qquad
         d=d_S\circ\iota,\qquad
         K^{-2}\widehat g\leq d^{-2}g_M
                   =(\widetilde\rho/d)^2\widehat g\leq K^2\widehat g.
    \end{align*}
    Since the two distances are comparable and $\widehat g$ is complete,
    we conclude that $d^{-2}g_M$ is complete.
\end{proof}

\section{Proof of the main theorem}\label{sec:14}

In this section, we complete the proof of \textbf{Theorem~\ref{thm:1-1}}.
The main point is to show that all the limiting planes obtained along
the same subsequence have a common normal direction. We then use this
direction to show that one of the nonzero measures in
\textbf{Proposition~\ref{prop:8-1}} must vanish.

\begin{proof}[Proof of \textbf{Theorem~\ref{thm:1-1}}]
    We proceed by contradiction. Suppose that $u$ is not affine on some
    connected component $C$ of $V$. For $\gamma=\gamma_0$ as in
    \textbf{Lemma~\ref{lem:13-3}}, we have $X\ne\varnothing$. Let $z_j$, $R_j$
    and $\lambda_i$ be the centers, radii and limiting measures obtained
    in \textbf{Proposition~\ref{prop:8-1}}. Throughout the proof we use the same
    sequence of rescaled domains and functions, which are defined by
    \begin{align*}
        \mathcal C_j=(C-z_j)/R_j,\qquad
        U_j(Y)=R_j^{-1}u(z_j+R_jY).
    \end{align*}
    For any positive integer $A$, by \eqref{eqn:8-1}, we can cover
    $S\cap B_A$ by balls $B_i$ of radius $r$ such that
    \begin{align*}
        \sum_i (\operatorname{diam} B_i)^2
              \leq K_A r^{-1.95}(2r)^2=4K_A r^{0.05}\longrightarrow0.
    \end{align*}
    It follows that $\HH^2(S\cap B_A)=0$ for any positive integer $A$,
    and hence $\HH^2(S)=0$. By \textbf{Proposition~\ref{prop:13-1}} and
    \textbf{Theorem~\ref{thm:1-2}}, any pointed limit away from $S$ is flat.

    \proofpart{The image of a limiting immersion}
    Let $\iota\colon M\to\R^7\setminus S$ be one such connected immersion
    and let $o\in M$. Since the second fundamental form vanishes, by the
    equation for the unit normal in \textbf{Section~\ref{sec:10}}, for any tangent
    vector field $X$ we have
    \begin{align*}
        D_XN=-A(X,\cdot)^\sharp=0,\qquad
        X\big((\iota-\iota(o))\cdot N(o)\big)=0,
    \end{align*}
    where $\sharp$ denotes raising an index with respect to $g_M$.
    Since $M$ is connected, we have $N\equiv N(o)$ and
    $\iota(M)\subset P\setminus S$, where $P=\iota(o)+N(o)^\perp$.
    Moreover, $d\iota$ is an isometry onto the tangent space of $P$.
    By the inverse function theorem, $\iota$ has a smooth local inverse
    at each point of $M$. We claim that
    \begin{align}\label{eqn:14-1}
        \iota(M)=P\setminus S.
    \end{align}

    To prove the claim, we first show that any polygonal path $\gamma$
    in $P\setminus S$ starting at $\iota(o)$ can be lifted to a path
    in $M$ starting at $o$. Since the image of $\gamma$ is compact,
    $\delta=\min_t\dist(\gamma(t),S)>0$. For any local lift
    $\widetilde\gamma$ starting at $o$ and any $s<t$ in its interval
    of definition, we have
    \begin{align*}
        \dist_{d^{-2}g_M}(\widetilde\gamma(s),\widetilde\gamma(t))
             \leq\int_s^t\frac{|\dot\gamma(u)|}{\dist(\gamma(u),S)}\dd u
             \leq\frac1\delta\int_s^t|\dot\gamma(u)|\dd u.
    \end{align*}
    If the lift could not be continued beyond some time, then the above
    inequality would imply that the lifted curve is Cauchy as it approaches
    that time. By the completeness of $d^{-2}g_M$, the curve converges
    to a point of $M$. The local inverse at this point extends the lift,
    a contradiction. The same argument at the final time shows that the
    endpoint of $\gamma$ belongs to $\iota(M)$.

    It remains to show that any two points $x,x'\in P\setminus S$ can
    be joined by a polygonal path in $P\setminus S$. We will choose a
    point $z\in P$ such that both $[x,z]$ and $[z,x']$ are disjoint from
    $S$. If $[x,z]\cap S\ne\varnothing$, then
    \begin{align*}
        z=x+t(y-x),\qquad y\in S\cap P,\quad t\geq1.
    \end{align*}
    For $|y|,t\leq m$, the map $\Phi_x(y,t)=x+t(y-x)$ satisfies
    \begin{align*}
        |\Phi_x(y,t)-\Phi_x(y',t')|
              \leq m|y-y'|+(m+|x|)|t-t'|.
    \end{align*}
    By \eqref{eqn:8-1}, the points $y\in S\cap P$ with $|y|\leq m$
    can be covered by at most $K_m r^{-1.95}$ balls of radius $r$.
    Since $[1,m]$ can be covered by at most $K_m r^{-1}$ intervals of
    length $r$, the preceding inequality for $\Phi_x$ yields a covering
    of its image by subsets of $P$ of diameter at most $K_{m,x}r$.
    The sum of the sixth powers of these diameters is bounded by
    \begin{align*}
        K_{m,x}'r^{-1.95-1}r^6=K_{m,x}' r^{3.05}\to0.
    \end{align*}
    By taking the union over all positive integers $m$, we conclude that
    the exceptional points $z$ form a set of zero six-dimensional measure
    in $P$. By the same argument with $x'$ in place of $x$, we can choose
    $z$ outside both exceptional sets. Then $[x,z]\cup[z,x']$ is the
    desired path. In particular, by taking $x=\iota(o)$ and lifting the
    path, we obtain \eqref{eqn:14-1}. We need only the existence of a
    preimage of each point of $P\setminus S$.

    \proofpart{Existence of a limiting plane}
    By \textbf{Proposition~\ref{prop:8-1}}, $\lambda_1\ne0$ and $\lambda_1(S)=0$.
    Since $\lambda_1$ is a locally finite Radon measure, there exists
    some $0\leq\eta\in C_c(\R^7\setminus S)$ such that
    $\int\eta\dd\lambda_1>0$. By the definition of $\lambda_1$, we have
    \begin{align*}
        \lim_j\frac1{c_{1j}}\int_C
        \eta\left(\frac{x-z_j}{R_j}\right)a W_{e_1}^2\dd x
                       =\int\eta\dd\lambda_1>0.
    \end{align*}
    Consequently, for all sufficiently large $j$, there exists some
    $Y_j\in\mathcal C_j\cap\supp\eta$. Since $\supp\eta$ is compact,
    by passing to a subsequence we may assume that $Y_j$ converges to
    a point outside $S$. By \textbf{Proposition~\ref{prop:13-1}}, after passing
    to a further subsequence, we obtain a limiting plane $P_1$ with unit
    normal $n_1=e$. In the following, we fix this subsequence.

    \proofpart{Parallelism of the limiting planes}
    We claim that every limiting plane obtained along a further subsequence
    is parallel to $P_1$. Otherwise, for another choice of base points in
    $\overline{\mathcal C_j}$, we would obtain a limiting plane $P_2$ with
    unit normal $n_2$ such that $|n_1\cdot n_2|<1$. Along this subsequence
    we still have the convergence to $P_1$.

    Since $P_1\cap P_2$ is an affine subspace of dimension five and
    $\HH^2(S)=0$, there exists some $Y_*\in(P_1\cap P_2)\setminus S$.
    By \eqref{eqn:14-1}, $Y_*$ belongs to the images of both immersions.
    For each $i=1,2$, we choose a preimage of $Y_*$ and a local inverse
    of $\iota_i$ there. In this way we obtain smooth maps $\psi_i$ into
    the respective limiting manifolds such that
    \begin{align*}
        \iota_i\psi_i(\xi)=Y_*+\xi,\qquad \xi\in n_i^\perp,\quad|\xi|\leq a.
    \end{align*}
    Here $a>0$ is sufficiently small so that both maps are defined on
    neighborhoods of the corresponding closed disks. For $i=1,2$, let
    $I_{ij}$ be the embedding in \textbf{Lemma~\ref{lem:13-1}} for the $i$-th
    limit. By regarding $X_{ij}=I_{ij}\circ\psi_i$ as maps into $\R^7$,
    we have $X_{ij}(\xi)\to Y_*+\xi$ smoothly, and the images of both
    maps are contained in $\mathcal C_j\cap\{U_j=0\}$. If $\pi_i$ denotes
    the orthogonal projection onto $n_i^\perp$, then
    \begin{align*}
        F_{ij}(\xi)=\pi_i(X_{ij}(\xi)-Y_*)\longrightarrow \xi
                                      \quad\textnormal{in } C^1.
    \end{align*}
    In particular, for $j$ sufficiently large, on $|\xi|\leq a$ we
    have $\|F_{ij}-\id\|_\infty\leq a/4$ and
    $\|DF_{ij}-I\|_\infty\leq1/2$. If $|\eta|\leq a/2$, then the map
    $\xi\mapsto\eta+\xi-F_{ij}(\xi)$ takes the closed disk of radius $a$
    into the disk of radius $3a/4$ and has Lipschitz constant at most
    $1/2$. By the contraction mapping theorem, there exists a unique
    fixed point $\xi=F_{ij}^{-1}(\eta)$. Moreover, we have
    \begin{align*}
        |F_{ij}^{-1}(\eta)-\eta|\leq\|F_{ij}-\id\|_\infty,\quad
        \|DF_{ij}^{-1}(\eta)-I\|\leq2\|DF_{ij}-I\|_\infty.
    \end{align*}
    It follows that both portions of the zero level set can be written as
    graphs near $Y_*$. More precisely, the height functions $h_{ij}$ and
    the defining functions $H_{ij}$ of the two graphs satisfy
    \begin{align*}
        h_{ij}(\eta)&=n_i\cdot(X_{ij}(F_{ij}^{-1}(\eta))-Y_*)\to0,\\
        H_{ij}(Y)&=n_i\cdot(Y-Y_*)-h_{ij}(\pi_i(Y-Y_*))
                        \longrightarrow n_i\cdot(Y-Y_*)\qquad\textnormal{in }C^1 .
    \end{align*}

    We now show that these two graphs intersect transversely for $j$
    sufficiently large. On the plane $Y(t)=Y_*+t_1n_1+t_2n_2$, let
    $F_j(t)=(H_{1j},H_{2j})(Y(t))$. By the above convergence, we have
    \begin{align*}
        F_j(0)\to0,\qquad
        DF_j\longrightarrow B=
              \begin{pmatrix}1&n_1\cdot n_2\\ n_1\cdot n_2&1\end{pmatrix},
              \qquad \det B=1-(n_1\cdot n_2)^2>0.
    \end{align*}
    If $r<a/(2\sqrt2)$ and $|t|\leq r$, then
    $|Y(t)-Y_*|\leq\sqrt2 r<a/2$. On this closed parameter disk, the map $T_j$ is defined by
    $T_j(t)=t-B^{-1}F_j(t)$. For large $j$,
    \begin{align*}
        \|DT_j\|_\infty\leq1/2,\qquad |T_j(0)|\leq r/2,\qquad
                          |T_j(t)|\leq r/2+|t|/2\leq r.
    \end{align*}
    By the contraction mapping theorem, there exists a fixed point $t_j$
    of $T_j$. Then $F_j(t_j)=0$ and $DF_j(t_j)$ is invertible. Hence the
    two graphs intersect at $Y(t_j)$ and their normals are linearly
    independent. On the other hand, since both graphs are contained in
    the same regular zero level set of $U_j$, both normals are parallel to
    $\nabla U_j(Y(t_j))\ne0$, a contradiction. This proves our claim.
    In particular, the normal line of every further pointed limit is $\R e$.

    \proofpart{Vanishing of one of the angular measures}
    Let $K_0$ be any nonempty compact subset of $\R^7\setminus S$ and
    let $\delta=\dist(K_0,S)/4>0$. By the local convergence of the
    closed sets $S_j$ to $S$, we have $\dist(K_0,S_j)\geq2\delta$ for
    all sufficiently large $j$. For any $Y\in\mathcal C_j\cap K_0$, let
    $x=z_j+R_jY$ and $L=\delta R_j$. If $x'\in B_L(x)\cap C$, then
    \begin{align*}
        \dist(x',X)\geq R_j\dist(Y,S_j)-L\geq L,\qquad h(x')\leq K/L
    \end{align*}
    by \eqref{eqn:13-4}. By \textbf{Lemma~\ref{lem:9-1}}, we have
    $1-K'/L\leq g(x)\leq1$. With $p=\nabla_Y U_j$ and $g=|p|$, we
    claim that the following convergence is uniform on $\mathcal C_j\cap K_0$.
    \begin{align*}
        g\to1,\qquad \min(|p-e|,|p+e|)\to0.
    \end{align*}
    Indeed, if the convergence were not uniform, then we could choose a
    sequence of points in $\mathcal C_j\cap K_0$ along which at least one
    of $|g-1|$ and $\min(|p-e|,|p+e|)$ is bounded away from zero. By
    compactness, we may assume that these points converge in $K_0$. By
    \textbf{Lemma~\ref{lem:9-1}}, \textbf{Proposition~\ref{prop:13-1}} and part (c), along
    a further subsequence both quantities tend to zero, a contradiction.

    For the fixed direction $e$, we choose $e_i$ in the finite net such
    that $|e_i-e|\leq\beta/10$. At each point let $\sigma\in\{-1,1\}$
    be such that $|p-\sigma e|=\min(|p-e|,|p+e|)$. Then we have
    \begin{align*}
        |P_{e_i}p|\leq |p-\sigma e|+|P_{e_i}e|,\qquad
        |P_{e_i}e|=|P_{e_i}(e-e_i)|\leq |e-e_i|.
    \end{align*}
    As $q\to0,\ B_0\to1$, we obtain
    \begin{align*}
        \limsup_{j\to\infty}\ \sup \frac{f_{e_i}}{B_0}
           \leq |P_{e_i}e|\leq |e_i-e|\leq\beta/10<\beta,
    \end{align*}
    where the supremum is taken over $\mathcal C_j\cap K_0$ and is
    defined to be zero if this set is empty. By the definition of $F_\beta$,
    we have $F_\beta(f_{e_i}/B_0)=0$ on $\mathcal C_j\cap K_0$ for all
    sufficiently large $j$. In particular, $W_{e_i}$ vanishes there
    before we divide by $c_{ij}$. For any nonzero
    $\zeta\in C_c(\R^7\setminus S)$, by taking $K_0=\supp\zeta$, we obtain
    \begin{align*}
        \int\zeta\dd\lambda_i
            =\lim_j\frac1{c_{ij}}\int_C
                       \zeta\left(\frac{x-z_j}{R_j}\right)a W_{e_i}^2\dd x=0.
    \end{align*}
    It follows that $\lambda_i(\R^7\setminus S)=0$. Since
    $\lambda_i(S)=0$ by \textbf{Proposition~\ref{prop:8-1}}, we have $\lambda_i=0$,
    which contradicts the choice of the limiting measures. Consequently,
    $D^2u\equiv0$ on every connected component of $V$.

    \proofpart{One-dimensional symmetry}
    In view of the constant solutions considered in \textbf{Section~\ref{sec:2}},
    we may assume that $u$ is nonconstant. For each component $C$,
    since $D^2u\equiv0$ in $C$ and $|\nabla u|=1$ on $\partial C$,
    we have $u(x)=a_C\cdot x+b_C$ in $C$ with $|a_C|=1$.
    As in part (g) of the proof of \textbf{Lemma~\ref{lem:7-1}}, the
    inclusion $\partial C\subset\{|a_C\cdot x+b_C|=1\}$ makes $C$
    both open and closed in the connected slab $\{|a_C\cdot x+b_C|<1\}$.
    Since two nonparallel middle planes intersect and the components
    are disjoint, there exists a unit vector $e$
    such that for every component $C$ we have
    \begin{align*}
        C=\{x:|a_C\cdot x+b_C|<1\},\qquad a_C=\pm e.
    \end{align*}
    For any $t\in\R$, if the hyperplane $\{e\cdot x=t\}$ meets one
    of the slabs, then it lies in that slab and $u$ is constant on the
    hyperplane. Otherwise, $u$ takes values in $\{-1,1\}$ on this
    hyperplane. By continuity and connectedness, $u$ is again constant
    there. Consequently, if $U(t)=u(te)$, then $u(x)=U(e\cdot x)$
    for all $x\in\R^7$. Each active interval has length two and the
    slope of $U$ on it is either $1$ or $-1$. This completes the proof
    of \textbf{Theorem~\ref{thm:1-1}}.
\end{proof}

As a consequence of \textbf{Theorem~\ref{thm:1-1}}, we have the following result.

\begin{corollary}\label{cor:14-1}
    The conclusion of \textbf{Theorem~\ref{thm:1-1}} holds in $\R^n$ for
    $1\leq n<7$ under the corresponding hypotheses.
\end{corollary}

\begin{proof}
    Let $u$ be a stable classical solution in $\R^n$. For $x\in\R^n$
    and $z\in\R^{7-n}$, let's define $w(x,z)=u(x)$. Since the active
    set of $w$ is $V_u\times\R^{7-n}$, its boundary is smooth and has
    the same one-sided property as $\partial V_u$. Moreover, we have
    $\Delta_7 w=\Delta_n u=0$ in the active set and
    $|\nabla_7 w|=|\nabla_n u|=1$ on its boundary. It remains to show
    that $w$ is stable with respect to variations in all seven variables.

    Let $\Psi_t$ be the flow of a smooth compactly supported vector field
    $Y$ in $\R^7$, and let $\pi_x$ and $\pi_z$ denote the two coordinate
    projections. For each fixed $z$, the map $F_{t,z}$ and the function
    $w_t$ are defined by
    \begin{align*}
        F_{t,z}(x)=\pi_x\Psi_t^{-1}(x,z),\qquad
        w_t(x,z)=w\circ\Psi_t^{-1}(x,z)=u(F_{t,z}(x)).
    \end{align*}
    For small $|t|$ we have
    $\|D_x(F_{t,z}-\id)\|_\infty<1/2$, uniformly in $z$.
    For any $y$, the equation $F_{t,z}(x)=y$ is equivalent to
    $x=y-(F_{t,z}(x)-x)$. Since the right side is a contraction,
    each slice map is a global diffeomorphism. Let $B\subset\R^n,\ B'\subset\R^{7-n}$
    be balls such that $\supp Y\subset B\times B'$.
    Each slice map takes $B$ onto $B$ and is the identity near
    its boundary. Splitting the gradient into its two parts, we obtain
    \begin{align*}
        \mathcal J_7(w_t;B\times B')
          =\int_{B'}\mathcal J_n(w_t(\cdot,z);B)\,dz
             +\int_{B\times B'}|\nabla_z w_t|^2\,dx\,dz.
    \end{align*}
    To estimate the second variation of the first integral, we observe that
    \begin{align*}
        \left.\partial_t F_{t,z}(x)\right|_{t=0}
                  =-\pi_xY(x,z).
    \end{align*}
    For fixed $z$, let $\Phi_{t,z}$ be the inverse flow in $\R^n$ of
    $Y_z(x)=\pi_xY(x,z)$. Since $F_{0,z}=\Phi_{0,z}=\id$ and
    $\left.\partial_t\Phi_{t,z}\right|_{t=0}=-Y_z$, by
    \textbf{Lemma~\ref{lem:2-1}} and the stability of $u$ we have
    \begin{align*}
      \left.\frac{d^2}{dt^2}\right|_{t=0}\mathcal J_n(w_t(\cdot,z);B)
        &=\left.\frac{d^2}{dt^2}\right|_{t=0}\mathcal J_n(u\circ\Phi_{t,z};B)
          \geq0 .
    \end{align*}

    We now justify differentiation under the integral sign and estimate
    the remaining term. Let $A_{t,z}=(D_xF_{t,z})\circ F_{t,z}^{-1}$
    and $B_{t,z}=(D_zF_{t,z})\circ F_{t,z}^{-1}$, where the composition
    is taken in $x$ and $D_z$ acts before composition. By making the
    change of variables $y=F_{t,z}(x)$ and writing $p=\nabla_nu(y)$,
    we obtain
    \begin{align*}
        \mathcal J_n(w_t(\cdot,z);B)=
              \int_{B\cap V_u}\frac{|A_{t,z}^tp|^2+1}{\det A_{t,z}}\dd y,
    \end{align*}
    and
    \begin{align*}
        \int_{B\times B'}|\nabla_z w_t|^2
             =\int_{B'}\int_{B\cap V_u}
                         \frac{|B_{t,z}^tp|^2}{\det A_{t,z}}\dd y\dd z.
    \end{align*}
    Since $B_{0,z}=0$, the second derivative of this expression is
    \begin{align*}
        2\int_{B'}\int_{B\cap V_u}
              |(\partial_t B_{0,z})^t p|^2\dd y\dd z\geq0,
    \end{align*}
    where, since $D_zF_{0,z}=0$, we have
    \begin{align*}
       \partial_tB_{0,z}(y)
          =\left.\partial_t D_z F_{t,z}(y)\right|_{t=0}
          =-D_z(\pi_x Y)(y,z).
    \end{align*}
    Since the coefficients and their first two derivatives with respect
    to $t$ are uniformly bounded for $|t|$ sufficiently small, the
    integrands and their derivatives are bounded by a constant multiple
    of $1+|\nabla u|^2$. By the dominated convergence theorem, we may
    differentiate under the integral sign. By adding the above inequalities,
    we obtain the stability of $w$ on $B\times B'$. Since the flow is
    the identity outside $\supp Y$, the second variation has the same
    value in any bounded open neighborhood of $\supp Y$.

    If $w$ is nonconstant, then by \textbf{Theorem~\ref{thm:1-1}} the common
    normal to its slabs is parallel to an active gradient
    $(\nabla u,0)\ne0$. In particular, this normal belongs to
    $\R^n\times\{0\}$. By restricting $w$ to $z=0$, we obtain the
    desired conclusion for $u$. If $w$ is constant, the conclusion
    is immediate.
\end{proof}

\appendix

\section{Coefficients and exact verification}\label{app:A}

In this appendix, we explain how to verify the identities and the
matrix inequalities in \textbf{Lemma~\ref{lem:3-1}}. We first describe the
computations in the supplementary file \texttt{verify.py}. We then
evaluate both sides of \eqref{eqn:3-10} for a particular choice of
the tensors. Finally, we list the coefficients of the first vector
field.

\subsection{Verification of the polynomial identities and the matrix inequalities}\label{subsec:A-1}
The file \texttt{verify.py} contains the complete program and all
the integer data. The program requires Python 3.10 or later and uses
only the standard library. To carry out the verification, we run
the following command in the directory containing \texttt{verify.py}.
\begin{verbatim}
python3 -B verify.py
\end{verbatim}
The file \texttt{verification.txt} records the expected output.
If all checks pass, the final line reads
\begin{verbatim}
All finite arithmetic checks passed.
\end{verbatim}
The coefficient arrays are stored in the dictionary \texttt{DATA}.
By transposing the five rows of \texttt{profiles} and adjoining the
labels in \texttt{names}, we obtain the two tables at the end of
this appendix. The matrices in \eqref{eqn:3-10} are specified by
\texttt{rows} and \texttt{denoms}.

The function \texttt{current} verifies the boundary identity on both
walls and the $61$ polynomial identities. It also verifies that all
$9943$ pivots of the $1281$ shifted matrices are positive. If any
of these checks fails, then the program raises an exception. For
convenience, we list the functions used in the computation and the
corresponding operations on the tensors in \textbf{Section~\ref{sec:3}}.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Function & Operation\\
\midrule
\texttt{wall} & Check the normal component for both wall labels.\\
\texttt{derivative\_data} & Apply \eqref{eqn:3-7} to each entry of \eqref{eqn:3-6}.\\
\texttt{gram\_data} & Form the 21 blocks, doubling off-diagonal entries.\\
\texttt{coefficients} & Expand in the degree-twelve Bernstein basis.\\
\texttt{positive} & Test the leading minors after the shifts in \eqref{eqn:3-10}.\\
\bottomrule
\end{tabular}
\end{center}

We explain two points in the calculation.

\noindent (a) For example, the expression
\verb|con('ijk,jk>i',D,B)| means
$\sum_{j,k}D_{ijk} B_{jk}$, with $i$ free. The routine checks
that each free index occurs once and each summed index occurs twice.
In a term of the resulting polynomial, the triple $(a,b,j)$
denotes a chain $B^j$ with endpoints $a,b$. Length zero is the
identity matrix. The codes $-1,-2$ denote copies of $n,y$.
The codes $-3,-4$ stand for the two possible copies of $D$, while
$(-9,-9,j)$ represents $\tr B^j$. For the above example the free
index $i$ is numbered $0$. The two chains are $(-3,0,0)$ and
$(-3,-3,1)$, and the contraction has value $v_i$. A chain
$(-3,-3,0)$ would have value $\sum_jD_{ijj}=0$. The two copies
of $D$ must be distinguished here. For example,
\begin{align*}
    (-4,-3,0),\ (-4,-3,0),\ (-4,-3,0)
      \qquad\textnormal{represent}\qquad
    \sum_{i,j,k}D_{ijk}D_{ijk}=|D|^2.
\end{align*}
The function \texttt{labels} numbers the copies of $D$ in each product
before \texttt{standardize} joins the chains.

\noindent (b) The arrays \texttt{lhs} and \texttt{rhs} in
\texttt{current} hold the Gram entries $\Gamma_\beta$ and
the differentiated factors $F_\alpha$, respectively. The routine
forms the weighted difference in \textbf{Section~\ref{sec:3}} in a
dictionary. The key is a sorted list of chains, and the value is
its rational coefficient. The identity test requires that every
value vanish. Matrix positivity is checked separately.

We can also compute the number of divisions in the elimination
procedure. Let $n_i$ be the order of the $i$-th block. Since there
are $n_i-r$ remaining rows at the $r$-th step, we need
$(n_i-r)(n_i-r+1)/2$ divisions for the lower triangular part.
Consequently, for each row we have
\begin{align*}
    \sum_{i=1}^{21}\frac{n_i(n_i+1)}2&=1299,&
    \sum_{i=1}^{21}n_i&=163,\\
    \sum_{i=1}^{21}\sum_{t=1}^{n_i-1}\frac{t(t+1)}2
        &=\sum_{i=1}^{21}\binom{n_i+1}{3}=7989 .
\end{align*}
All $61\cdot7989=487329$ divisions have remainder zero. For the
integer scaling in \textbf{Section~\ref{sec:3}}, the smallest pivot
over all blocks is $5723402795208000000000$, in row $60$.
In each row the final dictionary \texttt{r} has $422$ entries
and $\sum_w|\texttt{r}[w]|=0$. These last two quantities can be
read inside the row loop as
\verb|len(r)| and \verb|sum(map(abs,r.values()))|.

\subsection{A direct computation for the first row}
In order to illustrate the identity, we consider $g=0$ in the
polynomial extension of \eqref{eqn:3-6} and let
\begin{align*}
    n=e_1,\quad D=0,\quad y=0,\qquad
    B=2^{-1/2}\operatorname{diag}(0,1,-1,0,0,0,0).
\end{align*}
We have $Bn=0$, $m_j=0$ for $j\geq1$,
$s_{2j}=2^{1-j}$ and $s_{2j-1}=0$.
To avoid differentiating $n$ at $p=0$, we first evaluate the
polynomial with $g>0$, keeping $n,B,D,y$ as above. After cancellation
of the fourth derivatives, all terms containing $y$ or $D$ vanish.
Since $d=v=0$, by \eqref{eqn:3-7} we have
\begin{align*}
    \nabla^*P_i(g^2)&=0,\qquad \nabla^*B=0,\\
    \Div^*(gL_i)&=\sum_{a,b}(B^i)_{ab} B_{ab}=s_{i+1},\\
    g\nabla^*m_j&=2(B^{j+1}n-m_j Bn)=0 .
\end{align*}
These identities also hold at $g=0$ by polynomial continuation.
Hence only the four entries
\texttt{r1}, \texttt{r4}, \texttt{R1ms4} and \texttt{R5ms} contribute
to the left hand side. By substituting the corresponding coefficients,
we obtain
\begin{align*}
    Q_0&=P_{\texttt{r1}}(0)s_2+P_{\texttt{r4}}(0)s_4
          +P_{\texttt{R1ms4}}(0)s_2s_4+P_{\texttt{R5ms}}(0)s_6\\
    &=\frac{146351240738-90882108278/2-524660749/2+1674681084/4}{10^{12}}\\
    &=\frac{202133052991}{2000000000000}.
\end{align*}
We now compute the right hand side of \eqref{eqn:3-10}. Let
$U_i=U_{0i}$ and denote its $(a,b)$-entry by $U_i[a,b]$. We identify
a matrix of order one with its only entry.
In the notation of the Gram lists we have $b=0$,
$C_2=1,\ C_4=1/2,\ C^3=C/2$. Then $|R|^2=1/3$.
In block 14 the only contributing entry is $\stf(C\otimes R)$.
Its norm equals that of $\stf(C\otimes C^2)$.
The polynomial of $\sym(C\otimes C^2)$ is
$(x_2^4-x_3^4)/(2\sqrt2)$. Its tensor and its first trace both
have squared norm $1/4$, and the second trace is zero. Hence the
squared projected norm is $1/4-(6/10)(1/4)=1/10$. By adding the contributions from the nonzero entries, we obtain
\begin{align*}
    &U_1[8,8]+\tfrac13 U_3[8,8]+\tfrac13 U_7+\tfrac15 U_8
          +U_{11}[3,3]+U_{11}[3,5]+\tfrac14 U_{11}[5,5]\\
    &\qquad+\tfrac1{10}U_{14}[2,2]+\tfrac15 U_{17}+\tfrac13 U_{20}
           =\frac{202133052991}{2000000000000}.
\end{align*}
This is precisely the value of $Q_0$ computed above. To illustrate
the verification of positivity, we consider the leading submatrix
of order two of $10^{14}(U_1-10^{-3}I)$, which is
\begin{align*}
    \begin{pmatrix}
    88452324731010&-92224999920331\\
    -92224999920331&145644602993672
    \end{pmatrix}.
\end{align*}
Its first diagonal entry is positive and its determinant is
$4377153109010253971785019159>0$. The program carries out the
verification in \eqref{eqn:3-10} for every block and every row.

\subsection{The first vector field}
In the following two tables, we list the integers in \eqref{eqn:3-4}
in increasing order of the Bernstein index. The common denominator
is $10^{12}$.
The labels \texttt{r1} through \texttt{r10} denote the first ten
vectors of \textbf{Section~\ref{sec:3}}. The labels
\texttt{f}, \texttt{l}, \texttt{m} denote $v,g^2D_{nd},g^2cw$.
The labels \texttt{a}, \texttt{beta}, \texttt{gamma} denote the three
scalars $1,g^2m_2,g^2c^2$.
The two special vectors are \texttt{z1} and \texttt{z2}.
The other labels are defined in \eqref{eqn:3-5}.

\begin{center}
\begingroup
\footnotesize
\setlength{\tabcolsep}{5.5pt}
\renewcommand{\arraystretch}{1.02}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Field & $x_{0i}$ & $x_{1i}$ & $x_{2i}$ & $x_{3i}$ & $x_{4i}$ \\
\midrule
\texttt{r1} & $146351240738$ & $142065333882$ & $638235736246$ & $-196371746243$ & $1849105076843$ \\
\texttt{r2} & $-1410848371253$ & $1928513857091$ & $-1888674973973$ & $1022924572948$ & $-2440096014866$ \\
\texttt{r3} & $2369051670399$ & $2169950037339$ & $4569472085285$ & $1316090721922$ & $859052919221$ \\
\texttt{r4} & $-90882108278$ & $208192868870$ & $218126321773$ & $3458141868654$ & $710984973843$ \\
\texttt{r5} & $-346489074297$ & $1675505755601$ & $-14531255557347$ & $12121553480715$ & $594649114112$ \\
\texttt{r6} & $3570512489402$ & $-7434704464986$ & $4038149122878$ & $-2922462716712$ & $8147023859191$ \\
\texttt{r7} & $-327367179435$ & $1210839283626$ & $17828008164493$ & $-16533930231172$ & $3903608827795$ \\
\texttt{r8} & $-3361120647529$ & $-130746968113$ & $19903685488277$ & $-10819184866634$ & $-2335326823790$ \\
\texttt{r9} & $91205910718$ & $9298063561073$ & $-27614183997426$ & $19244211801285$ & $-7101139581664$ \\
\texttt{r10} & $502396044495$ & $-1827981644810$ & $-2745200230959$ & $-4952198667889$ & $-2580279241823$ \\
\texttt{f} & $1879511874699$ & $3968381073182$ & $2479896755609$ & $2022207047061$ & $775363707757$ \\
\texttt{l} & $-12280040681926$ & $-3727205805932$ & $-4205843071978$ & $84434178299$ & $-552747405511$ \\
\texttt{m} & $-2343086989802$ & $-5384113861438$ & $299752835720$ & $-2284429849941$ & $509310778055$ \\
\texttt{a} & $1907101015766$ & $1956002183705$ & $2088984895454$ & $1797050085182$ & $1000000000000$ \\
\texttt{beta} & $-240208352564$ & $-2422719957797$ & $-1547440136030$ & $-132100152988$ & $-468402506381$ \\
\texttt{gamma} & $2999007802644$ & $2821773159995$ & $62987979575$ & $696663946018$ & $2484994259399$ \\
\texttt{z1} & $2254762272103$ & $2865869450094$ & $-1590522258373$ & $758092103748$ & $-83700149965$ \\
\texttt{z2} & $-3066244783080$ & $-6397513400429$ & $2159091918123$ & $-1533318771305$ & $-392071326512$ \\
\texttt{R0m11111s} & $1596695840448$ & $-5371274873366$ & $2229950588456$ & $1124677929119$ & $643397424721$ \\
\texttt{R0m1112s} & $-4804064980157$ & $18929023029554$ & $-6264387199109$ & $-2345580899316$ & $882815454762$ \\
\texttt{R0m113s} & $5412495845959$ & $-14845293819649$ & $5272169314128$ & $16763050820599$ & $-2095803815469$ \\
\texttt{R0m122s} & $4072372913933$ & $-9643555887517$ & $1106294975709$ & $-113210746495$ & $-55824052252$ \\
\texttt{R0m14s} & $-4096971899810$ & $5533517462375$ & $1858362532694$ & $-8190815154943$ & $9602383863284$ \\
\texttt{R0m23s} & $-1876005278749$ & $8743367244296$ & $-311588277264$ & $-11542236858664$ & $-4689808298303$ \\
\texttt{R0m5s} & $-413922798220$ & $-2341792007980$ & $-503340033520$ & $3591271027300$ & $359748953974$ \\
\texttt{R0m11s3} & $-942803129940$ & $1236835176022$ & $-1769282849881$ & $-676815765608$ & $-1397389805476$ \\
\texttt{R0m2s3} & $73389246809$ & $-955382073032$ & $-102619576335$ & $1128693997444$ & $137692343618$ \\
\texttt{R0m1s4} & $-10674031074$ & $34042247353$ & $-34392585788$ & $7685507257$ & $-27875837$ \\
\texttt{R0ms5} & $-480518749$ & $465682550$ & $-518757673$ & $-32569613$ & $0$ \\
\bottomrule
\end{tabular}
\endgroup
\end{center}

\newpage
\noindent\textit{Coefficients of the first vector field, continued.}
The denominator is $10^{12}$.

\begin{center}
\begingroup
\footnotesize
\setlength{\tabcolsep}{5.5pt}
\renewcommand{\arraystretch}{1.02}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Field & $x_{0i}$ & $x_{1i}$ & $x_{2i}$ & $x_{3i}$ & $x_{4i}$ \\
\midrule
\texttt{R1m1111s} & $-512319558863$ & $-706583375682$ & $-7099167350187$ & $3906666885547$ & $-16537053632808$ \\
\texttt{R1m112s} & $-175817992305$ & $269650152072$ & $8881321341695$ & $-4647103773040$ & $18998013867796$ \\
\texttt{R1m13s} & $-1453853041944$ & $1236865767425$ & $-6891190827844$ & $-3538973910393$ & $-8116902558626$ \\
\texttt{R1m22s} & $1038181383911$ & $-4500198150410$ & $7252089424925$ & $1338290427583$ & $731073216165$ \\
\texttt{R1m4s} & $640165249132$ & $379934223758$ & $108153992714$ & $1042512393101$ & $119418552596$ \\
\texttt{R1m1s3} & $483760720979$ & $-586485142211$ & $1816346545696$ & $-217752479410$ & $2039107396225$ \\
\texttt{R1ms4} & $-524660749$ & $411452379$ & $-581790591$ & $-26416624$ & $119613008$ \\
\texttt{R2m111s} & $-2858778749533$ & $-350190080453$ & $10116086201949$ & $-16607022218429$ & $10415335188970$ \\
\texttt{R2m12s} & $3030056033292$ & $1598186496160$ & $-16324367187329$ & $22076497156279$ & $-11121975473194$ \\
\texttt{R2m3s} & $185022490768$ & $-707341732462$ & $1430730461474$ & $-2305383383984$ & $-318794475623$ \\
\texttt{R2ms3} & $103776989$ & $-127628281$ & $267734983$ & $-179249659$ & $105266017$ \\
\texttt{R3m11s} & $1553961310766$ & $-2161581846988$ & $1285302873699$ & $3365771207382$ & $196563573198$ \\
\texttt{R3m2s} & $-1358600112047$ & $1802782517432$ & $-138579724626$ & $-3992980887284$ & $-205245707564$ \\
\texttt{R4m1s} & $24440554717$ & $-59990603951$ & $74363516247$ & $-23975301334$ & $5703384221$ \\
\texttt{R5ms} & $1674681084$ & $-1756494890$ & $2046004517$ & $95516535$ & $61819366$ \\
\texttt{Am1111s} & $1052358228409$ & $-12223841163483$ & $6206395673836$ & $-2543582918155$ & $1040257648825$ \\
\texttt{Am112s} & $-235131666258$ & $18992227086185$ & $-9790492662038$ & $4880442827574$ & $-1850830749676$ \\
\texttt{Am13s} & $-6565157569615$ & $-8126707151191$ & $5751068182567$ & $-2619469942468$ & $-454696654775$ \\
\texttt{Am22s} & $581249320553$ & $691364102030$ & $423828613313$ & $40572370428$ & $78526624874$ \\
\texttt{Am4s} & $21742163076$ & $-23111691393$ & $8154489765$ & $-188001774$ & $-149584034$ \\
\texttt{Am1s3} & $912498727653$ & $751767344171$ & $-756243044636$ & $146071039841$ & $132941240983$ \\
\texttt{Ams4} & $-10779340$ & $40986285$ & $-25231133$ & $4114819$ & $7539315$ \\
\texttt{F00m111s} & $-122125053764$ & $-7429776406017$ & $2285655317985$ & $-1351604931702$ & $728119423802$ \\
\texttt{F00m12s} & $-606955824614$ & $8397214959657$ & $-2640224449030$ & $2517149716893$ & $-25992425390$ \\
\texttt{F00m3s} & $894579074876$ & $-114883439936$ & $966164907715$ & $-130090646197$ & $-38365178809$ \\
\texttt{F00ms3} & $266351108$ & $228889801$ & $510934768$ & $16212792$ & $10938501$ \\
\texttt{F1m11s} & $1660770096114$ & $509240912980$ & $271070108839$ & $214127142276$ & $646647386363$ \\
\texttt{F1m2s} & $150406872$ & $-62779399$ & $79877424$ & $-5025873$ & $10770894$ \\
\texttt{F10m11s} & $1282458342493$ & $-822623239985$ & $1043699650826$ & $-963371236440$ & $-1391045560228$ \\
\texttt{F10m2s} & $1135596728456$ & $858087320822$ & $111580571623$ & $190486671643$ & $63945215384$ \\
\texttt{F2m1s} & $-764743529$ & $307236620$ & $-335131561$ & $70039589$ & $84197856$ \\
\texttt{F20m1s} & $18643321181$ & $-52409162865$ & $41155542003$ & $-17201696509$ & $7190267807$ \\
\texttt{F11m1s} & $-740816257081$ & $15743460411$ & $-876481979953$ & $109294530444$ & $39720233496$ \\
\texttt{F3ms} & $0$ & $0$ & $0$ & $0$ & $0$ \\
\texttt{F30ms} & $769285406$ & $-313346777$ & $383822097$ & $-57094803$ & $62513376$ \\
\texttt{F21ms} & $534702668$ & $-189245751$ & $352484622$ & $-37216409$ & $35623546$ \\
\bottomrule
\end{tabular}
\endgroup
\end{center}

\section*{Acknowledgments} 
Z. Du, C. Gui, W. Yang and M. Zhao were supported by the National Natural Science Foundation of China (Grant No. 12531010). C. Gui was also supported by University of Macau research grants CPG2024-00016-FST, CPG202500032-FST, CPSRG20263-0002711-FST, MYRG-GRG2023- 00139-FST-UMDF, UMDF Professorial Fellowship of Mathematics, Macao SAR FDCT0003/2023/RIA1 and Macao SAR FDCT0024/2023/RIB1.  K. Wang was supported by the National Key R\&D Program of China under grant 2022YFA1005602 and by NSFC grants 12425108 and 12221001. The research of J.~Wei is partially supported by GRF of RGC of Hong Kong entitled ``On critical and supercritical Fujita equation''. The research of W. Yang is partially supported by National Key R\&D Program of China 2022YFA1006800, FDCT No. 0070/2024/RIA1, Multi-Year Research Grant No. MYRG-GRG2026-00034-FSC, MYRG-GRG202500051-FST and UMDF-TISF/2025/006/FST.  M. Zhao was also supported by the Sichuan Province Science and Technology Program (Grant No. 2025ZYD0157).

\begin{samepage}
	\noindent\textbf{Declaration of AI usage}
	The authors used ChatGPT 6.3 Astra to help explore the proof. The authors take full responsibility
	for the contents of the paper.
	
\end{samepage}

\end{document}